\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{174B70}
\usepackage[colorlinks=true,allcolors=inklink]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\op}{\mathrm{op}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\suc}{\succeq}
\newcommand{\pre}{\preceq}
\newcommand{\fro}{\mathrm F}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\KL}{KL}

\DeclareMathOperator{\vecop}{vec}

\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}

\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\makeatother
\hypersetup{pdftitle={Learning Gaussian multi-index models by adaptive linear measurements},
            pdfauthor={Joshua Nunley},pdfdisplaydoctitle=true}
\title{Learning Gaussian multi-index models\\by adaptive linear measurements}
\author{Joshua Nunley}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A learner sees the responses of a Gaussian multi-index sample.
Each measurement returns one linear functional of the entire
feature matrix, chosen using all previous answers. How many
measurements buy a given prediction accuracy? At fixed hidden rank
and proportional sample size, two limits of a matrix recursion
bound the overlap with the hidden subspace below $d\log d$ and
below $d^2$ measurements, respectively. At continuity points the
bounds are attained to fixed accuracy with $O(d)$ and
$O(d\log d)$ measurements, without a supplied initial direction.
We compare the resulting statistical experiments for fresh cases
and characterize the joint laws of responses and fitted training
projections. For one analytic binary regression with two hidden
directions, three fixed accuracies for predicting the same bit
cost orders $d$, $d\log d$ and $d^2$. The three prices also occur
for one empirical average on a single fitted column. A single
Gaussian index cannot exhibit three such strictly separated
prediction prices at a common continuity point. We also give
measurement rules that do not require the response law. A vanishing
Gaussian perturbation lets such a rule retain the attainable overlap
even when its rank jumps. We identify sharp one-sided bounds and
give a lower bound on the transition width in sample size.
\end{abstract}
{\small\tableofcontents}
\clearpage
\section{Reading a sample more than once}

With $n$ measurements a learner can project $n$ feature vectors
onto a direction of its choice. With $d$ more it can form an
arbitrarily weighted sum of those vectors in $\R^d$, using both
the responses and the projections to choose the weights. When
$n$ is proportional to $d$, even a logarithmic number of such
updates costs much less than reading the feature matrix. Which
statistical tasks actually require these extra updates? Can one
do better by mixing all rows and columns in each measurement?

We study these questions for Gaussian features whose responses
depend on a fixed number of unknown directions. Learning a first
direction can make a covariance method effective on a second
one, even with the \emph{same} responses and features. We show
how to exploit this effect and give limits valid for arbitrary
adaptive linear measurements. Theorem~\ref{th:onebit} illustrates
the distinction with one bit. At three successive prediction
accuracies the number of measurements grows linearly, as $d\log d$,
and quadratically. This example also separates learning two
directions from learning one.

\subsection{Model}
Let $V$ be Haar on $\St(d,r)$, the real orthonormal $r$-frames,
$r$ fixed. Independently let $X$ have $n$ independent $N(0,I_d)$
rows $x_i^\top$, with $n/d\to\alpha\in(0,\infty)$. Each row
independently receives a mark $M_i$ drawn from a common fixed
standard Borel kernel applied to $g_i=V^\top x_i$. All marks are
given. Unless explicitly removed, knowledge of the kernel is allowed.
For one unit of cost the learner observes $\langle A,X\rangle_\fro$,
where the whole coefficient matrix can be a measurable function
of the marks, previous replies and private coins. We impose a hard
budget. There is no restriction on precision, arithmetic or storage.
No estimate correlated with $V$ is supplied.

The design law matters for this cost convention. For example, if
the $nd$ entries were independent fair signs $s_j$, one query
$y=\sum_{j=1}^{nd}2^{-j}s_j$ would reveal the entire matrix:
the integer $2^{nd-1}(y+1-2^{-nd})$ has binary digits
$(1+s_j)/2$, including leading zeros. Isotropy and sub-Gaussian
tails alone therefore cannot force a hierarchy of query costs.

For a subspace $H$ write $P_H$ for orthogonal projection and set
$K(H)=V^\top P_H V$. A useful estimate may report just $r$ dimensions,
without naming the axes. We also allow competitors to keep $o(d)$
dimensions. The order on symmetric matrices is positive semidefinite.
Every asymptotic upper or lower inequality in a theorem permits
an arbitrarily small fixed additive tolerance times $I$, with
probability tending to one. On the attainable side constants may
depend on that tolerance and on the fixed model. Matrix inequalities
apply in every direction for the \emph{same} reported space.

For a generic pair $(g,M)$ and independent standard Gaussian $z$
in $\R^r$, write
\[
 Z_Q=Q^{1/2}g+(I-Q)^{1/2}z,\qquad Y_Q=Q^{1/2}Z_Q,\qquad R=I-Q.
\]
For $0\pre Q\prec I$ define
\[
 b_Q=R^{-1}(\E[g\mid Y_Q,M]-Y_Q),\quad J(Q)=\E[b_Q b_Q^\top],
 \qquad T_{\beta,E}(Q)=I-(I+E+\beta J(Q))^{-1}.
\]
For $E\suc 0$ iterate $T_{\beta,E}$ from zero
to its increasing limit $Q_{\beta,E}$. Our two locations are
\[
 N_\beta=Q_{\beta,0},\qquad P_\beta=\lim_{e\downarrow0}Q_{\beta,eI}.
\]
Both limits start their iterations at zero. The second inserts
an arbitrarily small positive precision at \emph{each} step and
takes this precision to zero only after the iteration limit.
No such observation is given to the algorithm.
We use one-sided limits indicated by subscripts $\alpha+$ and
$\alpha-$. Both curves are increasing, with at most countably many
discontinuities.

\clearpage
\begin{theorem}[Two prices]\label{th:prices}
For every fixed mark kernel the following upper bounds hold even
for outputs of dimension $o(d)$. Each lower bound can be approached
by an $r$-dimensional output without side information.
\[
\begin{array}{ccc}
\toprule
\text{budget}&\text{upper bound}&\text{attainable value and cost}\\
\midrule
 o(d)&0&0\\
 o(d\log d)&N_{\alpha+}&N_\alpha\quad O_\epsilon(d)\\
 o(d^2)&P_\alpha&P_{\alpha-}\quad O_\epsilon(d\log d)\\
\bottomrule
\end{array}
\]
For parallel lists of at most $k$ scalar observations chosen before
any of their answers, the list prices of separated targets are as
follows. For example, fix a positive weight matrix and a nontrivial
threshold on its trace pairing with $K$, requiring success probability
bounded away from zero. Strictly inside the linear regime the price
is $\Theta(1+d/k)$. Strictly above $N_{\alpha+}$ and strictly
inside $P_{\alpha-}$ it is
\[
 \begin{cases}
 \Theta((d/k)\log d)& k<d,\\
 \Theta(1+\log_+(d^2/k))& k\ge d.
 \end{cases}
\]
Above $P_\alpha$ by a fixed amount it is $\Theta(1+d^2/k)$ if
statistically feasible. Here $\log_+ x=\max(\log x,0)$.
\end{theorem}

These are list minima at fixed capacity. We do not require simultaneous
minimization of the total reads. The inequalities hold along every
sequence of the specified aspect. They leave open any gap between the
one-sided locations. Section~\ref{sec:envelopes} shows why this
gap cannot in general be closed using the limiting aspect alone.
There are channels with identical plateaus and others with strict
separation. Reading all entries may itself be insufficient.

\begin{theorem}[Prediction]\label{th:pred}
After training let a fixed finite number of fresh independent
standard Gaussian feature vectors be available. In each line of
Theorem~\ref{th:prices}, independent copies of $Z_Q$ at the upper
matrix suffice to simulate the training transcript and fresh features
jointly with the true fresh scores to vanishing total variation
error. The kernel receives only the noisy scores.

Conversely at each attainable location $A$, training at the
indicated order permits generation of $Z_A$ jointly with fresh marks
of the same channel to any fixed total variation tolerance.
For the corresponding joint law with the latent scores, allow a fixed
number of extra independent pairs of features and clean scores after
training, depending on tolerance. In the linear regime even these
pairs can be omitted. For either reverse statement at saturation
use any fixed $tA$, $0<t<1$, in place of $A$. One may approach
the endpoint in value for bounded finite-action decisions.
\end{theorem}

The probability here averages over the random frame, training data
and test features. No test column is available for choosing a training
probe. The role of a known kernel is clarified in
Theorem~\ref{th:unknown}. It gives a common sequence of budgeted
rules across all laws on the same presented mark space, including
those with singular responses. A law-independent slowdown and a
vanishing Gaussian perturbation recover the attainable matrix in an
$r$-space even when its rank jumps (Proposition~\ref{prop:compress}).
The guarantee is pointwise and gives no rate for the slowdown.
Section~\ref{sec:stream} compares one pass with reuse.

\paragraph{What can be fitted on the training sample?}
A prediction guarantee alone leaves open which patterns the fitted
directions can produce on the observed rows. We describe the
attainable joint laws of marks and fitted projections together
with their overlaps with the hidden frame
(Theorems~\ref{th:training} and~\ref{th:singular}). At continuity,
the same matrices determine both the learned component of the
fit and how much freedom remains for fitting noise. For the second
cost we attain the overlap up to symmetries of the learned marginal
channel. The empirical laws themselves require no quotient.
Section~\ref{sec:scalar} describes the two matrices for a single
index. Section~\ref{sec:tangent} exhibits a discontinuity already
in this setting, and Theorem~\ref{th:rounding} bounds how abruptly
performance can change as rows are added.

\subsection{Relation to earlier results}

The locations and the mechanisms entering their definition have
substantial precedents. The least matrix iteration in the Bayes
approximate message passing (AMP) region of Montanari and Zhou
\cite{MZ} and general first-order comparisons \cite{MW} motivate
our finite history. Troiani et al.\ \cite{TD} identify mean discovery,
conditional instability and successive learning with weak side
information. Hierarchy and network learning are also studied in
\cite{hierarchy}. We do not prove a conjecture on a particular
random-start AMP trajectory. Krzakala, Mergny and Piccolo
\cite{KMP} give the optimized spectral weights, noise gap and
canonical root used below, building on spectral approaches including
\cite{early1,early2}. Their threshold for weak spectral recovery
is an input. We need an entire specified block after previous
products of the same design. Even a small data-dependent fraction
of changed weights can have order-one effect in operator norm.

The Gaussian experiment for one pass and the closure under conditional
means come from \cite{pass}. Full access once to each row with
limited retained bits gives different rights from the present
measurement protocol. Work on empirical projections and statistical
fitting \cite{proj,margin} treats further resource models.
The local comparison, volume and precision estimates grew out of
the author's work on scalar and phaseless models. We include the
proofs here. For confinement of Gaussian projections with marks
we use \cite[Theorem~10]{ZS} in Appendix~\ref{sec:marked}.
Scalar bounds with an
oracle revealing other axes can be much too large. In the parity
example, revealing three signs turns a fourth into an ordinary
linear signal even when the joint block is inaccessible. Finally,
approximating random projections by Gaussian laws has precedents in
\cite{Reeves,pass}. The total variation comparison here needs
control even at arbitrarily small radii in a posterior conditioned
on real-valued adaptive measurements.

For unknown response laws, Zhang et al.\ \cite[pp.~233--234]{Zhang}
discuss moment calibration and nonparametric preprocessing for
spectral estimation. We study the stronger operational question
of matching both attainable matrices with the respective measurement
budgets, at each fixed law. The complexity of the search and the
sample size for a given accuracy may depend very strongly on the law.

\paragraph{Proof structure.}
We first analyze the score recursion and a finite Gaussian product
history. A robust spectral step and a refresh on a small independent
block allow further products on the original main sample. We use the
subquadratic converse to select one final orientation class, only
after constructing a finite list. The converse itself uses just a
supplied finite history. It compares the residual problem with an
independent Gaussian design, controlling rare events up to a stopping
date. To prove the lower ceiling we erase a whole latent block inside
this comparison. A bound on what the learner knows about that block
alone would not exclude indirect help on the remaining coordinates.
The appendices prove the local, determinant and change-of-measure
estimates on which both comparisons depend.

\paragraph{Reading the proofs.}
The example in Section~\ref{sec:onebit} uses just the two price and
prediction theorems above, and Proposition~\ref{prop:pass} for its
one-pass comparison. The training region in Section~\ref{sec:fitting}
has a separate proof. It uses the overlap bound for a joint span
and the actual forward fields of the construction, since overlap
alone cannot specify the fitted sample. Readers interested only in
the sample-size comparison can start at Section~\ref{sec:rounding}.
Its bound applies to other training objectives with the same
deletion property. Section~\ref{sec:jump-risk} translates the
two limiting experiments and the finite sample comparison into
bounds on prediction risk near a jump.

\section{Order and stability of the score iteration}\label{sec:order}

The posterior of $g$ given $Y_Q$ alone is normal with mean $Y_Q$
and covariance $R$. Put
\[
 D_Q=R^{-1}(\Cov(g\mid M,Y_Q)-R)R^{-1},\qquad \Psi(Q)=I(M;Y_Q).
\]
Here and below information is measured in nats. The density ratio
$h_Q(m,y)$ of the law of $M$ given $Y_Q=y$ to its marginal is the
integral of $\phi_R(g-y)/\phi_I(g)$ against the law of $g$ given $m$,
where $\phi_\Sigma$ denotes the centered Gaussian density. Its log
gradient and Hessian in $y$ are $b_Q,D_Q$. At singular $Q$ take
the Gaussian convolution versions, almost surely on the field
support. Couple ordered fields by independent Gaussian increments
of the covariance differences, with terminal value $g$.
Earlier fields are garblings of later fields. Convolution, also
differentiated in the mean, gives
\[
 \E[b_{Q'}\mid M,Y_Q]=b_Q\quad(Q'\suc Q),\qquad
 \E D_Q=-J(Q).
\]
The second equality follows by conditional variance. Coarsening
marks gives the analogous projection of the score. Thus $J$ and
the recursion increase in the covariance and the mark experiment.

For any $H\suc0$ along a segment below $I$,
\begin{equation}\label{eq:der}
 \partial_H\Psi(Q)=\tfrac12\tr(HJ(Q)),\qquad
 \partial_HJ(Q)=\E[D_Q H D_Q].
\end{equation}
For finite marks follow the Gaussian path of covariance speed $H$
under the independent mark measure. Both $h$ and $\nabla h$ have
zero drift by the backward heat equation. The It\^o corrections
of $h\log h$ and $\nabla h\nabla h^\top/h$ give respectively
$h b^\top H b/2$ and $hD H D$ after cancellation. Integration is
justified on compact intervals below saturation: for a finite mark
of positive probability a fixed bounded set in its conditional
Gaussian-coordinate law gives a lower bound $\exp[-C(1+\|y\|^2)]$
up to a constant. Splitting higher conditional moments at a large
multiple of $1+\|y\|$ gives polynomial growth, linear growth for
the score, and local Lipschitz continuity. For general marks,
increase finite partitions to a generator. Conditional moments
converge in every finite $L^p$ by martingale convergence, with
uniform bounds on compact parameter intervals by Jensen. The
information increases to the true information, bounded by
$-\frac12\log\det R$. Thus the integrated identities pass to the
limit. Increasing observations converge by the same martingale
argument. For decreasing interior approximations dominate by adding
an independent observation of precision $\epsilon I$ at the endpoint,
in precision coordinates $R^{-1}-I$. The conditional gain of
information is at most $r\epsilon/2$, so total variation and truncation
control all conditional moments. This gives the endpoint derivatives
and continuity. Equivalently, to treat arbitrary interior approaches
one can couple $(g,M,Z_Q)$ in total variation by conditioning on
$g,M$ and using the nonsingular Gaussian kernel, followed by moment
truncation.

\paragraph{At a saturated coordinate.}
Put $L=\ker(I-Q)$, move $g_L$ into $M$, and interpret all forms
involving inverses on $L^\perp$. If $Q_i\uparrow Q$ and the
partitions increase to the true marks, projected scores converge
in $L^2$ on $L^\perp$. Indeed for $u\perp L$ the variances of
$u^\top R_i^\dagger(g-Y_i)$ increase to $u^\top R^\dagger u$
by the variational formula $\sup_x(2u^\top x-x^\top R x)$.
The covariance with the endpoint variable is exactly the earlier
variance. Apply $L^2$ convergence and the nested conditioning
argument. In particular a limit of the iteration satisfies
\begin{equation}\label{eq:fixed}
 (I-Q)^\dagger-I=E+\beta J(Q)
 \quad\text{as forms on }L^\perp.
\end{equation}
Conversely if the left side dominates the right there, then
$Q_{\beta,E}\pre Q$. For any earlier iterate below $Q$ compare the
score forms up to the endpoint along the increasing chord. The
inverse of the next precision plus identity dominates $I-Q$ by
restricting the variational formula to $L^\perp$. This proves the
claim inductively. With finite marks no saturation occurs for bounded
parameters. Indeed $\Psi(qI)\le H(M)$ and monotonicity in
\eqref{eq:der} imply $(1-q)\tr J(qI)\to0$. Bound $J(Q)$ by
$J(qI)$ at the largest eigenvalue $q$ and use the recursion.

\paragraph{Closed spaces.}
A space $S$ is closed when $\E[g_{S^\perp}\mid M,g_S]=0$. This is
equivalent to $J(Q)$ being supported on $S$ for any one $Q$ of
range $S$ below $I$. Test the missing conditional means against
bounded mark functions and characters on $S$. Nondegenerate
Gaussian blurring is injective on finite signed measures by the
Fourier transform. More generally the space
$\mathcal D(S)=\ran J(Q)$ depends only on $S$. Its perpendicular
consists of $u$ for which
\begin{equation}\label{eq:herm}
 \E[(u^\top g)f(M,g_S)-\partial_{P_Su}f(M,g_S)]=0
\end{equation}
for every polynomial in $g_S$ with bounded mark multipliers.
Indeed test $u^\top b_Q$ against mark functions times
$\exp(i t^\top Y_Q)$ and integrate out the independent noise.
After removing the nonzero Gaussian factor this gives the character
version of \eqref{eq:herm} at frequency $Qt$. Gaussian tails
permit passage between polynomials and characters. In particular
$\mathcal D$ increases with inclusion.

On a closed $S$ the Hessian for a field supported there is block
diagonal by conditional expectation. Its missing block is
\[
 \Xi_Q=\E[g_{S^\perp}g_{S^\perp}^\top-I\mid M,Y_Q],\qquad
 \cL_Q(H)=\E[\Xi_Q H\Xi_Q].
\]
The map increases on positive arguments with more information.
Its norm on Frobenius space is an eigenvalue with a nonzero positive
eigenmatrix, by \cite[Lemma 8.1]{KMP}. One may see this by expanding
the quadratic form at $H=\sum s_i u_i v_i^\top$ in singular vectors
and using $2|ab|\le a^2+b^2$ on the two scalar factors
$u_i^\top\Xi u_j$ and $v_i^\top\Xi v_j$.

\begin{lemma}[Opening a missing space]\label{lem:open}
For finite marks, closed $S$ and
$B=\lim_{e\downarrow0}Q_{\beta,eP_S}$, either
$\beta\|\cL_B\|>1$ or $B\suc P_\gamma$ for every $\gamma<\beta$.
In the first case the strict inequality holds already at finite
depth for arbitrarily weak fixed positive precision on $S$, with
a finite coloring of the marks and fields.
\end{lemma}
\begin{proof}
In the second case put $A=Q_{\beta,eP_S}$ at small positive $e$.
Then $\gamma\|\cL_A\|<1$. On the missing space set
$W=(\Id-\gamma\cL_A)^{-1}(I)\suc I$.
The surplus $(I-A-tW)^{-1}-I-\gamma J(A+tW)$ has missing block
$tI+o(t)$ by \eqref{eq:der}, cross block $O(t)$ and block on $S$
at least $eI/2$ for small $t$. It dominates some positive multiple
of $I$. The supersolution bound followed by $t\downarrow0$ and
$e\downarrow0$ gives the assertion. The first case follows by
continuity and increasing finite partitions, using continuity boxes
on the stochastic field coordinates. Empty blocks require no inversion.
\end{proof}

\begin{lemma}[Approximation from below]\label{lem:partition}
For increasing generating finite partitions, let $P_{\beta,j}$ denote
the second location in the coarsened model. Then
$P_\gamma\pre \lim_j P_{\beta,j}\pre P_\beta$ for every $\gamma<\beta$.
Also $N_\alpha=N_{\alpha-}$, and finite marks and finite unseeded
depths at smaller aspects approximate $N_\alpha$ from below.
\end{lemma}
\begin{proof}
For a finite channel the space $S=\ran P_\beta$ is closed by the
interior fixed point identity. At almost every $e>0$ the increasing
matrix $A=Q_{\beta,eI}$ has a finite derivative, by polarization.
With $R=I-A$, differentiation along positive chords gives
\[
 A'=R^2+\beta R\,\E[D_A A'D_A]R .
\]
The positive map on the right sends the order unit $A'$ strictly
below itself. Its spectral radius on symmetric matrices is thus
strictly below one by the order-unit norm. Pass to zero and restrict
to the invariant missing block to get $\beta\|\cL_{P_\beta}\|\le1$.

Now let $B=\lim_j P_{\beta,j}$. The increasing supports stabilize
at $\ran B$. Conditional expectation gives closure for the full
marks. The missing conditional covariances converge in all finite
moments by the nested experiment, so $\beta\|\cL_B\|\le1$.
The projected fixed point identity holds on the unsaturated space.
On supported coordinates strictly below one the surplus at $\gamma$
is strictly positive by that identity. On missing coordinates
use the perturbation $tW$ of Lemma~\ref{lem:open} directly at $B$,
keeping perfectly observed coordinates in the marks. The compressed
supersolution gives $B\suc P_\gamma$. The other inequality is
monotonicity. Finally the finite iterates without initialization
are continuous from below jointly in aspect and mark partitions.
Take their increasing supremum to obtain both assertions about $N$.
\end{proof}

\subsection{First contact and strict crossing for one index}\label{sec:scalar}

With one latent coordinate and finite marks, set $a=1/\alpha$,
$I(q)=J(q)$ and $R_*(q)=(1-q)I(q)/q$ for $q>0$. Set
$R_*(0)=+\infty$ if $I(0)>0$, otherwise use the right limit
$\E[(\E[g^2-1\mid M])^2]$ by \eqref{eq:der}. Define
\[
 l=\inf\{q\in[0,1):R_*(q)\le a\},\qquad
 p^+=\inf\{q\in(0,1):R_*(q)<a\}.
\]
Then $P_\alpha=p^+$, $P_{\alpha-}=l$, while $N_\alpha=l$ if
$I(0)>0$ and zero otherwise. In fact at positive seed $e$ the
iteration first solves $q/(1-q)-\alpha I(q)=e$. Every solution
is in the strict set, and every fixed $q$ satisfying the strict inequality
is an upper bound on the iteration for all small enough $e$.
Take the limit, using absence of saturation. Now let $a$ decrease
to its target from above. Every point of weak inequality becomes
strict for the approaching values (use continuity at zero).
Every compact initial interval strictly before $l$ has a uniform
gap in the opposite direction. This proves the second identity.
The unseeded identity follows by iteration.

Thus for one Gaussian index the largest attainable absolute overlap
is bounded above by $\sqrt{p^+}$ and below by $\sqrt l$ at the
second price. The two agree at continuity. For centered
channels with $l>0$ the first ceiling also shows the need for the
logarithmic factor. The law of the fitted scores on the observed
rows is a further question. Even when neither rule learns a
direction, a deterministic unit vector has empirical mean score
tending to zero while the normalized sum of the feature rows
has empirical mean score tending to $\sqrt a$ for uninformative
marks. Section~\ref{sec:fitting} identifies the extra constraint
on this empirical fit and states the rank-one specialization.

\section{Three distinct prices for one bit and one fitted column}
\label{sec:onebit}

Here is a channel for which the three changes in the measurement
budget are necessary even for a single binary prediction problem.
The changes can also be seen on the training rows using one empirical
average. This latter statement uses no latent scores or additional
validation sample. Any held-out rows come from the original sample.
It is useful to distinguish the two conclusions. In prediction
we allow all decision rules. In training the objective is specified
in advance and evaluated on a fitted unit column.

For prediction call a target \emph{strictly separated} at price
$m_d$ if some $O(m_d)$ procedure has limiting lower accuracy strictly
above the target, and a common bound strictly below the target
holds for the limiting upper accuracy of every $o(m_d)$ procedure.
We require these statements also along subsequences. Thus the
asymptotic order of the minimum is determined without a convention
about the finite-dimensional value at an exact limiting plateau.

\begin{theorem}\label{th:onebit}
For a fixed two-index Gaussian model with one balanced binary mark,
analytic conditional probabilities bounded away from zero and one,
and a fixed sampling aspect, there are three fixed success
probabilities strictly between $1/2$ and $1$ for predicting one
new bit. These targets are strictly separated. The minimum costs
in scalar measurements at the three levels, in increasing order, are
\[
                          \Theta(d),\qquad
             \Theta(d\log d),\qquad \Theta(d^2).
\]
For the very same model there is one bounded Lipschitz function
$F$ such that fitting a single unit column $h$ to exceed three
successive fixed positive thresholds in
\[
                  \frac1n\sum_i M_i F(x_i^\top h)
\]
has the same three costs. The lower bounds for this fitting claim
hold for success bounded away from zero, the upper bounds with
probability tending to one. They hold also with the average
replaced by the conditional mean score on a fresh row given the
realized model and fit.
\end{theorem}

\begin{proof}
Take a large fixed integer $L$ and put
\[
 \delta=L^{-1/2},\qquad \omega=L^{-3/8},\qquad
 a=\alpha^{-1}=L^{-5/2},\qquad \kappa=1/8 .
\]
For independent normal scores $g_1,g_2$ give the bit $M\in\{-1,1\}$
conditional mean
\begin{equation}\label{eq:onebit}
 \kappa\left\{\tfrac{\delta}{8}\sin g_1+
  \delta(\cos g_2-e^{-1/2})+\cos(Lg_2)-e^{-L^2/2}\right\}.
\end{equation}
The mean is centered and has absolute value below $1/2$ for all
large $L$. We give bounds for large $L$ to exhibit the strict gaps,
then fix it before letting dimension increase.

\paragraph{Locations.}
For diagonal $Q=\diag(q_1,q_2)$ the conditional mean of the bit
given $Z_Q=y$ is $m(y)$, obtained from \eqref{eq:onebit} by replacing
each trigonometric term of frequency $k$ on axis $i$ by that term
at $\sqrt{q_i}y_i$ multiplied by $e^{-(1-q_i)k^2/2}$.
The constants are unchanged. Symmetry under reflection of the
second axis makes $J$ diagonal, with entries
\[
       J_{ii}=\frac1{q_i}\int\frac{(\partial_i m)^2}{1-m^2}\,d\gamma_2
\]
using continuous limits at zero, where $\gamma_2$ is standard
Gaussian measure. This follows by differentiating the conditional
density ratios $1\pm m$ in $y_i$.
In particular for absolute constants $C,c>0$,
\begin{align}
 J_{11}&\ge c\delta^2, \nonumber\\
 c\delta^2 q_2\le J_{22}&\le
            C(\delta^2+L^2 e^{-(1-q_2)L^2}),\qquad
                       J_{22}\big|_{q_2=0}=0. \label{eq:onebitJ}
\end{align}
For the second lower bound drop the denominator. The two sine
terms in the derivative have nonnegative Gaussian inner product,
and $\E\sin^2(\sqrt q\,Y)\ge c q$ on $[0,1]$ for standard $Y$.
For the first use $\E\cos^2(\sqrt q\,Y)\ge1/2$.

Both locations are diagonal. In the unseeded iteration the second
component stays zero. The first reaches $1-O(a/\delta^2)$ already
on the first step. In the seeded iteration the second component
from any sufficiently small positive seed stays below
\[
                        q_*=1-L^{-3/2}c_0
\]
for a fixed sufficiently small $c_0>0$. Indeed
$J_{22}(1,q_*)\le C'\delta^2$ holds uniformly in the first
coordinate, with the endpoint understood by a limit. The strict
inequality $J_{22}<a q_* /(1-q_*)$ there gives a barrier by
monotonicity. The first coordinate may be bounded by one.
Conversely the positive-seed fixed point satisfies
$q_2/(1-q_2)\ge c\alpha\delta^2 q_2$, hence
$q_2\ge 1-C''a/\delta^2$ even in the limit of vanishing seed.
All these estimates persist if the aspect is changed by a sufficiently
small factor. They hold for both one-sided values as appropriate,
including the left limit used for attainment.

\paragraph{Predicting an independent bit.}
Use advantage in the units $\E[M\widehat M]$ for
$\widehat M\in\{-1,1\}$. With $Z_Q$ available the best value is
$\E|m(Z_Q)|$. Theorem~\ref{th:pred} gives the upper and
attainable comparisons at the indicated locations without clean
calibration. At $o(d)$ cost the upper value is zero. At $O(d)$
the value can approach
$\kappa(\delta/8)(\E|\sin Y|+o_L(1))$, and at $o(d\log d)$
it is at most $\kappa\delta/8$ in the limit. At $O(d\log d)$
test against the bounded statistic $\cos y_2$ on the attainable
experiment, using a random sign of that conditional mean.
Its value is at least
\[
       \kappa\delta\{e^{-1}(\cosh 1-1)-o_L(1)\}.
\]
Indeed the low-frequency centered covariance is
$e^{-1}(\cosh\sqrt{q_2}-1)$ and the high-frequency covariance
is nonnegative. Since $e^{-1}(\cosh 1-1)>1/8$, the second price is
necessary for some fixed target. At $o(d^2)$ the bound $q_2\le q_*$
gives a ceiling $C\kappa\delta$ by the exponential damping of
frequency $L$.

With all entries choose a unit $h$ maximizing the empirical mean of
$M_i\cos(Lx_i^\top h)$ up to arbitrarily small tolerance. This
is feasible by a countable dense search. The difference between
the empirical and population means uniformly over $h$ is at most
$C_1(1+L)\sqrt a+o_d(1)$ with high probability. Indeed conditional
on the frame, symmetrization and Rademacher contraction after
subtracting the constant at zero bound the expectation by
$C_1(1+L)\sqrt{d/n}$, and bounded differences give concentration.
Here the population mean uses the realized frame. The true second
column attains at least $\kappa(1/2-o_L(1))$ there. As
$L\sqrt a\to0$, the fitted column gives a value bounded below by
an absolute positive constant on an independent row, using the
same randomized sign rule. This proves the prediction assertion.

\paragraph{One observed average.}
Set
\[
                  F(y)=\sin y+\cos y+\omega\cos(Ly).
\]
The same uniform estimate for this statistic costs only
$O((1+\omega L)\sqrt a)=o_L(\delta)$. Let $z_i$ be the inner
product of $h$ with latent column $i$. Write
$C_{k,b}(z)=e^{-(k^2+b^2)/2}(\cosh(kbz)-1)$.
Gaussian integration gives the population score exactly as
\[
 \kappa\Big\{\tfrac{\delta}{8}e^{-1}\sinh z_1
       +\delta C_{1,1}(z_2)+ C_{L,1}(z_2)
       +\omega\delta C_{1,L}(z_2)+\omega C_{L,L}(z_2)\Big\}.
\]
The mixed frequencies cost $O(e^{-(L-1)^2/2})$. The last term
is negligible relative to $\delta$ when $z_2^2\le q_*$, even with
a small fixed slack of half $1-q_*$. By Theorem~\ref{th:prices}
the first three budget classes $o(d),o(d\log d),o(d^2)$
therefore have ceilings, respectively,
\[
     0,\qquad \kappa\delta\,e^{-1}\sinh(1)/8,\qquad C_2\delta
\]
up to $o_L(\delta)$ and arbitrarily small fixed tolerances. These
bounds apply simultaneously to all fitted columns of any one
allowed rule by applying the bound to its reported space when
this space has dimension $o(d)$.

The $O(d)$ construction reports a plane with a direction of
$z_1$ arbitrarily close to $1-O(a/\delta^2)$ or better.
At the second price a plane contains a direction with $z_2$
that close to one, and we may choose its sign to make $z_1$
nonnegative, since the dependence on $z_2$ is even. Up to
$o_L(\delta)$ the corresponding lower scores are at least
\[
             \kappa\delta e^{-1}\sinh(1)/8,\qquad
             \kappa\delta e^{-1}(\cosh(1)-1).
\]
The second constant strictly exceeds the first. To implement the
choice, read the two projections of the whole sample at cost $2n$,
and maximize the observed average in the resulting plane up to
arbitrarily small tolerance. The uniform estimate applies despite
using the same rows. With unrestricted reads perform the same
maximization on the whole sphere, where the second true column
alone gives at least $\kappa\omega(1/2-o_L(1))$. This exceeds the
last ceiling since $\omega/\delta\to\infty$. Population and training
scores differ by $o_L(\delta)$ in all comparisons.

For example the same three numbers in advantage units and in
fitting-score units are
\begin{equation}\label{eq:targets}
           \frac{\kappa\delta}{40},\qquad
           \frac{3\kappa\delta}{20},\qquad
           \frac{\kappa\omega}{4}.
\end{equation}
For the prediction targets convert advantage $u$ to accuracy
$(1+u)/2$. Indeed $\E|\sin Y|\ge(1-e^{-2})/2$,
$e^{-1}\sinh(1)/8=(1-e^{-2})/16>1/40$, and
$e^{-1}(\cosh(1)-1)=(1-e^{-1})^2/2>3/20$.
The last inequality follows already from $e>5/2$.
Choose $L$ large once, then choose tolerances strictly inside
the gaps. All little-oh in $L$ here denotes a bound tending to
zero after the dimension limit.
If a lower price in order were possible along a subsequence, the
corresponding little-oh converse on it would preclude the target.
This proves the claimed orders.
\end{proof}

In particular the three prices here do not rely on an unrestricted
statistical characterization of fitting, on equality at a critical
aspect, or on the more detailed training-law comparison. In the
same construction, dropping the sine term from both channel and
statistic leaves a single even index and the last two improvements.
The unseeded plateau then remains zero, and the two bounds
\eqref{eq:onebitJ} on the cosine coordinate and all its constructions
still apply.

\begin{corollary}[Why two indices suffice and one can fail]
The two-index example can be taken at a common continuity aspect.
For that choice, the best accuracy for predicting the very same bit
in one pass with $o(d^2)$ retained bits lies strictly between guessing
and an accuracy attainable at $O(d)$ reads. No one-index Gaussian
binary channel at a common continuity aspect with the same prediction
rights has all three strictly separated scalar measurement prices
of Theorem~\ref{th:onebit}.
\end{corollary}
\begin{proof}
Allow an arbitrarily small fixed relative change of aspect in the
proof and avoid the countable exceptional set. Only the first
coordinate has nonzero conditional mean. The second is conditionally
centered even after disclosing the first, so both the one-pass
location and $N_\alpha$ have only the first axis. Proposition~\ref{prop:pass}
gives strict order of the two scalar locations on it. At either
positive location the posterior mean of the bit is a positive
multiple of $\sin(\sqrt{q_1}y_1)$. It changes sign on open sets,
and the Gaussian degradation from the stronger to the weaker
observation has positive conditional density everywhere. Therefore
the mean absolute posterior bias strictly increases, and it is
positive even for the weaker observation. This is a strict statement
for the fixed model. No uniform lower bound on the improvement as
$L$ grows is needed.

For a single index with zero conditional mean score the entire
linear regime gives only the marginal mark experiment. Otherwise
Section~\ref{sec:scalar} gives $N_\alpha=P_\alpha$ at continuity.
Thus at least one of the first two strict improvements in prediction
is impossible by Theorem~\ref{th:pred}. This comparison concerns
prediction of the channel mark on a fresh row after training,
without an auxiliary task or a changing target. It leaves open
the cost of hitting a limiting plateau exactly in finite dimension.
\end{proof}

\section{A finite history and its cost under independence}\label{sec:prefix}

We use a fixed number of matrix products, invoking Gaussian regression
at each product. In a construction on a closed block use the marginal
channel on that block and $E=eI$ with $e>0$ there. In an upper bound
use $E=0$ and marks strengthened below. For this section write the
aspect as $\beta$ and $V$ for the active frame. If present, condition
also on the omitted columns and their true scores. Let
\begin{align*}
 W&=VE+d^{-1/2}Z E^{1/2},\qquad A_0=E,\qquad R_i=(I+A_i)^{-1},\\*
 Q_i&=I-R_i,\qquad J_i=J(Q_i),\qquad A_{i+1}=E+\beta J_i
\end{align*}
for fresh standard Gaussian $Z$. This start has the same limit as
the iteration from zero by interlacing. With field vectors written
as rows let
\begin{align*}
 U_0&=W,\qquad F_i=U_iR_i,\qquad Y_0=XF_0,\qquad B_i=b_{Q_i}(M,Y_i),\\*
 U_{i+1}&=W+X^\top B_i/d+F_i\beta J_i,\qquad
 Y_{i+1}=XF_{i+1}-B_iR_{i+1}.
\end{align*}
Use the rowwise transpose convention for the scores. Assume
$J_0$ and the increments $J_{i+1}-J_i$ are positive definite.
This holds if an independent positive fraction of the marks give
$g$ exactly. It holds also for finite marks with $E=eI$ on a block
satisfying $\mathcal D(S)=S$. Indeed positive innovation follows
inductively: zero directional score increment forces the later
directional score to be constant in its field given each mark by
the strictly positive conditional Gaussian densities. A nonzero
constant is impossible since the conditional probability of that
mark is bounded along every line. Zero contradicts positive
definiteness on the block by \eqref{eq:herm}.

For the converse let each conditional score law $g\mid M$ be supported
in a fixed ball or be a disclosed point. We also allow a triangular
perturbation replacing $XV$ by $\sqrt{1-\lambda}\,G+\sqrt\lambda Z'$
where $G$ consists of the original scores used to generate the
marks, $Z'$ is independent standard Gaussian and $\lambda\to0$.
Use the unmodified iteration. On compact parameter sets below
saturation the scores then have linear growth in the field and
disclosed point and are uniformly Lipschitz in the field by the
bounded-support or point representation. For finite marks use the
local version in Section~\ref{sec:order}.

\begin{lemma}\label{lem:prefix}
At fixed depth, put $C_i$ equal to $U_i$ projected off the entire
latent frame. For $i\le j$, in probability,
\[
 V^\top U_i\to A_i,\quad C_i^\top C_j\to A_i,\quad
 V^\top F_i\to Q_i,\quad F_i^\top F_j\to Q_i,\quad
 B_i^\top B_j/n\to J_i.
\]
The row arrays including all true scores, marks, and fields through
$j$ couple in empirical root mean square to independent tuples with
the same marks and scores, and ideal fields $Q_i g+R_i z_i$ where
$z_i$ are centered Gaussian independent of all scores and marks,
$\E z_i z_j^\top=A_i$. These are the nested fields. Omitted frame
columns have vanishing inner product with the $F_i$. Conditional on
the full frame, scores, marks, seed and history, the design on the
rectangle off both the full frame and $F_0,\ldots,F_j$ on the right
and off $B_0,\ldots,B_{j-1}$ on the left is still standard Gaussian
in orthonormal coordinates.
\end{lemma}
\begin{proof}
Given the frame and its score columns the perpendicular matrix is
Gaussian. Each adaptive product fixes a new Gaussian rectangle along
directions determined by earlier replies. The unmeasured rectangle
retains its independent Gaussian law by induction. The initial
assertions follow from the seed and one forward product. Omit the
zero initial directions if $E=0$. Put $B_{-1}=0$ and
$N_i=XC_i-B_{i-1}$. Up to negligible projections on omitted columns,
$Y_i=XV(V^\top F_i)+N_iR_i$. In the proposed coupling,
integration by parts, $\E D_i=-J_i$ and $\E[Y_i b_i^\top]=0$ give
\[
 \E[g b_i^\top]=R_iJ_i,\qquad
 \E[z_l b_i^\top]=-A_{\min(i,l)}R_iJ_i.
\]
The score cross Gram follows from nesting. The first identity gives
$V^\top U_{i+1}\to E+\beta J_i$ using $Q_i+R_i=I$. On omitted
columns the cross terms vanish by closure and independence of $z_i$.
Testing against $C_l$, $l\le i$, the term from $N_l$ cancels
$C_l^\top F_i\beta J_i$. The remaining terms are $E$ from the seed
and $\beta J_{l-1}$ from the preceding message, taking $J_{-1}=0$.

Outside the $C$ history the perpendicular transpose innovation has
independent rows in an orthonormal basis with covariance
$B_i^\top P_{B_{<i}}^\perp B_i/d^2$. The score regression on the
past is $B_{i-1}+o_{\Prob}(\sqrt n)$ by the nested Gram. Thus
$C_{i+1}-C_i$ has limiting Gram $\Delta A_{i+1}=A_{i+1}-A_i$
and negligible past projection. This also proves the $F$ formula
since $R_i(A_iA_j+A_i)R_j=Q_i$ for $i\le j$.

The forward product $X(C_{i+1}-C_i)$ projects on the history of $B$
through $i$ as $B_i-B_{i-1}+o_{\Prob}(\sqrt n)$. Indeed test against
$B_l^\top/d$ by the transpose equation. Only $l=i$ contributes
$\Delta A_{i+1}$. Off the left span the conditional mean has
vanishing empirical norm by the $C$ regression. The fresh centered
Gaussian array has covariance tending to $\Delta A_{i+1}$ and its
bounded-dimensional left projection has vanishing empirical norm.
It therefore couples to the independent innovation of $N_{i+1}$.
This proves the induction. Fixed positive innovation Grams give
continuity of the requisite projections. Linear growth and compact
continuity pass empirical square errors through the finite list of
score functions by truncation. The triangular change of latent scores
itself has vanishing empirical square error. In particular no
continuity of the mark kernel is required.
\end{proof}

\begin{lemma}[Observable price]\label{lem:price}
For $E=0$ and the strengthened marks, at any fixed depth $j$ there
are observable tests passed with probability tending to one in
the planted law, also with the indicated perturbation, whose
probability under independent marks and design is at most
\begin{equation}\label{eq:price}
 \exp\{-n\Psi(Q_j)-\tfrac d2(\tr Q_j+\log\det R_j)+\delta n\}
\end{equation}
for any fixed $\delta>0$.
\end{lemma}
\begin{proof}
Test the $F,B$ Grams and the field statistics below to small fixed
tolerances. No frame, true score or perpendicular component enters
these tests. At transpose step $i$ the part of $U_i$ off the right
history has independent Gaussian rows under the reference, with
covariance close to $\Delta A_i/d$ on the tested past. Its required
Gram by regression is
\[
 R_i^{-1}\Delta Q_iR_i^{-1}
   =\Delta A_i+\Delta A_iR_{i-1}\Delta A_i .
\]
Comparison of Gaussian densities with covariance set equal to this
target Gram divided by $d$ gives negative log cost at least
\[
 \tfrac d2\big\{\tr(R_{i-1}\Delta A_i)-
              \log(\det R_{i-1}/\det R_i)\big\}
\]
up to arbitrarily small multiples of $n$. The bounded loss of row
dimension does not affect the rate.

For the forward reply the increment $Y_i-Y_{i-1}$ off the preceding
$B$ span has normalized mean arbitrarily small and covariance near
$\Delta Q_i$, by right regression. Require its full-array projection
on that left span to approach $B_{i-1}\Delta Q_i$. This follows
under the planted law by Gaussian integration by parts in the new
field increment weighted by $h_{Q_i}$ and the nested score identity.
Test bounded empirical second moments and require the average
of the log ratios
$h_{Q_i}(M,Y_i)/h_{Q_{i-1}}(M,Y_{i-1})$ to approach the information
increment. With a centered unprojected Gaussian increment of
covariance $\Delta Q_i$ the product of these ratios has expectation
one conditional on the fixed past. Small errors in complementary
mean and covariance cost arbitrarily little per row on bounded
empirical norm sets. Thicken the required projection to a ball of
small radius times $\sqrt n$ in its bounded-dimensional span.
Linear growth of the log gradients changes the average by arbitrarily
little. The unprojected law gives that ball mass at least
$\exp\{-\frac n2\tr(\Delta Q_i J_{i-1})-\delta' n\}$ at sufficiently
small tolerances for each $\delta'>0$. Dividing by this probability
shows that the forward cost is at least the information increment
times $n$ less this projection saving, up to the same adjustable
errors. Multiply conditional bounds, including bounds above one.
Now $\beta J_{i-1}=A_i$ and
$R_{i-1}\Delta A_i-\Delta Q_i A_i=R_i A_i-R_{i-1}A_{i-1}$.
Telescoping proves \eqref{eq:price}.
\end{proof}

\section{A conditional spectral step}\label{sec:lift}

We need a specific collection of directions in the signal space.
A single eigenvector with positive overlap could leave out some
of these directions, and even the largest outlier could be the
wrong one. We give the perturbation argument in detail.

\begin{lemma}[A whole space after recoloring]\label{lem:lift}
Suppose $n/d\to\beta>0$. In an unknown orthogonal basis write an
ideal row array as $[S,A,Z]$. The signal $S$ has $\ell$ columns,
the auxiliaries $A$ have bounded fixed width, and $Z$ is standard
Gaussian independent of $S,A$ and a finite coloring with frequencies
tending to $\pi_j>0$. Within each color assume
\[
 S_j^\top S_j/n\to\pi_j C_j,\quad S_j^\top A_j/n\to0,
 \qquad \|A\|/\sqrt n=O_{\Prob}(1)
\]
with a deterministic high-probability norm bound and uniformly
integrable squared row norms for $S,A$ in probability. Specifically,
for every $\delta>0$ the maximum normalized sum of squared row norms
over sets of size at most $c_\delta n$ is at most $\delta$ with
probability tending to one for some $c_\delta>0$.
Here $C_j$ are conditional second moments for a finite-color channel
on a standard Gaussian in $\R^\ell$. Assume
$\beta\|\cL\|>1$ where
$\cL(H)=\sum_j\pi_j(C_j-I)H(C_j-I)$.
Let the columns of $U$ be an orthonormal basis of the range of a
maximal-rank positive Perron eigenmatrix, and put $p=\rank U$.

With $O(d\log d)$ scalar reads there is an observable space of
bounded dimension containing a bounded array of $p$ columns whose
signal coordinates approximate $U$ and whose auxiliary coordinates
approximate zero. For any fixed accuracy the assertion holds with
probability tending to one even with sufficiently small fixed
operator error after normalization by $\sqrt n$ and an arbitrary
sufficiently small fixed fraction of changed colors. Changes may
depend on $Z$. Use a fresh start independent of all changes.
\end{lemma}
\begin{proof}
Write $Q_j=U^\top C_jU$ locally, $T_j=I-Q_j^{-1}$, $T$ the
block diagonal array of those weights, $D=Z\otimes I_p/\sqrt n$,
$P=D^\top TD$ and $x=1/\beta$. All vectorizations stack rows.
For independent colors of law $\pi$ independent of $Z$, the top of
$P$ stays below $x$ by a fixed gap with high probability. The
feature partial trace divided by $n$ of $(z-P)^{-1}$ tends to
$L(z)=-M_\beta(z)/\beta$ in the notation of
\cite[Definition 2.11, Corollary 2.14 and Propositions 3.1--3.2]{KMP},
with $0\prec L(x)\prec I$. Here the number of noise columns differs
from $d$ by a constant. The cited conditions A.1, A.2, A.4, A.5
hold: dimensions are fixed, weights bounded, and all $C_j\succ0$
by absolute continuity and positive frequencies. Evaluation of the
positive eigenmatrix equation on its kernel shows each $C_j-I$
preserves the kernel. Hence $C_jU=UQ_j$, and some $Q_j\ne I$ by
the nonzero eigenvalue. In particular the weights are nontrivial.
To evaluate the trace at $x$, first use $x+i\epsilon$. On the
fixed-gap event the resolvent identity bounds the norm difference
of the normalized partial traces by $C\epsilon$ divided by the
squared gap, uniformly in dimension. Take the dimension limit
before $\epsilon\downarrow0$. We use the root and the gap of
Corollary~2.14, without its extra simplicity hypothesis for an
explicit one-eigenvector overlap formula.

\paragraph{The noise gap under sparse changes.}
First use reference counts sampled from the multinomial law
independently of $Z$, matched to the original colors on all but
$o_{\Prob}(n)$ positions before generating $Z$. Only counts matter
for the noise law by permutation symmetry. Write $R=(x-P)^{-1}$
and $K=DRD^\top$ for these reference colors. The average diagonal
block of $K$ within group $j$ tends to
\[
               K_j=(L^{-1}-T_j)^{-1},\qquad L=L(x).
\]
For large positive $z$ remove a single row block. On the Gaussian
norm event all such resolvents are bounded. Gaussian quadratic
concentration and a union bound replace the row contraction of the
deleted inverse by the partial trace, unchanged up to $o(1)$ by
a bounded rank update. Reinstating the row gives the displayed
formula at $z$. Continue the group averages after clearing
denominators to $x$. Indeed noise confinement gives a common open
connected neighborhood of the real interval with bounded resolvents,
and on further almost sure subsequences bounded analytic functions
are identified there by countably many tests with an accumulation
point at large $z$. At $x$ invertibility follows from $L\prec I$
and $T_j\prec I$. This argument uses no deleted inverse near $x$.

Uniformly on sets $E$ of $o(n)$ rows, $K_{EE}$ differs by $o_{\Prob}(1)$
in operator norm from the corresponding block diagonal array of
$K_j$. Insert independent Haar rotations within the reference groups.
The law is unchanged. For any fixed vector the rotated form
concentrates about the corresponding block-trace form with exponential
tails at fixed tolerance. Indeed in each group only $p$ fixed
vectors are rotated, so one can normalize a Gaussian array of fixed
width by its Gram and apply Gaussian quadratic concentration conditional
on the bounded matrix. The log size of $1/4$-nets on supports of
size $k$ is $O(k\log(en/k))$. The same argument gives any fixed
accuracy on all sufficiently small positive fractions.
Majorize all replacement weights by $I$. The positive update has
sandwiched resolvent
\[
              (I-T_E)^{1/2} K_{EE}(I-T_E)^{1/2}
\]
of norm strictly below one, with fixed slack because
$K_j^{-1}\succ I-T_j$. Hence the new $x-P$ dominates a positive
multiple of its old value. This covers both count mismatches and
additional changes. The finite family bounds the absolute weights,
so a small normalized operator error also preserves the gap.
Interlacing leaves at most $p(\ell+\dim_{\rm col} A)$ eigenvalues
of the full weighted matrix above $x$ minus a fixed margin, where
$\dim_{\rm col} A$ here counts auxiliary columns.

\paragraph{A vector at the specified root.}
Take $Y=S/\sqrt n\otimes I_p$. Group rotations and polarization
give
\[
 Y^\top(T+TKT)Y\ \longrightarrow\
       \sum_j\pi_j C_j\otimes B_j,\qquad
 B_j=T_j+T_jK_jT_j=(I-T_jL)^{-1}T_j .
\]
The analogous auxiliary-signal block vanishes. In fact the group
rotation averages kill off-group terms and replace on-group terms
by their normalized traces. The original color Gram assumptions
still hold after count matching by the tail modulus. The partial
trace of $(x-P)R=I$ gives
$xL-\sum_j\pi_j B_j L=xI$ using $T_jK_j=B_jL$. Also
$[Q_j(I-L)+L]B_j=Q_j-I$. Since $\sum\pi_j Q_j=I$,
\[
  \sum_j\pi_j C_j U(I-L)B_j
        =-U L\sum_j\pi_j B_j=xU(I-L).
\]
Thus for the weighted matrix of $[S,A,Z]\otimes I_p/\sqrt n$,
the vector with signal coordinates $v=\vecop(U(I-L))$,
zero auxiliary coordinates and noise coordinates $RD^\top TYv$
has bounded norm and residual $o_{\Prob}(1)$ at $x$ by the Schur
equation. There is no simple-root assumption.

The normalized fitted row vector of this approximate eigenvector
has small mass on small supports. Within a reference group its
conditional law is invariant under rotations fixing the columns of
the restricted $S$. The component in those columns has bounded
coefficients in the normalized basis by the positive Gram limit and
thus the required tail modulus. In the complement each column has
bounded length and uniform orientation, giving the same conclusion
by normalized Gaussian representation. It follows that arbitrary
allowed changes of weights change the residual by an arbitrarily
small amount. Operator perturbations have the same property.

\paragraph{Extraction and wide lists.}
Shift by a fixed scalar to make the full weighted operator positive
on the norm event. Apply $C\lceil\log(ed)\rceil$ powers to a fresh
Gaussian block of width at least the fixed outlier count. For a
noise gap $g_0$, cancel unwanted coordinates above $x-g_0/2$ in
the analysis by right inversion of the Gaussian start on those
eigenvectors. This inverse has at most polynomial norm with high
probability, and the other eigenvalues after shifting are a
factor strictly below the shifted values within $g_0/4$ of $x$.
The approximate eigenvector has norm outside that window at most
four times its residual divided by $g_0$. Hence the powered span
approximates it to the required accuracy. Reshape the retained
vectors and take all column spans. Right multiplication by
$(I-L)^{-1}$ gives the desired coordinates. A finite coefficient
net in this bounded space suffices. Each power uses two products
of the observed array with boundedly many columns, costing $O(d)$.

For width $k\ge d$ use a block of width $l$ comparable to $k/d$,
at least the fixed outlier count and capped at a small multiple
of $d$. For $l/d\to0$ the inverse on the outliers has norm at most
$(d/l)^a/\sqrt l$ with high probability for any fixed $a>0$, by
the Gaussian law in bounded row dimension. The whole start has
norm $O(\sqrt d)$. Thus $C(1+\log(d/l))$ powers rounded up suffice.
If $l/d$ is bounded below, $l\to\infty$ and a sufficiently large
constant gives any required accuracy. To keep the final candidate
dimension bounded, compress the weighted operator to the powered
span with one more product and retain Ritz vectors above
$x-g_0/2$ in unshifted units. The projection of the approximate
vector still has small residual by bounded operator norm, hence
small discarded component. Interlacing bounds the retained count.
Each block product fits a bounded number of lists. All dimension
and product limits can be imposed even on failures by truncation.
\end{proof}

\section{Obtaining the seed without supplied information}\label{sec:seed}

In this construction all preliminary errors may be made smaller
than any fixed positive tolerance with probability tending to one.
Population constants are fixed before dimension grows. We first
work with finite marks and reserve a fixed positive fraction of the
sample for each of at most $r$ refreshes.

\paragraph{From an approximate cross Gram to a Gaussian seed.}
Suppose $H$ is observable with bounded norm and a fixed number of
columns, and that $V^\top H$ is close to a prescribed $A$ of range
$S$. There may be a finite list of such candidates with just one
good member, identifiable in the analysis before the next fresh
block. On that block, of size $m=\lfloor\rho d\rfloor$, generate
\[
 z=sH^\top x+(I-s^2 H^\top H)^{1/2}\xi,\quad L=sA,\quad Q=LL^\top
\]
with independent Gaussian $\xi$ and $s$ a small constant. At exact
alignment $Lz$ suffices for the Gaussian observation of $g$.
Writing $b=b_Q(M,Lz)$, regression gives
\[
 \E[x\mid M,z]=sHz+(V-sHL^\top)b,\qquad
 \E[x b^\top]=(V-sHL^\top)J(Q).
\]
Close alignment changes the second identity and the score Gram by
arbitrarily little, by coupling $(g,z)$ with unchanged mark given
$g$, continuity of Gaussian regression away from unit correlations
and the growth bounds on $b$. This includes zero columns for the
initial mark-only step.

Let $U$ have orthonormal columns spanning $\mathcal D(S)$. Using
the fresh design and score array form
\[
 W_0=(X^\top b/m+sHL^\top J(Q))J(Q)^\dagger U .
\]
On the span of $V,H$ it approximates $VU$ by the conditional law
of large numbers. Let $P_*$ project onto this span. Given the
preceding sample and $V$, reveal the fresh rows projected onto
this span, their marks and the auxiliary $\xi$'s. This determines
$A_*=bJ(Q)^\dagger U/m$. In orthonormal coordinates on the
complement the rows of $(I-P_*)X^\top A_*$ are still independent
centered normals with covariance $A_*^\top A_*$. By the score Gram
estimate, $d A_*^\top A_*$ is within any prescribed tolerance of
$C=\rho^{-1}U^\top J(Q)^\dagger U$, positive definite on the new
columns, with probability tending to one.

For the coupling, multiply these perpendicular rows on the right
by $(A_*^\top A_*)^{-1/2}$ and fill the missing directions with
independent standard normals. If the Gram is singular, use a fresh
standard Gaussian array instead. This choice is made before viewing
the perpendicular rows. In either case the resulting array $Z_1$
is conditionally standard Gaussian. Choose $e>0$ with $eC\prec I$.
The learner adds $d^{-1/2}Z_2(e^{-1}I-C)^{1/2}$ to $W_0$ using
independent standard Gaussian $Z_2$, then multiplies by $e$. The
bounded-dimensional fill costs $o_{\Prob}(1)$ after scaling.
By continuity of the covariance square root, the result couples to
\begin{equation}\label{eq:refresh}
                         eVU+\sqrt{e/d}\,Z
\end{equation}
within any fixed small error. Here
$Z=\sqrt e\,[Z_1 C^{1/2}+Z_2(e^{-1}I-C)^{1/2}]$
is standard Gaussian independent of the main sample and $V$.
Even when the approximation fails we keep this same ideal noise.
The learner never needs $P_*$. The member to be analyzed was
designated before this block, with a default on failure, so the
argument allows the previous fit to use the main sample.

\paragraph{Linear cost.}
Starting at zero replace $S$ by $\mathcal D(S)$ until it stabilizes.
The spaces are nested by \eqref{eq:herm} and grow at most $r$ times.
The finite iterate ranges show that the final space is $\ran N_\alpha$
at every positive aspect. It is the least closed space. At each
increase use \eqref{eq:refresh}, dividing by $e$ when an approximate
cross Gram is needed. On the final space use the finite product
history with this weak seed on the main sample. A sufficiently long
fixed history dominates any prescribed finite unseeded iterate
up to arbitrarily small error. Indeed its covariance iteration
starts above the unseeded one, and the span of the final $F$ has
matrix approaching the corresponding $Q$ by Lemma~\ref{lem:prefix}
and inversion of its active Gram. If the space is empty use arbitrary
padding. For general marks invoke Lemma~\ref{lem:partition} with
a slightly smaller main aspect. All these products have linear cost.

In fact oriented coordinates are available. In a prescribed basis of
the final active space use $F(F^\top F)^{-1/2}$ and fill orthogonal
columns at random, rotating back to the original coordinate order.
The cross Gram approaches the prescribed square root. To obtain
two-sided approximation to $N_\alpha$, one may take $e$ small at
the main aspect $\beta<\alpha$. On the mean space of that finite
channel the seed limit $Q_{\beta,eI}$ is below $N_a$ for any
$a>\beta$ and sufficiently small $e$. On the unsaturated part of
this space $J(N_a)$ is positive definite by \eqref{eq:fixed}, so
the supersolution comparison applies. Take $a<\alpha$. In particular
there is no need to tell the learner which of several spectral
orientations is correct.

\paragraph{When the next direction needs a covariance.}
Use main aspect $\beta$ and comparison aspect $\gamma<\beta$.
At a stopping space $S=\mathcal D(S)$ apply Lemma~\ref{lem:open}.
In its stable case use a weak seed and fixed depth on $S$ to get
one candidate with matrix at least $P_\gamma$ up to tolerance.
In the unstable case use the prescribed weak seed, depth and finite
colors of $(M,Y)$ from that lemma. For $S=0$ use the empty history.
On the missing latent coordinates the color second moments are
precisely those of Lemma~\ref{lem:lift}, with strict excess.

Here is the required product oracle after the prefix. Write
$\cF,\cB$ for the spans of queried right and left columns through
the final forward product, including the initial seed on the
right. Since $X^\top\cB\subseteq\cF$, use
\[
               (X+P_\cB Z_{\rm fill})(I-P_\cF)
\]
with independent Gaussian fill. This replaces the known left
projection in the remaining rectangle. Conditional on the ideal
history, all latent columns and scores, the part perpendicular to
both the frame and $\cF$ on the right now gives independent standard
Gaussian noise columns by Lemma~\ref{lem:prefix}. Residualize the
missing frame against $\cF$ and orthonormalize. This changes it by
$o_{\Prob}(1)$ before normalization of products. Residualize the
active columns against both. Their limiting Gram is $I-Q_{\rm last}$
on the active block by the nested right Grams. The images of the
resulting columns are linear combinations of scores, fields and
messages with convergent coefficients, up to the negligible fill
on a fixed number of directions after division by $\sqrt n$.
The colorwise cross Gram with missing scores vanishes by closure:
in the row coupling the independent field noises and the active
scores and marks determine these auxiliary variables. This also
proves the tail modulus, using the empirical square coupling including
the omitted scores. Count the known zero columns as auxiliaries.

For a simulated seed, small input errors propagate to small errors
in all these normalized arrays by bounded $\|X\|/\sqrt d$,
fixed positive innovation margins and compact truncation of
the score functions. The resulting left and right projectors change
by little in operator norm. The same fill can be coupled, and
continuity boxes for the ideal colors change on only a small fraction
of rows. Thus Lemma~\ref{lem:lift} applies despite possible dependence
of all errors on the noise. Take a finite net on the resulting
observable span. Appending the old seed divided by $e$ gives one
candidate with cross Gram arbitrarily close to the specified inclusion
of $S'=S+\ran U$, where $U$ now denotes the new Perron space basis.

We have $S'\subseteq\mathcal D(S')$. Indeed if $u$ is perpendicular
to this score range it is already perpendicular to $S$.
Test \eqref{eq:herm} against a linear function in the new coordinates
times a function of old coordinates and marks. Gaussian polynomial
density (or the character identity) permits the conditional
probabilities of the colors given the old variables. Hence
$u^\top(C_j-I)U=0$ in every group. The positive Perron eigenmatrix
equation now implies $u\perp\ran U$. Thus a fresh block can
produce the next seed with no loss of the desired space. Resume
mean growth or test stability again on the \emph{same} main sample.
There are at most $r$ strict increases in total. Choose the finite
population steps first and the required approximation tolerances
backwards, refining the earlier nets to meet the later tolerances.
Every list and span then has bounded size depending on those choices.
The total read cost is $O(d\log d)$.

\paragraph{Selecting a single space.}
For a finite mark channel choose an aspect $a$ of continuity
slightly below the available one. Fit all refreshes, the main sample
and a validation block within $a$, choosing $\gamma<\beta<a$
close enough to $a$. The subquadratic converse proved in
Section~\ref{sec:upper} bounds the \emph{joint} span by $P_a$ up
to arbitrarily small error. Some candidate approaches it from below.
Maximize the estimated information with the mark of a standard
projection on the candidate degraded by independent Gaussian noise
to parameter $tK$, for fixed $0<t<1$. Its information is $\Psi(tK)$.
Nested finite bins estimate this uniformly by Gaussian smoothing
and compactness, using a fresh block and $O(d)$ reads. A strict
matrix loss below $P_a$ incurs strict information loss: the derivative
at the upper endpoint is positive by \eqref{eq:der}, the fixed
point identity and the invariance of the score range on this support.
Compactness gives a gap outside every tolerance. Therefore a single
chosen candidate works. The same selection principle for unknown
marks is proved in Section~\ref{sec:unknown}. For general marks
choose a coarsening and slightly smaller aspects as in
Lemma~\ref{lem:partition}. All branches may ignore the finer marks
throughout. The converse used in selection needs no construction
of this seed, so there is no circularity.

\section{The limit of subquadratic measurement}\label{sec:upper}

We prove the last upper bound in Theorem~\ref{th:prices}. Two
auxiliary results are proved in the appendices. Lemma~\ref{lem:local}
excludes exponentially rare frame sets selected by linear measurements
in a stable residual problem. Lemma~\ref{lem:cap} transfers a
restriction of the law of an adaptive history to a slightly blurred
model, up to a subexponential factor. This second comparison is
needed because responses may reveal a real score exactly.

\subsection{Constructing strict stability}
Work first at the upper point $P=Q_{\alpha,eI}$ for fixed small
$e>0$. Give the learner the frame on any unit eigenspace $L$ of
$P$, and its training score columns. The remaining frame is Haar
in the complement and the remaining design independently Gaussian
there. All original probes reduce by known translations. Enlarge
the output by the disclosed space so that the comparison is block
diagonal. Absorb the disclosed scores into the marks. Suppressing
the harmless dimension change, \eqref{eq:fixed} now gives
\[
                 P\prec I,\qquad (I-P)^{-1}-I=eI+\alpha J(P).
\]
Omit the argument if all coordinates have been disclosed.

Reveal additionally whether $\|g\|>K$ and on this event the point
$g$ itself. The gain in $J(P)$ tends to zero by conditional variance
and truncation: for bounded variables the squared gain is bounded
by a constant times the tail probability. Write $J_K$ for this
strengthened score matrix. At aspect $\beta=a+t$, with $a>\alpha$
slightly larger, independently flag rows in proportions $a:t$.
Ordinary rows have the strengthened marks, and the others reveal
$g$. There are enough ordinary rows with high probability to
simulate the original task simply by ignoring information.
For $K$ large and a whole interval of small $t>0$ the combined map
has
\[
           \beta J_{\rm new}(P)=aJ_K(P)+t(I-P)^{-1}
                          \prec (I-P)^{-1}-I .
\]
Thus its unseeded limit $Q=Q(t)$ is at most $P$. Choose $t$ where
this increasing limit has a finite derivative. In the new law,
with $R=I-Q$, differentiating gives
\[
 Q'=R+\beta R\,\E[D_Q Q'D_Q]R .
\]
As in Lemma~\ref{lem:partition} the positive map has spectral radius
less than one. Conjugating by $R^{1/2}$ and using the positive-map
norm identity gives
\begin{equation}\label{eq:stable}
      \|\E[\tau\otimes\tau]\|_{\op}<1/\beta,
                    \qquad \tau=R^{1/2}D_Q R^{1/2}.
\end{equation}
Relabel the size of this sample $n$ and use its marks and expectations
below. The full disclosure component guarantees positive innovations.

\subsection{The exponential cost of a residual event}\label{sec:residual}
Append a fixed analysis prefix as in Section~\ref{sec:prefix} with
$E=0$ \emph{before} the original learner, who ignores it.
Include its $O(d)$ reads in the hard limit $m=o(d^2)$ and put
$\theta=(m+d)/d^2,\ \lambda=\theta^{1/4}$. For physical smoothing
$s$ replace $XV$ by $\sqrt{1-s}\,G+\sqrt{s}\,Z'$ with independent
Gaussian noise and the original marks from $G$. Start the comparison
at $s=\lambda$.

At prefix depth $j$ let $\cF,\cB$ be the queried right and left
spans. Put $T=P_\cF V$ and $S=(I-T^\top T)^{1/2}$. Under the
planted law $T-F_j\to0$ in Frobenius norm by nested Grams and
$S^2\to R_j$. Under the reference of independent marks and design,
conditionally on the prefix and $T$, write $V=T+US$ with $U$
Haar on the right complement. The design on that complement is an
independent Gaussian array $W$ projected off $\cB$ on the left
since $X^\top\cB\subseteq\cF$. Set $z=XT$ and $x=WU$ in these
coordinates. Subsequent probes of $X$ reduce to affine probes of
$W$.

The likelihood relative to the \emph{full} reference is a product
of the physical conditional-to-normal density ratios
$h^\lambda(M,z+Sx)$, in column notation per row.
Write $h^\lambda_{P'}$ for its Gaussian convolution of covariance
$I-P'$, $P'=T^\top T$, with log derivatives $b^\lambda,D^\lambda$.
In fact the convolution is the original field function at
$(1-\lambda)P'$ and $\sqrt{1-\lambda}\,y$ by Gaussian conditioning.
For each row define
\[
 c=R_j^{1/2}b_{Q_j}(M,Y_j),\qquad y'=z-Sc,\qquad
 N=h^\lambda_{P'}(M,y'),\qquad u=S b^\lambda_{P'}(M,y')-c .
\]
Multiplying standard normal density in $x$ by
$h^\lambda(M,z+Sx)\exp(-c^\top x-\|c\|^2/2)/N$
gives a probability density with mean $u$ and covariance
$I+S D^\lambda_{P'}(M,y')S$, by differentiation. If $a_i$ denote
the likelihood ratios after centering these laws, then the exact
likelihood is
\begin{equation}\label{eq:factor}
 \prod_i a_i(x_i-u_i)
 \exp\left\{\sum_i\big[\log N_i+
       (\|c_i\|^2-\|u_i\|^2)/2\big]+\langle c+u,x\rangle_\fro\right\}.
\end{equation}
There is no conditional normalizing constant. The centered densities
have bounded sub-Gaussian norms and bounds
$\exp\{C(1+\log(1/\lambda))-c_*\|x\|^2\}$ for fixed $c_*>0$
on the parameter sets here. Conditional also on the original $g$,
the physical score in the tilted law has covariance
$(\lambda^{-1}I+P'(I-P')^{-1})^{-1}$ by Gaussian regression.
Its mean has bounded coefficients on $g$. This part of the mixture
is bounded or known exactly, so the centered component means are
bounded even for large disclosed points. Solving for $x$ uses
bounded $S^{-1}$.

For any prescribed small tolerances, at large enough fixed $j$
the following tests hold with high probability under physical
smoothing $\lambda$ and uniformly at smaller smoothing:
\begin{align*}
 T^\top T&\simeq Q,\qquad
     (\|u\|_\fro+\|P_{\cB^\perp}c\|_\fro)/\sqrt n\simeq0,\\
 n^{-1}\textstyle\sum_i(SD^\lambda_{P',i}S)^{\otimes2}
       &\simeq \E\tau^{\otimes2},\\
 n^{-1}\textstyle\sum_i[\log N_i+(\|c_i\|^2-\|u_i\|^2)/2]
       &\simeq \Psi(Q)+(2\beta)^{-1}\tr Q .
\end{align*}
Here $\simeq$ denotes the prescribed tolerance. Indeed
$XT$ is close in empirical norm to $Y_j+B_{j-1}R_j$,
$\|B_j-B_{j-1}\|_\fro^2/n$ approaches $\tr(J_j-J_{j-1})$
at fixed depth, and $\beta J(Q)R=Q$. Use Lemma~\ref{lem:prefix}
and its observable tests from Lemma~\ref{lem:price}.
On compact parameter sets below saturation the log grows quadratically,
the score linearly and the Hessian is bounded. The bounded-support
mixture or point representation gives uniform continuity on bounded
sets. Include bounded empirical second moments of the fields,
disclosed points and $XF_i$, and a bounded normalized design norm.
Take inner and slightly looser outer tests. Inner tests imply outer
ones after a frame displacement $O(\lambda)$ with design and
prefix fixed: $T,S$ change by $O(\lambda)$ and fields in normalized
Frobenius norm by $O(\lambda)$. Log derivatives in covariance grow
at most quadratically, those of the score and Hessian at most
linearly in field and disclosed point. Indeed the pure-field
quadratic cancels in differentiating the normalized posterior
of the bounded component. Field derivatives of scores and Hessians
are bounded by the same representation. Cauchy--Schwarz proves
the required persistence.

Fix $b_0>0$. Any set of residual frames of Haar mass $\le e^{-b_0n}$
selected from the prefix, $T$ and the ensuing transcript has
exponentially small probability \emph{on the outer tests} under
physical smoothing $\lambda$. To see this, discard the exponentially
small tail $\|X\|_{\op}>C\sqrt n$ under its Gaussian marginal.
The last term of \eqref{eq:factor} costs arbitrarily little per
row since $x$ is perpendicular to $\cB$. Now drop the norm restriction
and apply Lemma~\ref{lem:local} with shift $u$ conditional on the
prefix and $T$. Its dimension is $d-\dim\cF$, its left rank is
fixed, \eqref{eq:stable} gives a strict gap and
$(1+j+m/d)(1+\log(1/\lambda))=o(n)$. The local constants are
uniform for all sufficiently large fixed depths. The observable
prefix has the cost in \eqref{eq:price}. For $T$ the fixed-width
frame density, proportional to
$\det(I-T^\top T)^{(d-\dim\cF-r-1)/2}$ in span coordinates, costs
a further factor $\exp\{(d/2)\log\det R+o_{\rm tol}(n)\}$.
Here the error per row can be made arbitrarily small. The leading
terms cancel:
\[
 n\Psi(Q)+\tfrac d2\tr Q
   -n\Psi(Q)-\tfrac d2(\tr Q+\log\det R)+\tfrac d2\log\det R=0 .
\]
Fix the rarity exponent and stability gap first, then the local
shift and tolerances, then a sufficiently large fixed depth.
This proves the asserted exponential estimate.

\subsection{Removing the physical smoothing}

For $0<s\le\lambda/4$ jointly draw a nearby comparison frame by
the reversible kernel of Lemma~\ref{lem:cap}. Neither frame is
observed. Stop immediately before a first prospective failure of
the safety test there at the true frame, or at the end. The test
holds after the prefix on inner typicality: the unmeasured rectangle
is $\cB^\perp\otimes\cF^\perp$, $\|T\|_{\op}<1$ with fixed slack,
and the allowed loss of dimensions can cover $r\dim\cB$.
Use the \emph{single} stopped volume exception from that lemma.

On each possible date the retained joint law in the comparison
frame and transcript is dominated by the law at $\lambda$ up to
$\exp(o(d))$. Only the outer tests measurable from the comparison
frame, marks and history are transferred. In particular the action
of $X$ on the prefix space is known. The original design norm bound
was used to guarantee persistence of these tests. Drop this hidden
restriction after obtaining the retained history law. Under the
comparison law one may restrict its own design norm to $C\sqrt n$
at an exponentially small additional cost by the Gaussian marginal,
as in Section~\ref{sec:residual}. This tail remains exponentially
small after multiplication by the domination factor and summation
over dates. An unsafe prospective
probe at the true frame forces failure with slack at the comparison
frame. This puts its residual frame in an exponentially rare Haar
set by Lemma~\ref{lem:safety}, for the very same history and
prescribed projection at the comparison frame. Similarly, excess
overlap above $Q$ by a fixed amount forces a fixed projection of
the residual frame on the submitted space by the triangle inequality
and $T^\top T\simeq Q$. Such a cap is exponentially small even for
$o(d)$ submitted dimensions by a spherical tail on the finitely
many columns. These rarity constants can be fixed before the depth.
Section~\ref{sec:residual} absorbs both the subexponential loss
and the polynomial number of dates. This proves the bound uniformly
at small positive $s$.

At fixed $d$ approximate each measurable action on the path law
of the exact experiment by continuous extensions from Lusin compacta,
losing arbitrarily little probability. Embed marks and coins in
standard Borel subsets of compact intervals. For output use a
padded orthonormal array extended into the closed operator ball.
Strict excess in the corresponding quadratic form is an open
event and still implies projection excess. Couple all smoothings
with common innovations. Continuity on the approximating paths and
lower semicontinuity for open events give the bound at zero.
The auxiliary prefix, ignored by the policy, can be recomputed.
Let the approximation error and then the precision slack $e$ vanish.
No continuity of a sequence of adaptive algorithms in $d$ has
been assumed.

\section{Before spectral initialization}\label{sec:first}

\subsection{Sublinear cost}
For any positive form $T$ of norm at most one on stacked frame
columns, Haar measure satisfies
\begin{equation}\label{eq:haar}
 \log\E\exp(c_r d\,\vecop(V)^\top T\vecop(V))\le C_r\tr T .
\end{equation}
Bound the form by $r$ times the sum of its diagonal block forms
and apply H\"older. For one column apply Jensen in the independent
radius of a standard Gaussian and integrate the Gaussian quadratic.

Give all the underlying Gaussian scores $G$ for free. Orthogonalize
the measurement rows. For a design write $B_V$ for its action on
$hV^\top$ in variable $h$. Before a prospective failure
$\|B_V\|_{\op}>1/2$, conditional on the frame and scores the density
of the replies is bounded by $e^{O(m)}$ times the translated identity
Gaussian likelihood with mean $B_VG$. Indeed the covariance
$I-B_VB_V^\top$ lies between $3I/4$ and $I$. Densities here and
below are evaluated at each realized design by successive Gaussian
disintegration. For $m=o(d)$ failure at any fixed prospective design
is exponentially rare under independent Haar measure by
Lemma~\ref{lem:safety} with vanishing partial trace bound.

Compare with the experiment using an independent array of iid
$N(0,C_4/d)$ entries in place of the frame in the translated mean.
Let $D\vecop(V)=B_VG$. Gaussian integration bounds the additional
log likelihood cost by
\[
 \tfrac12\log\det(I+C_4D^\top D/d)+
 \tfrac d{2C_4}\|\Pi_{\mathrm{row}(D)}\vecop(V)\|^2 ,
\]
by evaluating the ridge objective at that projection. The first
term is $O_{C_4}(m)$ on $\|G\|_{\op}\le C\sqrt d$. For a restriction
of mass $p$ at a safe date the divergence $I_0$ of its normalized
law from independent Haar times this mixture is therefore bounded by
$O_{C_4}(m)+\log(1/p)+(C_r/C_4)(m+I_0)$ by \eqref{eq:haar}
and the entropy inequality. Choose $C_4$ large. Either the first
prospective failure or constant terminal overlap forces $I_0\ge c d$
by conditional Haar rarity. Sum their exponentially small masses
over at most $m+1$ dates and discard the norm exception. This proves
the first line.

\subsection{Erasing a block inside the comparison}

Write $S=\ran N_\alpha$, $C=S^\perp$. By \eqref{eq:herm} the space
$S$ is the least closed space. The unseeded iteration on the
marginal $S$ channel gives the same answer there. At each $a>\alpha$
its $N_a$ dominates $Q_{\alpha,eI}$ on that marginal for sufficiently
small $e$, by the supersolution argument on the unsaturated support.
Thus it suffices to prove the $S$ upper bound with that small seed
in the formula and zeros on $C$.

Make the strict enhancement of Section~\ref{sec:upper} only on
$S$, including any saturation disclosure. Use $S$ henceforth for
its reduced block. These operations preserve
$\E[g_C\mid g_S,M]=0$, by conditioning first on the original
$S$ scores. Empty $S$ requires no enhancement or prefix. Empty $C$
is already covered. Put the analysis prefix on $S$, smoothing
and comparing on \emph{both} blocks. By Lemma~\ref{lem:prefix}
the $C$ projection on the right history is negligible, so joint
safety holds throughout that prefix on the inner tests.

Use $V$ for the true frame and $U$ for the nearby comparison frame.
Consider two laws of $U,G,M$, the history (including coins) and
$XU_S$. In both the underlying scores and marks are drawn in the
same way, with the same $\lambda$-blurred $XU_S$. In $\Prob_*$
the whole frame uses physical smoothing $\lambda$. In $\Prob_0$
the rest of the design is fresh independent Gaussian on the
complement of $U_S$. This last law gives exactly the marginal
comparison of Section~\ref{sec:residual}. In it $U_C$ remains
conditionally Haar given $U_S$, all latent scores and the
transcript, including $XU_S$.

Fix any restricted event at a safe date of actual mass $p>0$,
including the cap norm and volume tests and the tail tests below.
Use its normalized law in the comparison variables, integrating
out $V$. Adjoin $XU_S$ from the \emph{comparison posterior} under
$\Prob_*$ conditional on the retained variables. Denote the
result by $\mathbb P$. This draw need not agree with the actual
design on $U_S$. Lemma~\ref{lem:cap} and the chain rule give
\begin{equation}\label{eq:R0}
 \KL(\mathbb P\|\Prob_*)\le R_0=C_*d\theta^{1/4}+\log(1/p),
 \qquad\theta=(m+d)/d^2,\quad\lambda=\theta^{1/4}.
\end{equation}
Below numerical constants in bounds may depend on fixed gaps and
rank. They are independent of the stopping date.

Project the measurement rows off $U_S$ on the right, subtract
known translations and orthogonalize, omitting deterministic
redundancies. The normalized replies $y$ are Gaussian innovations
under $\Prob_0$. Under $\Prob_*$ their likelihood given the fixed
latent variables is evaluated using the Gaussian with
\[
  \text{mean }\sqrt{1-\lambda}\,B G_C,\qquad
  \mathcal N=I-(1-\lambda)BB^\top,\qquad e=\tr(B^\top B),
\]
where $B$ is the action of the resulting rows on $hU_C^\top$.
In particular $B$ requires only $U$ and ordinary history to define
it. The covariance has at most $k=O(1+m/d)$ eigenvalues below
a fixed positive constant. Indeed at zero smoothing the remaining
score covariance after revealing the $S$ columns in an ordinary
Gaussian experiment is $I-B^\top B$, the Schur complement of
the joint compression $F_U^\top F_U$ of Lemma~\ref{lem:cap}.
A small Rayleigh subspace for the former lifts to one of the same
dimension for the latter by taking the linear minimum-norm minimizer
in the $S$ variables. The denominator only increases. Use joint
safety and the small frame displacement, then the equality of
nonzero squared singular values of $B$ and $B^\top$.

\subsection{Bounding the cost of erasure}
The conditional prior of $G_C$ given $G_S,M$ is a centered product
by rows. A variance proxy for every unit linear functional on row
$i$ is
\[
 K_i=C_r\big(1+\log\E[\exp(\|g_{C,i}\|^2/4)\mid g_{S,i},M_i]\big).
\]
Indeed after scaling by the square root of the parenthesis,
conditional Jensen gives a bounded exponential square moment.
Use centering and the exponential series near zero and Young's
inequality elsewhere for the moment generating function. Take
$C_r$ large enough that $K_i\ge1$. These variables have exponential
tails before conditioning by Markov. Impose
$\sum K_i^4\le C_*d$ and
$\sum_{K_i>B_0}\|g_{C,i}\|^2\le C_*d/B_0^2$ with
$B_0=\theta^{-1/32}$. The first fails with probability $O(1/d)$
by independence, the second on the first with probability
$O(1/B_0)$ by conditional Markov. These events concern the original
scores retained in the comparison.

We claim
\begin{equation}\label{eq:erasure}
 I_0=\KL(\mathbb P\|\Prob_0)
 \le C_1\{\E_{\mathbb P} e+d\theta^{1/16}
                  +\theta^{-1/16}\log(1/p)\}.
\end{equation}
For a dyadic band $b\le K_i<2b$, $K_i\le B_0$, let $x$ collect
its missing scores. Let $I_b$ be the average divergence of their
conditional law under $\mathbb P$ given all other retained variables,
including replies, to the product \emph{prior} conditional on
$G_S,M$. Form a competitor for $\Prob_*$ using an independent
$N(0,\Lambda I)$ array instead of $x$ in the mean, $\Lambda=C'b$,
retaining $x$ with its prior. Divergence to this competitor bounds
$I_b$ from above by the chain rule. Put
$D=\sqrt{1-\lambda}\,B_b$, $A=D^\top\mathcal N^{-1}D$,
$w=D^\top\mathcal N^{-1}(y-\sqrt{1-\lambda}BG_C)$, where
$B_b$ restricts the columns. Gaussian completion gives
\[
 I_b\le2R_0+\E_{\mathbb P}
       [\log\det(I+\Lambda A)+x^\top A(I+\Lambda A)^{-1}x].
\]
Indeed the log ratio of the true channel to that competitor is
the displayed integrand plus $F-w^\top(\Lambda^{-1}I+A)^{-1}w$,
where $F$ is the log likelihood relative to the true channel
of \emph{adding} a shift through $D$ distributed as $N(x,\Lambda I)$.
Both mixtures are taken once before the adaptive path. Thus
$\E_*e^F=1$ and $\E_{\mathbb P}F\le R_0$ by \eqref{eq:R0}.

Write $e_b=\|B_b\|_\fro^2$. Splitting the small eigenvalues of
$\mathcal N$ and using determinant subadditivity gives
\[
 \log\det(I+\Lambda A)\le C\Lambda e_b+Ck\log(1+\Lambda/\lambda).
\]
The last term is $O(d\theta^{1/4})$. For a conditional positive
form $T$ independent of $x$ under the competing prior conditional
law, $8b\|T\|\le1/2$, Gaussian linearization of the exponential
and conditional entropy give
$\E_{\mathbb P}x^\top Tx\le I_b+Cb\E_{\mathbb P}\tr T$.
Apply first to $2A(I+\Lambda A)^{-1}$ for sufficiently large $C'$,
absorbing half of $I_b$, then to $B_b^\top B_b/(32b)$. It follows
that $\E_{\mathbb P}\|B_bx\|^2\le C(bR_0+b^2\E_{\mathbb P}e_b)$.
Weighted Cauchy--Schwarz with $\sum_b1/b\le2$ and the tail restriction
now give
\[
 \E_{\mathbb P}\|BG_C\|^2\le C\left\{d/B_0^2+B_0^2R_0+
       \E_{\mathbb P}\tr(B^\top B\,\mathcal W)\right\},\qquad
 \mathcal W=\diag(K_i^3{\bf1}_{K_i\le B_0})\otimes I_{\dim C}.
\]
Relative to the identity Gaussian with the same shift, the log
density correction is at most $C(e+k\log(1/\lambda))$ by dropping
a negative quadratic. The log likelihood of translation relative
to $\Prob_0$ is half that of double translation plus half the
squared shift. Entropy bounds its mean by
$I_0/2+\E_{\mathbb P}\|BG_C\|^2/2$.
Thus $I_0\le C(R_0+\E_{\mathbb P}e+\E_{\mathbb P}\|BG_C\|^2)$.

Weights with $K_i\le L_0$ cost at most $L_0^3 e$. The remainder
of the weighted trace sums the same positive quadratic form over
the columns of $U_C$. Its trace is at most $mB_0^3$ by normalization.
Its norm is at most $\sum_{K_i>L_0} K_i^3\le C d/L_0$ by Bessel
and the fourth-moment test (set weights zero on failure). It is
determined by $U_S$, ordinary history, $G_S,M$. Conditional on
these variables under $\Prob_0$ apply \eqref{eq:haar} on the
complement at exponential parameter $cL_0$. The cost in
$\mathbb P$-mean is at most
$C m B_0^3/d+(C/L_0)I_0$, with constants independent of $L_0$.
The factor $1/d$ in the trace term is essential. Choose $L_0$
large, absorb, and use $m B_0^3/d\le d\theta^{29/32}$.
This proves \eqref{eq:erasure}. All entropy inequalities may first
be applied on bounded likelihood sets and then by truncation.

\subsection{How exposure grows}
Stop the actual policy at date $T$ before the first prospective
joint safety failure, or after the last answer. Keep the same $U$
throughout and evaluate $e_i$ on the \emph{actual} path and $U$.
At each date the next projected and normalized design is determined
by the ordinary history and $U_S$, without knowing $XU_S$. The next
exposure increment is a sum over $U_C$ columns of the same quadratic
with trace at most one, or zero for a redundant measurement.
Consequently the increment is at most one. Under $\Prob_0$ its
exponential moment at $c_r d$ is bounded conditionally on ordinary
history and $U_S$ by \eqref{eq:haar}.

Take $m\le c d\log d$ including the fixed analysis prefix.
On $T>i$ and the required norm, volume and tail tests at $i$,
of mass $p$, apply \eqref{eq:erasure} and entropy. This event
contributes at most
\[
 \frac{C_1}{d}\{1+\E e_{i\wedge T}+d\theta^{1/16}
                         +\theta^{-1/16}p\log(1/p)\}
\]
to the mean increment. On the excluded part of $T>i$ use the
deterministic increment bound. The fixed-date exceptions have
probability $O(\theta^{1/4}+\theta^{1/32})$ by
Lemma~\ref{lem:cap} and the tail tests. Including the prefix from
date zero, we obtain
\[
 \E e_{(i+1)\wedge T}\le(1+C_2/d)\E e_{i\wedge T}
                                      +C_2\theta^{1/32}.
\]
Hence $\E e_T=o(d)$ for sufficiently small fixed $c$ by summation.

For $m=o(d^2)$ and at most $c'\log(1/\theta)$ lists, counting the
bounded number of prefix products as lists, stop before an unsafe
\emph{list}. Use thresholds $a_i=C_3^i d\theta^{1/16}$ through
$a_i\le d\theta^{1/32}$ by taking $c'$ small after $C_3$ is fixed.
Cumulative exposure including the whole proposed next list is now
a sum of quadratics with common matrix of trace at most $m$ and
norm at most $n$ by Bessel. Given the history and $U_S$, its
probability of exceeding $a_{i+1}$ under $\Prob_0$ is at most
$\exp(-c_1 a_{i+1})$ by \eqref{eq:haar}, since $a_i\gg m/d$.
On $T>i$, $e_i\le a_i$ and the fixed-date tests, restrict further
to this crossing, of mass $p$. Its normalized divergence is at
least $c_1a_{i+1}$, whereas \eqref{eq:erasure} bounds it by
$C_1(2a_i+\theta^{-1/16}\log(1/p))$. For $C_3$ sufficiently large,
$p\le\exp(-c_2a_i\theta^{1/16})$. Sum over the lists, paying
fixed-date exceptions just $O(\log(1/\theta))$ times. This yields
$e_T=o_{\Prob}(d)$ and the same in mean since $e_T\le nr$.

\paragraph{Cost of terminal failure.}
Now use the single stopped volume exception, removing also the
negligible failures of the inner prefix tests. For a prospective
failure or an excessive terminal overlap, the transferred restriction
is supported on an event of erased probability $e^{-\Omega(d)}$.
Indeed under $\Prob_0$ the ordinary transcript has precisely the
marginal $S$ law. On outer prefix tests Section~\ref{sec:residual}
bounds a large overlap on $S$ and bounds the prospective design
norm on $hU_S^\top$ by $a+\epsilon<1$ off $O(1+m/d)$ left
dimensions, except with exponentially small probability. Conditional
on $U_S$ and the ordinary history, the Haar block $U_C$ gives an
arbitrarily small fixed projection on the reported space and an
arbitrarily small norm for the prospective design on $hU_C^\top$
off a further $O(1+m/d)$ left dimensions, with the same exponential
guarantee by Lemma~\ref{lem:safety}. Take the constant in $k$
large enough to cover both restrictions. Cauchy--Schwarz gives
a joint norm below one with slack, and the overlap cross terms
are small by the triangle inequality. These conclusions persist
with smaller slack under cap displacement. At prefix dates
the inner tests already give safety by monotonicity. Crucially the
additional $XU_S$ of the divergence calculation is never used in
choosing the rare set.

Therefore each retained terminal failure restriction has
$I_0\ge c_4d$. Multiply \eqref{eq:erasure} by its probability and
sum over the disjoint dates. We get
\[
 c_4 d\,\Prob(\text{retained failure})
  \le C_1\{\E e_T+d\theta^{1/16}
           +\theta^{-1/16}(1+\log(m+1))\}=o(d).
\]
This deduction uses exponential rarity, with no need to assert
small total variation from divergence $o(d)$. The same Lusin
argument as before removes smoothing. Finally take the slightly
larger aspect $a$ in the comparison to $N_a$ down to $\alpha$.
This proves the middle ceiling.

\paragraph{Width prices.}
The linear lower bound follows by the sublinear result and
the upper by splitting a fixed number of products. The last
price follows by the subquadratic result and reading the whole
design. For an intermediate target, below width $d$ use the
sequential lower bound and split each product. For $k\ge d$
the wide implementation of Lemma~\ref{lem:lift} gives the upper
bound with finitely many additional refresh and validation lists.
For the lower bound take $m\le kL$ where $L$ is the list count.
If $d^2/k$ diverges and $L=o(\log(d^2/k))$, then $m=o(d^2)$ and
$\log(1/\theta)\ge\frac12\log(d^2/k)$ eventually. This contradicts
the list bound. Bounded ratios need at least one list for a
nontrivial target. This completes Theorem~\ref{th:prices}.

\section{Prediction after training}\label{sec:test}

We prove Theorem~\ref{th:pred}. Let $H$ now denote the full training
transcript, including coins. There are $b$ fresh rows in a matrix
$Z$ independent of training, with scores $ZV$, where $b$ is fixed.
Training cannot query in directions chosen using $Z$.

\paragraph{Two uniform estimates.}
First work with small positive physical smoothing $s$ and fixed
slack in the ceiling proofs. Disclose perfectly recovered coordinates
and their training scores beforehand. For the subquadratic bound
one can choose the positive precision arbitrarily small with the
same unit eigenspace as $P_\alpha$: these spaces decrease and
stabilize by finite dimension. For the first ceiling take an aspect
just above $\alpha$ with the same unit space as $N_{\alpha+}$,
and use its strict surplus on the remaining mean space. This preserves
the centering on the missing block. Continue in the remaining
coordinates. Write $P_0\prec I$ for the residual upper matrix
with fixed small extra slack. Every observable space of dimension
$o(d)$ has overlap bounded by $P_0$ with high probability. Moreover
the joint measurement design including the analysis prefix is safe
with high probability by the stopping proofs. For $o(d)$ reads
use the sublinear proof with the blurred underlying scores given.
All these assertions are uniform for $s$ sufficiently small.

There is a sublaw $\nu(dH,dV)$ of mass $1-o(1)$ and a probability
law $\nu_0(dH)$ such that for every space $D$ of dimension at most
$l=o(d)$,
\begin{equation}\label{eq:tube}
 \nu(dH,\ s_{\min}((I-P_D)V)\le u)
              \le e^{C d}u^{d/2}\nu_0(dH),\qquad 0<u<u_0 .
\end{equation}
Crucially, the restriction to this sublaw does not depend on $u$.
Use the terminal history and the notation of Lemma~\ref{lem:cap}.
Take a fixed sufficiently fine constant net on the frame manifold.
Select a nearest net frame to $V$ and use its leading $N-k$ output
singular directions for $L$ at the measured projector, $N=nr$.
On safety $F_V^\top L$ has minimum singular value bounded below.
Use the stopped volume argument there for this \emph{one} measurable
choice conditional on the true frame and the history, with threshold
$e^{-d}$. Intersect the norm, safety and determinant events just
once. Only afterwards sum the density estimates over at most
$e^{O(d)}$ net points.

Indeed use the same reversible frame cap with radius $u$. Given
the comparison frame and null history the density numerator is
$\phi_{sI}(G-\sqrt{1-s}\,XV)$ and its denominator $\phi_I(G)$
costs at most $e^{O(d)}$ on this restriction. Split $X=X_0+Lh$
as in the appendix. Bound the Gaussian density of $h$ by one and
integrate the numerator in those $N-k$ coordinates and $k$ chart
variables. The minor and multiplicity bound there costs at most
$e^{O(d)}d^{-k/2}$ including the inverse Jacobian. The numerator
integrates to one. Projecting the chart ball costs
$(C\sqrt d/u)^k$, giving domination by independent comparison
frame and null history at cost $e^{Cd}u^{-k}$. A singular value
event at $V$ implies the corresponding event at the comparison
frame with radius $C'u$. For each fixed unit combination of columns
the spherical tube formula gives at most $e^{Cd}u^{d-l}$, and
a $u$-net costs $(C/u)^r$. Since $k=o(d)$ this proves
\eqref{eq:tube}, integrating the underlying score law and dropping
the extra observable variables. The null history marginal supplies
$\nu_0$. First impose the inequality for a countable dense family
of subspaces and radii as a kernel inequality, then enlarge the
radius arbitrarily little. It holds also for a choice randomized
given $H$.

\paragraph{Gaussian projection of the posterior.}
Take $B$ to be the top $l=\lfloor\sqrt d\rfloor$ eigenvectors of
$\E[VV^\top\mid H]$, using the full posterior. Put $A_V=B^\top V$.
For two independent posterior draws $V,W$ the sum of squared omitted
eigenvalues gives
\[
 \E[\|V^\top(I-BB^\top)W\|_\fro^2\mid H]\le r^2/l .
\]
Restrict \eqref{eq:tube} further to $A_V^\top A_V\pre P_0$.
In the joint law of $(H,Z,ZV)$ one can replace the last component,
to vanishing total variation, by
\[
              Z B A_V+Z'(I-A_V^\top A_V)^{1/2},
\]
where $Z'$ is independent standard Gaussian. The posterior draw
used inside this representation is not an output.

To prove this assertion disintegrate the restricted law into
subprobability kernels over the original transcript marginal.
For $b$ by $r$ frequencies $T$, integrate the squared difference
of conditional characteristic functions given $H,Z$ over $Z$.
In the double posterior integral the original squared term uses
$\exp(-\|T(V-W)^\top\|_\fro^2/2)$. Both the mixed and the new
squared terms use the same exponential with the square replaced by
\[
 \|T(A_V-A_W)^\top\|_\fro^2+
       \tr[T(2I-A_V^\top A_V-A_W^\top A_W)T^\top].
\]
The discrepancy on bounded frequency balls tends to zero by the
omitted trace estimate. The new kernel has a uniform Gaussian
tail. The first is bounded by
$\exp(-s_*^2\|T\|_\fro^2/2)$ for
$s_*=s_{\min}((I-WW^\top)V)$. Applied with the subkernel of $W$
of mass at most one, \eqref{eq:tube} gives mass at most
$e^{Cd}u^{d/2}$ for $s_*\le u$ after integrating in $H$.
Thus every fixed inverse moment is uniformly bounded by splitting
at a sufficiently small constant. Use a moment of order greater
than $br$ to control the Fourier tails. Plancherel establishes
existence of the restricted conditional densities and convergence
of their integrated squared difference. Apply Cauchy--Schwarz on
bounded score balls, and the Gaussian marginal tail bound outside.
Restore the missing $o(1)$ mass. This proves the assertion without
conditioning on the exact posterior value of $A_V$.

\paragraph{Simulation.}
Generate $H,A_V$ independently of the fresh scores according to
their training law. On the good event apply $A_V P_0^{\dagger/2}$
to each oracle vector $Z_{P_0}$ in column convention and add
independent noise completing the covariance to identity. This is
possible by the Gram bound and gives the required cross covariance
$A_V$ with the scores. Use these as the feature projections on $B$,
filling the remaining coordinates independently. On failures use
any output. The disclosed columns, if any, can be drawn as part
of the training simulation, using the exact oracle coordinates
as their fresh projections. Let the fixed slack decrease on the
residual space, where Gaussian joint laws are continuous in total
variation since $P_0$ stays away from $I$.

To pass to zero smoothing at each dimension use the Lusin
approximation from Section~\ref{sec:upper}. The approximating
observed law converges weakly with common innovations. Compactify
outputs reversibly and take a subsequential joint weak limit of
the oracle and simulated outputs. Given the oracle, the true
scores have the same continuous linear Gaussian conditional kernel
for every simulation, including in saturated dimensions. Thus
the limit remains a simulation, with error no larger by lower
semicontinuity of total variation. Map invalid outputs to a fixed
dummy value and remove the Lusin exceptional mass. Uniformity at
positive smoothing and then arbitrarily small slack proves the
desired upper comparison.

\paragraph{Reverse comparison.}
Train on a slightly smaller continuity aspect to get a fitted
$r$-frame $D$ with $A^\top A$ arbitrarily close to the desired
attainable matrix $Q$, where $A=D^\top V$. Both sides of
Theorem~\ref{th:prices} apply at the smaller aspect. For a test
row form $y=\sqrt t D^\top x+\sqrt{1-t}\,\xi$ with independent
Gaussian noise, $0<t<1$. Given the training quantities and $V$,
its cross covariance with $g$ is $\sqrt t A$. A fixed number
of post-training pairs with clean scores estimates $A$ to fixed
tolerance with arbitrarily small failure probability. Polar
decomposition and orthogonal completion give
\[
 \min_{O\in O(r)}\|OA-Q^{1/2}\|_\fro
       \le \|(A^\top A)^{1/2}-Q^{1/2}\|_\fro .
\]
Choosing from a finite mesh using the estimate therefore suffices.
The joint laws are continuous in total variation at these interior
cross covariances. Tensorize over the fixed test count. Extra
calibration pairs can also be simulated in the forward comparison
as additional fresh cases with scores drawn internally. On the
linear plateau the oriented construction of Section~\ref{sec:seed}
already gives the required alignment.

For the same response law one needs no clean score pairs. Reserve
fresh training rows, paying $r$ reads on each, to estimate the law
of $(M,Oy)$ over a finite mesh of rotations. This family is compact
in total variation by data processing from the Gaussian experiments.
A finite family of bounded tests separates it to any required
accuracy: take a finite net and separating sets for every pair
of net points. Choose a rotation matching the known oracle law
by empirical averages on this common block. The polar inequality
ensures existence. The selected rotation need not recover the
true orientation. Take $t=1$ by continuity when unsaturated.
For finite-action bounded decisions at saturation approximate the
oracle rule in Gaussian marginal probability by continuity sets,
then take $t\uparrow1$ by coupling. This proves
Theorem~\ref{th:pred}.

\section{One learning rule for all response laws}\label{sec:unknown}

What changes if the conditional law of a response is not supplied?
In this section the learner has only the rank, the sample dimensions,
a presented mark space (a sequence of finite partitions increasing to a
generator suffices), and a budget. In particular there is no oracle
for conditional expectations, population spectral gaps, orientations
of coefficient matrices, or the number of informative directions.
All the statements are pointwise in the fixed law. Logarithms are natural.
Set
\[
 (a_1(d),A_1)=(d,N_\alpha),\qquad
 (a_2(d),A_2)=(d\log(ed),P_{\alpha-}).
\]

\begin{theorem}[Unknown response law]\label{th:unknown}
For each $i\in\{1,2\}$ there is a sequence of learners indexed by
integer budget multiplier $b\ge1$, using at most $\lfloor b a_i(d)\rfloor$
reads, independent of the law and aspect. They can report nested
subspaces $W_b$ of dimension bounded in terms of $b,r$ alone and
$r$-dimensional compressions $H_b$. For every fixed law, every aspect
$\alpha>0$ and every $\epsilon>0$, for all sufficiently large
\emph{fixed} $b$, with probability tending to one,
\[
 A_i-\epsilon I\preceq K(H_b)\preceq K(W_b)\preceq A_i+\epsilon I.
 \tag{U}\label{eq:blind}
\]
Here $K(D)=V^\top P_D V$. Padding to dimension $r$ is allowed in
constructing $W_b$. In particular this includes the lower side at
jumps, with the same orders of reads and no seed.

There is also a single sequence with $b=b_d\to\infty$, however slowly,
capped if necessary at $\lfloor \sqrt{\log(ed)}\rfloor$. Then always
$K(W_{b_d})\succeq A_i-o_{\mathbb P}(1)I$, and at every continuity
point of the corresponding curve both matrices converge to $A_i$.
For regime 1 the compression attains at least $A_1-o_{\mathbb P}(1)I$
even at jumps. The same lower bound holds for regime 2 whenever
$\operatorname{ran}P_\alpha=\operatorname{ran}P_{\alpha-}$.
There are at most $r$ exceptional aspects for this particular
construction. Proposition~\ref{prop:compress} below gives a
different sequence with the lower guarantee at every aspect.
\end{theorem}

There are two different quantifiers here. In \eqref{eq:blind} a
large enough budget multiplier may depend on the law and accuracy.
The user can increase a budget without changing the rule or fitting
a model of the channel. There is no claimed distribution-free
certificate for when to stop.

\subsection{A countable family with a useful member}\label{sec:countable}

We use the following consequence of the known-law constructions.
There are countably many programs of each order, each operating only
on a fixed rational fraction strictly below one of the rows, with
fixed finite output lists of $r$-spaces, and with explicit finite cost
multipliers. For any fixed channel, aspect and tolerance, one fixed
program on the list contains with probability tending to one a member
having $K\succeq A_i-\epsilon I$.

Here are details of this countability assertion. Merely approximating
measurable functions in the abstract observation protocol would not
justify it. We require robustness over the entire dimension sequence.

\begin{enumerate}
\item Take finite marks from the specified partitions. For the second
regime apply the finite-channel approximation from
Section~\ref{sec:order}, with strict aspect room. For the first,
approximate any fixed number of iterates from zero, using nested
score convergence there. Take an aspect strictly less than $\alpha$
first. In fact $N_{\alpha-}=N_\alpha$: every finite iterate is
left continuous and the increasing limit commutes with the increasing
aspect limit. Use rational fractions for the main and refresh samples,
all fitting inside a strict prefix. One can choose the target main
aspect \emph{itself} of the form $c\alpha$ for rational $c$, with
intermediate comparison aspects strictly below it. There is no need
to tune a fraction to a spectral transition.
\item Use the finite constructions before their final selection
step. Include all finite branch widths, dimensions, product counts,
and integer multiples of $\lceil\log(ed)\rceil$ for spectral powers.
On each finite branch take rational constants and approximate every
finite-mark score on large cubes by bounded continuous piecewise
affine functions on rational grids with rational values. Clip the
argument to the cube. Round matrices in additive formulas; include
fixed matrix products such as pseudoinverses among the constants
to be rounded, so a rank need never be determined from an approximate
population matrix. For artificial Gaussian covariances use fixed
rounded factors, or the continuous positive part followed by the
positive square root for a variable covariance. All orthogonal basis
choices can be made measurably. Allow a positive rational lower
cutoff for inverting a nonsingular empirical Gram, chosen strictly
below the ideal margin. Work on the stated active columns, omitting
known zero columns. Keep an arbitrary fixed fallback of the right
size and a hard cost cap.
\item For each fixed history these approximations have arbitrarily
small error in the normalized norms used in the constructions.
Indeed, $X/\sqrt d$ has bounded operator norm with high probability.
On a compact field set use uniform approximation and continuity,
and outside use linear growth of the ideal functions, uniformly
integrable squared ideal inputs and the squared perturbation.
For clarity, the clipped approximants can be chosen with the
\emph{same} bound $C(1+\|y\|)$ for all cube sizes, by interpolation
and clipping. Projection errors are continuous at each fixed
positive Gram margin. This argument also handles Gaussian refresh
products with a fixed number of columns. Use finite unions of
rational boxes with boundary of probability zero for the ideal
colors, in active field coordinates, or just mark colors in zero
dimension. Such a partition approximates any required joint moments
by truncation. Choose the coloring \emph{before} determining the
Perron space. The strict instability inequality persists at
sufficiently small moment error. Recompute the ideal Perron space
for these colors and freeze its rank. We need no continuity of
that rank. Small field perturbations change a small fraction of
the chosen colors.
\item There is one part of the computation whose depth grows.
Use rational symmetric approximations of the entire finite weight
family within a strict operator norm tolerance, all still strictly
below $I$. Uniform rounding at fixed colors changes the normalized
spectral matrix by at most the rounding tolerance times a bounded
squared norm. Together with the sparse change estimate of
Section~\ref{sec:lift}, this preserves the pure-noise gap and the
required approximate vector to any prescribed fixed accuracy.
Indeed with normalized design $\mathsf D$ a uniform weight error
$\eta$ adds at most $\eta\|\mathsf D\|_{\op}^2\|v\|$ to the
residual on the specified vector $v$.
Choose a sufficiently large integer shift and power constant.
Apply the power argument to the \emph{perturbed} operator with a new
Gaussian start. This avoids any continuity claim for a product of
$\log d$ approximate powers across dimensions. Retain the whole
prescribed list using rational coefficient grids on the bounded
observable spans. Basis changes on a multiple eigenspace do not
matter. All later finite tolerances can be met by making earlier
fixed tolerances sufficiently small, as in Section~\ref{sec:seed}.
\end{enumerate}
To apply the construction inductively, designate a successful
candidate for analysis from the history \emph{before} each new
refresh, using the frame and any earlier coupling variables if
necessary, with a fixed measurable default. Apply the conditional
standardization of Section~\ref{sec:seed} on this fresh block. Its
completed ideal Gaussian has constant conditional law given all
earlier data, the frame and the main sample. The ideal history
therefore has the required law without conditioning on previous
success. Intersect its high-probability event with those already
obtained. Take each new power start independent of the corresponding
operator and its perturbations.

This gives the assertion for the second order. For the first, growth
uses only the mean steps and seeded finite histories on the eventual
closed mean space, or arbitrary padding when that space is zero.
The same argument applies without the spectral powers. Alternatively
one can use the finite unseeded construction with a vanishingly
small \emph{fixed} independent Gaussian perturbation of the iterates,
provided its active Grams have been justified. We use the seeded
construction above. All choices in the enumeration have explicit
worst-case bounds for product counts and output dimensions. They
can be restricted by direct resource counters without testing a
mathematical promise about the parameters.

\subsection{Compression using fresh row information}

Reserve $m=\lfloor\sqrt d\rfloor$ rows (fall back for small dimensions).
Run an increasing initial segment on the other rows, using independent
coins. Include a fixed coordinate $r$-space and form the joint span
$W_b$ of the outputs. For example, associate to program $j$ an
integer cost $c_j\ge1$ that covers its read multiplier, the number
of output columns and initial overhead. Include an integer aspect
cap for each program in the enumeration. At a sample ratio above
the cap the program returns a fixed default without products.
Below the cap charge the full length of every product, including
rounding, all branches and fallback outputs. Any useful fixed
program has a copy whose cap eventually accommodates the sample.
Run the largest prefix for
which $2r+2\sum c_j\le b$, using a trivial fixed space without
validation at small budgets. When the prefix is used,
$\dim W_b\le r+\sum c_j\le b/2$. Thus at most half the
read budget is needed to read every coordinate of each validation
row in a basis of $W_b$.
Nestedness uses common training coins and the same reserved block.
For fixed $b$ the \emph{whole} span uses a fraction bounded strictly
below one of the training rows and ignores the other marks. Applying
the corresponding converse at the largest such fraction times
$\alpha$ bounds its matrix by $A_i+o_{\mathbb P}(1)I$.
The good program proves the matching lower bound in the iterated
limit. For $b_d$ growing as stated the same lower bound holds, and
the converse at the full aspect still applies to the joint span.

Fix $t=1/2$. For any orthonormal basis $D$ of an $r$-space
in $W_b$, let the validation observation on one row be
\[
                 \sqrt t\,D^\top x+\sqrt{1-t}\,\xi
\]
with independent standard Gaussian $\xi$. Conditional on the
training sample, coins and $V$, its information about $M$ is
$\Psi(tK(D))$, by Gaussian regression. This holds for all orientations.
Use a $1/\log(ed)$-net of the Stiefel manifold inside the observed
span, with cardinality at most $(C_r\log(ed))^{r\dim W_b}$ by volume
packing. Estimate each information by empirical finite tables on the
reserved rows. Use nested partitions of the marks and Gaussian
coordinates that generate the respective Borel fields, refining so
slowly that the number of joint cells is at most $1+\log(ed)$.
For example truncate two sequences of generating sets to their
first $\lfloor\frac12\log_2(1+\log(ed))\rfloor$ elements.
Choose a maximizing element with deterministic tie breaking.

These estimates are uniformly consistent over the net. Conditional
on the training quantities, Hoeffding's inequality with cell tolerance
$d^{-1/8}$ and a union bound suffice, as the log net size is
$O_r(\sqrt{\log(ed)}\log\log(ed))$ for growing budgets. Entropy
error tends to zero by summing the modulus of $-x\log x$. Binning
bias tends to zero uniformly over \emph{all} cross alignments
$V^\top D$ in the compact contraction ball. Finite tables are
continuous by the added Gaussian noise given $g$, the limit is
continuous by the information identity strictly below saturation,
and increasing convergence on the compact set is uniform. The net
misses by vanishing error in the same continuous objective. The
span of $P_{W_b}V$ admits an $r$-dimensional completion inside $W_b$.
Thus for the selected subspace
\[
   0\le \Psi(tK(W_b))-\Psi(tK(H_b))=o_{\mathbb P}(1).
   \tag{C}\label{eq:select}
\]

Write $S=\operatorname{ran}A_i$. For any $B\succeq A_i$ and
$0\preceq C\preceq B\preceq I$,
\[
  \Psi(tB)=\Psi(tC)\quad\Longrightarrow\quad (B-C)S=0.
\]
Indeed integrate the positive derivative on the segment to $tB$,
then use the endpoint derivative. The range of $J(tB)$ contains
$S$. To see the latter fact, use a finite coarsening at a smaller
aspect whose corresponding finite fixed point has range $S$.
Such a choice exists by the increasing approximations in
Section~\ref{sec:order} and finite rank (a sufficiently close
approximation below $A_i$ suffices). That fixed point lies strictly
below $I$, and its score range is its own range by the fixed point
identity. Positive rescaling leaves the range unchanged by the
characterization in Section~\ref{sec:order}, and refining the marks
and increasing the covariance only increase the score matrix.

Consequently if $B$ is supported on $S$, equality forces $C=B$.
For any $\epsilon>0$ there is a $\delta\in(0,\epsilon)$ such
that if $\|B-A_i\|_{\op}\le\delta$, $0\pre C\pre B\pre I$
and $\Psi(tB)-\Psi(tC)\le\delta$, then $C\suc A_i-\epsilon I$.
Otherwise a convergent subsequence of violating pairs gives equality
of information at $B=A_i$ but a nonzero loss. Choose a fixed
program at accuracy $\delta/2$ and include its entire prefix.
For every sufficiently large fixed multiplier the lower bound
from that program, the strict-prefix upper bound and
\eqref{eq:select} now imply \eqref{eq:blind} with probability
tending to one. For growing budgets use compactness with $B$
between $A_i$ and the converse bound. The common-support
condition again forces $C=B$ at any limiting equality. The support
of $N_\alpha$ is constant for positive aspects: at every finite
step the score range depends just on the preceding support, and
the increasing supports stabilize. The supports of $P$ form a chain
in dimension at most $r$. This proves Theorem~\ref{th:unknown}.

\subsection{Recovery of the whole span matrix at a rank jump}
\label{sec:recover}

The range restriction in the growing-budget statement can be removed
if we permit a further, law-independent slowdown. The issue is that a
span might capture a direction about which the marks convey no
information when the unobserved scores are integrated out.
Maximizing validation information alone would not preserve it.
We rule this out for spans obtained from few products by
running the training programs on an artificially perturbed design.
The amount of perturbation is fixed for a uniform comparison, then
vanishes along the actual sequence. There is no rate assertion.

\begin{proposition}\label{prop:compress}
In either regime of Theorem~\ref{th:unknown}, given any diverging
multipliers $b_d$, there is a single sequence using at most
$\lfloor b_d a_i(d)\rfloor$ reads and reporting an $r$-space $H$,
independent of the kernel and the limiting aspect as a rule, for which
\[
                         K(H)\suc A_i-o_{\Prob}(1)I
\]
at every fixed law and positive aspect. No common support assumption
is needed, including in the presence of unit eigenvalues.
\end{proposition}

\begin{proof}
First fix a finite alphabet of size $D$, a compact interval of
positive training aspects, and $0<\lambda<1$. Use training design
$X'=\sqrt{1-\lambda}\,X+\sqrt\lambda\,G'$ with an independent copy
$G'$. A linear measurement of this design costs one ordinary read
by linearity. The training routine sees the simulated answers only,
not the noise used by the simulator. Given $V$, $X'$ is standard
Gaussian with response kernel
\[
 k_j(g)=\int \pi_j(\sqrt{1-\lambda}\,g+\sqrt\lambda\,z)\,d\gamma_r(z),
\]
where $\pi$ is the original kernel and $\gamma_r$ standard Gaussian.
Let the training routine use at most $C\log(ed)$ full forward or
transpose vector products on $X'$, adaptively. Include in a space
$W$ all forward inputs, transpose replies, output columns and a fixed
$r$-space, with total dimension at most $C'\log(ed)$. Let $L$ span
the transpose inputs. Both bounds are deterministic. Require $W$,
all product choices and the output list to be measurable from
the respective available product history, finite marks and training
coins independent of the data and simulator noise. Use none of the
validation observations at this stage.

Use $\lfloor\sqrt d\rfloor$ independent \emph{unperturbed} validation
rows to choose an $r$-space $H\subset W$ by \eqref{eq:select} with
the full finite alphabet. We claim
\begin{equation}\label{eq:uniformcompression}
          \|K(W)-K(H)\|_{\op}\ \longrightarrow\ 0
          \quad\text{in probability uniformly over }\pi .
\end{equation}
The uniformity includes all the stated routines and aspect interval,
with $C,C',D,\lambda$ fixed. The same net and table construction works:
the logarithm of the net size is now $O(\log d\log\log d)$ and the
alphabet can be included in full for all sufficiently large $d$.
Keep the alphabet unbinned and refine just the Gaussian coordinates
to use at most $1+\log(ed)$ joint cells.

To prove this take any sequence of kernels. Along a subsequence the
joint laws of $(g,M)$ converge weakly, by tightness. The limit has
standard Gaussian marginal and defines a kernel $\pi_\infty$.
Gaussian convolution gives convergence of $k_j$ to $k_{\infty,j}$
in $L^1(\gamma_r)$: at each fixed $g$ the density of the translating
Gaussian relative to $\gamma_r$ is bounded continuous, and the
conditional probabilities are bounded. Similarly the unsmoothed
validation kernels with observation $\sqrt t\,D_0^\top x+
\sqrt{1-t}\,\xi$ for a candidate basis $D_0$ give convergence of
information along any converging sequence of alignments. Indeed
conditional on $g$ this observation has a Gaussian density with
covariance at least $(1-t)I$ and its unconditional marginal is
standard normal. The finitely many joint densities converge pointwise
by weak convergence and tightness, and conditional entropy is bounded
by $\log D$. The same argument works for any fixed finite binning.
Comparing with a sufficiently fine fixed partition from below and
full information from above proves uniform consistency of the
increasing bins along the sequence by compactness. Thus any limiting
law of the pair $(K(W),K(H))$ is supported on
\[
 0\pre C_0\pre B\pre I,\qquad
 \Psi_\infty(tB)=\Psi_\infty(tC_0).
\]

In fact $B\pre(1-\eta)I$ for a fixed $\eta>0$. Conditional on $X'$
and training coins, try all $D^n$ training label lists before drawing
the independent Haar frame, with $n$ the training size. For a fixed
unit vector in latent coordinates, spherical projection onto any
one such space has squared residual below $4\eta$ with probability
at most $(4\eta)^{(d-O(\log d))/2}\exp(o(d))$ by the beta density.
Use a fixed $\sqrt\eta$-net of the latent sphere and choose $\eta$
small. The union bound applies even though the actual labels use
the frame.

Suppose $C_0\ne B$ at a point of this support. Choose a unit
$u\in\ran(B-C_0)\subset R=\ran B$, and write $F=R^\perp$.
By the information derivative $J_\infty(tB)u=0$.
Equation~\eqref{eq:herm} tested in a basis starting with $u$ shows
that every positive $u$-degree Hermite coefficient of the conditional
probabilities given $g_R$ vanishes: the Gaussian creation operator
$x-\partial_x$ raises that degree by one. Thus the marginal kernel
ignores $u$. This remains true after the Gaussian convolution used
in training, since independent Gaussian blurring commutes with
averaging out $F$. Write $p_\infty(y)$ for this marginal of
$k_\infty$ on $R$ and $p_d(y)$ for the corresponding marginal at
dimension $d$. These converge in $L^1$.

Consider a comparison law with the same frame, design $X'$ and
training coins, and independent row labels from
\[
       q(y)=(1-\epsilon)p_\infty(y)+\epsilon\,{\bf 1}/D,\qquad
       Y=X'V_R,\qquad Z=X'V_F.
\]
Here $V_R,V_F$ are the frame blocks in fixed orthonormal coordinates.
Under this law, given the frame on $R\cap u^\perp$, the training
data and coins are independent of the Haar direction $Vu$ in the
remaining space. For sufficiently small $h>0$ the comparison
probability of $\|K(W)-B\|_{\op}<h$ is therefore at most $e^{-cd}$
with $c>0$ independent of $\epsilon,h$. Indeed the event requires
$\|P_W Vu\|^2\ge u^\top B u/2>0$.

We first pay for changing the marginal label probabilities given
$Y$ and then for their dependence on $Z$. Under the actual law,
with probability tending to one,
\[
 \sum_{i=1}^n\log\frac{p_{d,M_i}(Y_i)}{q_{M_i}(Y_i)}
 \le n\big[-\log(1-\epsilon)+o(1)\big].
\]
The summands have uniformly bounded second moments at each fixed
$\epsilon$ by the finite alphabet and the positive floor of $q$.
Their expectations converge by bounded continuity of finite entropy
and $L^1$ convergence. Also take $p_{d,M_i}(Y_i)\ge d^{-4}$ for
every row, losing at most $nD d^{-4}$ in probability.

To integrate the remaining likelihood under comparison, condition
on the frame, $Y$, marks, coins, training product history and $X'W$
(the action on an orthonormal basis of $W$). Set $U=W+\ran V_R$.
Successive Gaussian conditioning leaves an independent standard
rectangle off $L$ and $U$, since every previous forward input is
in $W$ and $X'{}^\top L\subset W$. Hence the conditional law of
$Z$ is
\[
  \mu+P_{L^\perp}G\Sigma^{1/2},\quad
  \mu=X'P_U V_F,\qquad \Sigma=I-V_F^\top P_U V_F,
\]
where $G$ is a fresh standard normal array. No validation
measurement is included in this calculation.
For $\|K(W)-B\|_{\op}<h$ one has $\|P_U V_F\|_{\op}=O_B(\sqrt h)$.
Indeed the least singular value of a basis of $W$ projected off
$V_R$ is at least $\sqrt{\eta-h}$, and the original projection onto
$V_F$ has norm at most $\sqrt h$. Restrict also to
$\|X'P_U\|_{\op}\le C_1\sqrt d$ and $\|Z\|_\fro\le C_1\sqrt d$,
which costs vanishing actual probability for sufficiently large
$C_1$. The first condition is measurable at the disclosure and gives
$\|\mu\|_\fro=O_B(\sqrt{hd})$.

Take $\ell=\dim L$ pivot rows of an orthonormal basis of $L$
with absolute minor at least $\binom n\ell^{-1/2}$ by Cauchy--Binet.
On the other rows the principal submatrix of $I-P_L$ has determinant
equal to the squared minor by the determinant lemma. Put $f=\dim F$.
The conditional density on the nonpivot rows relative to independent
standard Gaussians is at most
\[
  \binom n\ell^{f/2}\det(\Sigma)^{-(n-\ell)/2}
                          \exp\{O_B(\sqrt h\,d)\}
\]
on the norm restriction for these rows, since the covariance is
at most identity and the cross term costs at most
$\|\mu\|_\fro\|Z\|_\fro$. The remaining likelihood is the product of
$k_{M_i}(Y_i,Z_i)/p_{d,M_i}(Y_i)$. Bound pivot factors by $d^4$
each, then integrate the others against independent standard normals
after dropping the norm restriction. Each integrates to one. All
choices of pivots are made from the disclosure, and the calculation
also holds with empty blocks. Since $\ell=O(\log d)$ the total
additional cost is $\exp\{o(d)+O_B(\sqrt h\,d)\}$. Choose $\epsilon$
and then $h$ small compared to the spherical exponent. This excludes
a neighborhood of $B$ in the actual law, contradicting support.
This proves \eqref{eq:uniformcompression}.

Finally, for each large integer $j$ take the first $j$ programs
from Section~\ref{sec:countable}, using one common $\lambda=1/j$
and a common finite refinement of their training labels. Compute
all products as full products, extending a row input by zeros and
discarding unused rows of a forward reply. Cap the training aspect
at $[1/j,j]$, using a fixed output outside this interval. Widen the
interval if necessary to include the integer caps used by these
programs. Include the extra directions specified above in $W$.
The costs, including all branches and the held-out reads of $W$,
are at most a finite integer multiplier $b(j)$ times $a_i(d)$
for all large $d$, since in the first regime only boundedly many
products are used for each fixed $j$. Increase $b(j)$ strictly
if needed.

Choose increasing dimension cutoffs so that, at fixed $j$, throughout
the interval and over all finite kernels the probability in
\eqref{eq:uniformcompression} of discrepancy above $1/j$ is at
most $1/j$ thereafter, and the stated costs hold. These cutoffs
exist by uniformity. They specify a deterministic sequence of rules,
without any effective bound on its delays. Use the largest allowed
$j$ whose cutoff has passed and whose multiplier fits $b_d$, also
imposing $b(j)\le\sqrt{\log(ed)}$. Use a fixed space if none is
available. Then $j\to\infty$ and the compression error vanishes.

For the last step use only the \emph{fixed robust witnesses}
constructed in Section~\ref{sec:countable}, with strict margins at
every finite approximation. We do not claim that an arbitrary
program retains its behavior under a small perturbation.
Couple to the original experiment with unchanged labels.
The normalized operator error $\|X'-X\|_{\op}/\sqrt d$ tends to
zero in probability. At the finite steps this is an additional
vanishing normalized input error. It changes only a vanishing
fraction of the ideal continuous-boundary colors, up to the fixed
approximation tolerances. At a power step it perturbs the weighted
operator at fixed colors by $o_{\Prob}(1)$ by bounded weights and
normalized design norm. Use the noise gap and residual bounds
directly for this perturbed operator, with a fresh independent
Gaussian start, as in Section~\ref{sec:countable}. Across branches
the simulator noise is independent on the successive fresh blocks.
Thus the same finite backwards choice of strict tolerances works,
without any continuity estimate for a growing product of approximate
operators.

More explicitly, follow this one program ignoring the others.
At each refresh designate the successful perturbed candidate for
analysis, with a default on failure, before exposing its fresh
block. Couple the refresh to the same candidate on the original
fresh design and labels. The finite products differ by the above
vanishing error in addition to the prescribed fixed allowances.
Let $\mathcal H$ be generated by the frame, the main sample, the
preceding blocks, the coins and coupling variables used so far in
this one program, and this designation. Exclude the fresh rows,
their marks and fresh randomization. Neither the program nor this
designation uses discarded rows of extended forward replies. Conditional standardization of the original
block as in \eqref{eq:refresh} gives an ideal reference seed
$W_{\rm ideal}=eVU+\sqrt{e/d}\,Z$ with
\[
      \mathcal L\big(\vecop(Z)\mid\mathcal H\big)
                              =\mathcal N(0,I).
\]
Only the standardized noise is independent of the frame.
Use this ideal history without conditioning on earlier success.
Different programs may use the same design. The argument for
one of them supplies a member with the
required alignment in $W$. Taking arbitrary fixed accuracy and
applying the compression estimate proves the assertion.
\end{proof}

\subsection{Decisions and the limits of adaptation}

Consider any fixed finite action set with given bounded measurable
losses on a new response. Without calibration or knowledge of the
link, a learner can attain the Bayes risk for observation matrix
$A_i$ to any fixed tolerance with a sufficiently large fixed budget
multiplier. The same statement in limiting upper risk holds with
the arbitrarily slowly growing multiplier at \emph{every} aspect,
including rank jumps. To see this, use the same validation span and
net, minimizing empirical loss over its projections and all functions
from a slowly refining finite partition of the projected coordinates
to actions. No degradation is necessary. The extra log cardinality
is at most $O(\log(ed))$ at the preceding table sizes. Holdout
generalization follows as before. Along any sequence of spans
having limiting matrix $B\succeq A_i$, the oracle completion
inside the span has a net approximation with a subsequential limiting
alignment and hence a limiting Gaussian observation dominating
$A_i$. For each fixed rational-box decision its risk converges:
couple the same $g,M$ and Gaussian auxiliary noises, and use zero
boundary probability under the standard Gaussian observed marginal,
even at exact recovery. Such decisions approximate Bayes risk
arbitrarily closely by conditional expectation. Compactness, or the
same contradiction as above, proves the assertion. A fixed finite
number of test rows with a joint bounded response loss is handled
by disjoint validation tuples and partitions of the product.
The upper comparisons therefore give exact limiting risk at
continuity. No orientation learned from the law is needed for this
task.

Two stronger demands fail.
\begin{enumerate}
\item Even the full data cannot in general calibrate a \emph{signed}
latent prediction without a link. In rank one use the two laws
$M=g$ and $M=-g$. The simultaneous reflection of $V$ and the law
leaves the entire observed sample and a fresh feature unchanged,
and negates the target sign. Average zero-one risk is $1/2$.
With the law known a normalized sample cross moment has strictly
positive limiting correlation at every positive aspect.
\item The unknown-law conclusion cannot hold uniformly over the
kernels on a fixed countable space. Let $M=(j,c_j\operatorname{sign}g)$
with $j$ independently uniform on $1,\ldots,L$ and fixed unknown
signs $c_j$. Give the learner the entire training matrix.
Under a uniform prior on the signs, except on an event of probability
at most $\binom n2/L$ there are no training collisions. On this
event the observed bits are independent fair coins even conditional
on the features and $V$. Any rank-one reported space then has
expected overlap $1/d$. Taking $L\gg d^2$ gives a minimax obstruction.
For each of these links, knowing the signs recovers the ordinary
sign labels. The normalized sum of the signed rows attains squared
overlap tending to $(2\alpha/\pi)/(1+2\alpha/\pi)$ with $d$ reads:
the longitudinal mean is $\sqrt{2/\pi}$ and the perpendicular noise
in the average has squared norm tending to $1/\alpha$. The obstruction
also applies to predicting the new coded bit given its index,
since its sign key is fresh except with probability at most $n/L$.
\end{enumerate}

\section{What a second look can change}\label{sec:stream}

Consider full access to each row and its mark exactly once with
unrestricted temporary work and $o(d^2)$ bits surviving between
rows. Use the one-pass experiment theorem of \cite{pass}. With one
channel and no quotas its maximal Gaussian observation has matrix
\[
      Q_*(t)=I-v(t)^{-1},\qquad \dot v(t)=J(I-v(t)^{-1}),\qquad
                         v(0)=I,\qquad t=\alpha .
\]
Indeed the residual covariance of that theorem is $I-Q$ in our
notation. Rescaling its frame by $1/\sqrt d$ and inputs by
$\sqrt d$ preserves projections. Its full allowance permits this
derivative and every admissible derivative is bounded by the same
monotone map. Compare trajectories by integral iteration on
$I\pre v\pre e^\alpha I$, using $J(Q)\pre(I-Q)^{-1}$ by conditional
variance and local Lipschitz continuity by \eqref{eq:der}.
Smaller experiments, including mixtures, can be simulated by the
larger one. The predecessor also gives attainment with sufficient
memory of order $d\log d$.

\begin{proposition}\label{prop:pass}
If $\Prob(\E[g\mid M]\ne0)>0$ and $S=\ran N_\alpha$, then
$0\prec Q_*(\alpha)|_S\prec N_\alpha|_S$ at every positive aspect.
Both vanish off $S$. For some bounded statistic of the mark the
optimal one-pass squared risk is strictly greater than a risk achieved
by $O(d)$ reads, or by a fixed number of passes retaining
$O(d\log d)$ bits.
\end{proposition}
\begin{proof}
Picard iteration bounds $Q_*(t)$ by $N_\alpha$ for $0\le t\le\alpha$
by comparison with successive unseeded iterates at $\alpha$.
For $t>0$ each substitution gives the next space $\mathcal D(S')$
from the previous support $S'$: an integral of positive matrices
of constant range has that range. Thus $Q_*(t)$ has range $S$.

Write $P=Q_*(\alpha)$, $g=Y+\xi$ with independent Gaussian components
of covariances $P,I-P$. For $b=(I-P)^{-1}\E[\xi\mid M,Y]$,
$\E[b\mid M]=m=\E[g\mid M]$ and $\E[b\mid Y]=0$. Equality in
a nonzero direction $u\in S$ for $J(P)\suc J(0)$ would imply
$u^\top b=u^\top m$ almost surely. Taking moments against $Y$
gives $u^\top J(0)P=0$ since $\E[Y\mid M]=Pm$. Hence $J(0)u=0$
and $u^\top J(P)u=0$, impossible on $S=\mathcal D(S)$.
By monotonicity and continuity at zero,
$\alpha J(P)\succ\int_0^\alpha J(Q_*(t))\,dt$ on $S$.
Therefore $P\prec T_{\alpha,0}(P)\pre N_\alpha$ there.

Take a bounded statistic $f(M)$ with $\E[g f(M)]\ne0$ by truncation.
For $t<1$ close enough to one the experiment at $tN_\alpha$
strictly dominates $P$ on $S$ by adding nondegenerate Gaussian
noise. The stronger posterior mean of $f$ is nonconstant by its
covariance with the observation. Its conditional variance given
the weaker observation has positive expectation by the positive
Gaussian transition densities. This gives the risk gap, and
Theorem~\ref{th:pred} makes it attainable.

The finite linear construction can also be streamed. The finite
marks and block codes cost $O(d)$ bits. Use a fixed number of passes
for the products, storing rounded forward scores in order and
$d$ rounded partial sums per transpose column. On polynomial ranges
with mesh $d^{-10}$, the accumulated rounding over $O(d)$ additions
per entry and fixed products has vanishing normalized error by
the Gaussian norm bounds and score continuity used in the seed
construction. Use polynomial cutoffs, with failure of vanishing
probability. The constants can be built into the transitions.
This costs $O(d\log d)$ retained bits. It supplies only an
implementation for a particular number of passes.
\end{proof}

\paragraph{One channel, four risks.}
For any fixed $h\ge2$ set $r=h+3$. Write $s_j=\operatorname{sign}g_j$
and $a_j$ for the sign of $|g_j|$ minus the median of $|N(0,1)|$.
An independent uniform type $J$ in $\{0,\ldots,h\}$ reveals one bit:
\[
  Y_0=s_1a_1,\qquad Y_j=s_j a_{j+1}\ (1\le j<h),\qquad
  Y_h=s_h s_{h+1}s_{h+2}s_{h+3}.
\]
Marks are $(J,Y_J)$. Predict the bit given the new feature and
type under squared loss, with actions clipped to $[-1,1]$. Equivalently
output a vector with one action per type. All bits are balanced.
The mean generates just axis 1, since $\E[|g_1|a_1]>0$ and given
the first score and mark all remaining means vanish. Apply the
previous proof to $Y_J{\bf1}_{J=0}$ to see strict improvement
from one pass to linear reads. The other types have error one
given axis 1 alone. Also every second Hermite coefficient given
the mark vanishes, by parity, independence and the centering of
each $a_j$.

The recursion stays diagonal since sign flips only permute marks
within types. The last three coordinates have zero conditional means
and covariance defects even when all chain coordinates are known:
the remaining mark constrains just the parity of three independent
signs. Lemma~\ref{lem:open} on the chain at any larger aspect
therefore rules them out of $P_\alpha$. Conversely the supports
of $P_\alpha$ stabilize at large aspect and include the first
axis. If axis $j<h$ is present but $j+1$ absent, the missing
covariance defect at $j+1$ has strictly positive second moment.
Indeed a positive Gaussian observation of $g_j$ gives a nonzero
conditional prediction of $s_j$ and
$\E[(g_{j+1}^2-1)a_{j+1}]>0$. This lower bound persists at larger
aspects by nesting, contradicting $\alpha\|\cL_{P_\alpha}\|\le1$.
All chain coordinates are therefore present and tend to exact
recovery by monotonicity and the fixed point identity. Conditional
discovery can require successively opening every new axis, since
before its predecessor is seen each later missing axis still has
zero mean and second defect. This describes the construction, with
no depth lower bound for all algorithms.

At sufficiently large continuity aspects the $d\log d$ regime
strictly improves the type 1 risk, and the errors before the final
type can be made small by taking the aspect large. The last bit
still has risk at least $1-o(1)$ conditionally on its type under
all subquadratic budgets by Theorem~\ref{th:pred}. With all entries,
minimize empirical error on a fixed small-radius $\rho$-net of the
frame manifold of size at most $(C_r/\rho)^{dr}$. A nearest frame
has arbitrarily small population error as $\rho$ decreases by
Gaussian continuity at the thresholds. Hoeffding and the union
bound give the same for the empirical minimizer at large fixed
aspect. With sign actions the squared loss is four times the
classification error, so make the final risk below $1/(2(h+1))$.
Choose an aspect avoiding the countable jumps. This proves all
three strict decreases for the same prediction problem. It does
not identify the exact full-data risk.

\section{The empirical fitting region for a hidden frame}\label{sec:fitting}

The preceding experiment compares predictions after training. It
does not specify what happens on the rows that produced the estimate.
We now give the whole empirical fitting region for those rows. This
also explains why estimating the hidden directions constrains what
the learner can fit in the orthogonal complement.

Assume the marks take finitely many values and their kernel is known.
Fix either one of the following two regimes at continuity of the
indicated curve at $\alpha$:
\[
 \begin{array}{ccc}
  \text{hard budget class}& Q&\text{attainment to fixed accuracy}\\
  o(d\log d)& N_\alpha&O(d)\\
  o(d^2)& P_\alpha&O(d\log d).
 \end{array}
\]
Set $a=1/\alpha$ and $u=\sqrt a$. In latent coordinates write
$S=\ran Q$ first, $s=\dim S$. In formulas on the active block use
$Q$ for its restriction, $R=I_s-Q$, and $g_S$ for the corresponding
scores. Thus $0\prec Q\prec I_s$ when $s>0$. Use the marginal mark
channel on this block. Given this channel and independent standard
normal $z$ define
\begin{align*}
 B&=Q^{1/2}g_S+R^{1/2}z,\qquad b=b_Q(M,Q^{1/2}B),\\
 \zeta&=Q^{-1/2}\E[g_S\mid M,B]=B+Q^{-1/2}R b,\qquad
 f=u^{-1}Q^{-1/2}R^{1/2}b .
\end{align*}
The fixed point identity gives $J(Q)=aQ R^{-1}$ on this block,
hence $\E ff^\top=I_s$. Let $\mathcal G$ consist of orthogonal
transformations on $S$ preserving the law of $(M,g_S)$ when
applied to its second component and commuting with $Q$.

For any fixed output width $p$ take a contraction $C\in\R^{s\times p}$.
At time zero supply $M,B$ and independent uniforms. Independently
draw successive centered Gaussian increments of a $p$-vector
with deterministic cumulative covariances $0=L_0\pre\cdots\pre L_J=I_p$,
and write $Z$ for the total and $\mathcal A_j$ for the available
information through increment $j$. Use any terminal $p$-vector $D$
satisfying
\begin{equation}\label{eq:residual-cost}
 \E DD^\top\pre I_p,\qquad \E fD^\top=0,\qquad
 \E\Cov(D\mid\mathcal A_{j-1})\pre I_p-L_j \quad(1\le j\le J).
\end{equation}
Consider the following pair, consisting of latent cross Gram and
empirical target law:
\begin{equation}\label{eq:training-law}
 \left(\binom{Q^{1/2}C}{0},\
 \mathcal L\left(M,C^\top\zeta+
              (I_p-C^\top C)^{1/2}(Z+uD)\right)\right).
\end{equation}
When $s=0$ omit $B,b,\zeta,f$ and the active coordinates.
In particular the fit retains all the Gaussian freedom then,
even when additional directions become accessible at a larger cost.

\begin{theorem}[Training laws]\label{th:training}
For every fitted frame $H\in\St(d,p)$ in the stated budget class,
the distance of
\[
 \left(V^\top H,\ \frac1n\sum_{i=1}^n\delta_{(M_i,H^\top x_i)}\right)
\]
to the closure of \eqref{eq:training-law} tends to zero in probability.
Use Frobenius distance plus quadratic Wasserstein distance, with
finite marks coded distinctly. Every target can be approached with
high probability to any fixed tolerance at the indicated cost,
where for attainment in the second regime we identify cross Grams
under left multiplication by $\mathcal G$ on $S$. No identification
is needed for the entire empirical law, nor for the cross Gram in
the first regime.
\end{theorem}

This group is for the \emph{marginal} channel on the learned
coordinates. We do not claim impossibility of resolving all its
elements using finer information from the remaining coordinates.
For scalar even links it is exactly sign ambiguity. For a centered
scalar channel with positive second plateau the formula changes
from the pure Gaussian law to the positive-location law only at
the logarithmic price.

\paragraph{A single index.}
At a positive scalar location $q$ the active block has dimension
one. The constraint on the learned component of a width-$p$ fit is
just a vector $c$ of norm at most one. The cross Gram and the
fitted columns in the convention of \eqref{eq:training-law} are
\[
 \sqrt q\,c^\top,\qquad
 c\,\frac{\E[g\mid M,B]}{\sqrt q}
            +(I_p-cc^\top)^{1/2}(Z+\sqrt a\,D).
\]
The time-zero score in the orthogonality condition can equivalently
be written $F=\sqrt q\,b_q$, since $f=\sqrt{(1-q)/a}\,F/q$.
In particular the remaining fit is constrained even if only one
column is requested. If $q=0$ this condition disappears. Together
with Section~\ref{sec:scalar} this gives the rank-one result for
Gaussian features. The sample size, the measurement budget and
whether the test cases arrive after training all enter this
specialization. No stability assumption on the estimator is used.

\subsection{An observable list with a correctly fitted frame}

We use limits in the following order. First let the dimension
increase for fixed program parameters. Then send tolerances to
zero, using arbitrarily small fixed fractions of the sample for
refresh and validation. A statement of vanishing error in this
order means the limiting upper probability of any fixed excess
tends to zero. The costs asserted for attainment are at a fixed
tolerance.

There is a finite observable list of $s$-frames $E$, with one
member satisfying, in these limits,
\begin{equation}\label{eq:anchor}
 V^\top E\longrightarrow\binom{Q^{1/2}}0,\qquad
 \operatorname{emp}(M,XE)\longrightarrow\mathcal L(M,\zeta)
 \quad\text{in }W_2.
\end{equation}
The first regime needs only a single member. Use the construction
of Section~\ref{sec:seed} before validation, with main aspect
$\beta\uparrow\alpha$. Its final closed block is $S$ for sufficiently
accurate choices. Indeed every intermediate approximate inclusion
produced at fixed parameters is in the span of a finite observable
list of bounded arrays. An inclusion with a nonzero component
off $S$ is impossible: choose its approximation sufficiently close
while keeping its norm bounded, and apply the corresponding upper
bound to the whole span. Conversely, if the last block missed any
of $S$, its limiting matrix could not dominate a matrix arbitrarily
close to $Q$ on $S$. More explicitly the terminal block contains
the support of the lower comparison matrix in Lemma~\ref{lem:open}
in the second regime, and this support equals $S$ for nearby
smaller aspects. The first regime uses the mean closure directly.
All inclusion arguments are for fixed design parameters with
accuracy of simulating the given finite history still free.

Decrease the seed $e>0$ towards zero and choose a sufficiently
long fixed history, so both last iterates tend to $Q$. In the
second regime the restricted seed limit is bounded above by
$P_\beta$ by comparison with the seed on all coordinates,
and below by the lower comparison matrix. In the first regime
use the supersolution argument in Section~\ref{sec:seed}.
Use the polar normalization of the last $F_j$. Lemma~\ref{lem:prefix}
gives the first assertion of \eqref{eq:anchor}. Its raw forward
field is $Y_j+B_{j-1}R_j$ in the row convention. In the ideal
nested experiment the scores at these two dates differ by vanishing
mean square by the score martingale and continuity. Hence normalizing
the columns gives precisely the asserted $\zeta$ on the main sample.

One must include the rows used for refresh. Small row fraction alone
need not imply small fitted energy. Arrange one last fresh refresh
on the final closed block, since $\mathcal D(S)=S$. Give it
$\lfloor\rho d\rfloor$ rows and take $e/\rho$ arbitrarily small
after all the preceding signal strengths have been chosen. In fact
choose the main aspect and refresh fractions first. After reaching
the prescribed block one may fix a preliminary strength on it and
divide by that strength for this last refresh. Thus the constants
in this refresh can be fixed before $e$, adjusting the accuracies
of simulations backwards. For $s=0$ no refresh is necessary.

Here are details giving vanishing omitted energy for any bounded
fixed-width output of the final ideal main calculation, also with
independent extra coins. Given all earlier data and $V$, fix the
successful member before the last refresh, using a measurable
default on failure. Carry out this designation with the frame and
the earlier coupling variables in the analysis, without using
later tests of the fitted scores. Condition on the new
rows projected on the bounded-dimensional span of that member
and $V$, their marks and the independent row randomization.
The norm of the design in this span divided by $\sqrt d$ is
$O(\sqrt\rho)$ with high probability. In the perpendicular columns
the fresh design is an independent Gaussian array. Resolve it
along the orthonormalized left scores used in the refresh and
their orthogonal complement. The latter part remains independent
of the seed. On the former part the standardized normal coordinates
enter the ideal standardized seed noise with a deterministic matrix
of norm at most $C\sqrt{e/\rho}$ by \eqref{eq:refresh}. Indeed
standardize the fresh Gram exactly in the coupling, replace its
factor by its limiting value, then add independent noise completing
to identity. The fill in the bounded-dimensional span is independent.
The seed noise so obtained has the same standard Gaussian law
given all earlier data, including the main sample. Exceptional
singular Grams may use an independent seed in this analysis.

By Gaussian regression given that seed noise the conditional mean
of the perpendicular design has norm at most
$O(\sqrt{e/\rho})\sqrt d$ with high probability. The conditional
covariance of the remaining array is bounded by identity. On any
of the fixed output columns the conditional expected squared norm
of its centered action is $O(\rho d)$, since the output now uses
only the main sample, ideal seed and independent coins. On
\emph{earlier} refresh blocks the ideal seed is jointly independent
of those blocks and the main sample given $V$, so the ideal output
has ordinary Gaussian scores there. The same is true on a fresh
validation block. This proves the omitted energy estimate in the
successive limits by Markov's inequality. Transfer back to the
actual good member by its arbitrarily small fixed error and the
norm of the whole design. This also proves the assertion for
continuations below, without assuming stability of a general
adaptive fit.

\subsection{The upper bound and the transport metric}

Lemma~\ref{lem:marked} below extends the Gaussian projection
argument of \cite{proj} to known row marks. It says that an iid
standard normal matrix with any independent row marks converging
empirically in $W_2$ admits, for a fitted frame of fixed width
using subquadratic scalar measurements, only laws approaching
\[
                    (\text{mark},Z+uD)
\]
in $W_2$. Here one uses the schedules of \eqref{eq:residual-cost}
without the orthogonality condition, starting with these marks
and independent randomization. Additional parameters independent
of the Gaussian matrix jointly with the marks are allowed.
All widths used here are fixed.

Append the list of \eqref{eq:anchor} to an arbitrary fitting rule
$H$. By Theorem~\ref{th:prices}, the entire span has overlap matrix
at most $Q+o_{\Prob}(1)I$ in the successive limits. At each
accuracy it is a single observable span of bounded dimension.
Consequently for the good $E$,
\[
 V^\top H=V^\top E E^\top H+o_{\Prob}(1).
\]
One may take a sufficiently slow diagonal, retaining the little-oh
budget of the class, the sublinear span, arbitrarily small simulation
errors and high probability of a good member. To choose the member
in an analysis of Gaussian fitting, condition on all true scores,
$V$ and marks. We may then measure $XE$ for each candidate and
choose by its empirical law and overlap errors. The additional
linear cost per member is allowed. We have not conditioned on
success of a possibly data-dependent branch.

Add a small fixed independent Haar frame times $\delta$ to $H$
and normalize by polar decomposition. This changes the record by
$O_{\Prob}(\delta)$ and preserves the displayed relation.
The projection off $V,E$ now has a positive singular value margin
at fixed $\delta$ by asymptotic perpendicularity. Put
\[
 C=E^\top H,\quad W=\operatorname{polar}((I-VV^\top)E),
 \qquad H_0=\operatorname{polar}(P_{\spanop(V,E)}^\perp H).
\]
Since $Q\prec I$ on the active block, $P_E^\perp V$ has a positive
singular margin. We obtain
\[
 E=V_S Q^{1/2}+W R^{1/2}+o_{\Prob}(1),\qquad
 H=EC+H_0(I_p-C^\top C)^{1/2}+o_{\Prob}(1).
\]
Apply the Gaussian input on $V^\perp$ to $[W,H_0]$ with initial
marks $(M,g)$. Given the parameters every original measurement
is a translated linear measurement of the perpendicular matrix.
At $s=0$ this already proves the desired result since $g$ can be
sampled given $M$ at time zero.

For positive $s$ work along typical deterministic records and
approximating finite schedules. Split their normal and displacement
columns into learned and residual parts $Z_1,Z_2,D_1,D_2$. Let
\[
 B'=Q^{1/2}g_S+R^{1/2}Z_1,\qquad L=B'+uR^{1/2}D_1 .
\]
By \eqref{eq:anchor} the law of $(M,L)$ approaches that of
$(M,\zeta)$ in $W_2$. The law of $(M,B')$ is exact.
The right quadratic transport metric here is
$A=Q R^{-1}$, rather than the Euclidean metric. Indeed
\[
 \E\|L-B'\|_A^2\le a\tr Q=\E\|\zeta-B\|_A^2 .
\]
At fixed mark the derivative of $B\mapsto\zeta$ multiplied on
the left by $A$ is
\[
 Q^{1/2}R^{-1}\Cov(g_S\mid M,B)R^{-1}Q^{1/2}\suc0 .
\]
Thus after conjugation by $A^{1/2}$ the map is the gradient of
a convex function. The source conditional on the mark has a
density. By quadratic optimal transport this coupling is the
unique minimizer conditional on each mark. Any weak limit of the
approximating couplings must realize it by the cost bound and
lower semicontinuity. The fixed first marginal and $W_2$
convergence of the second give uniform integrability of squares,
so along the approximations
\begin{equation}\label{eq:anchorf}
 \|D_1-f(M,B')\|_{L^2}\longrightarrow0,\qquad
              \E D_1D_2^\top\longrightarrow0 .
\end{equation}
The last conclusion uses positivity of the joint second moment
slack and $\E ff^\top=I_s$.

\subsection{Removing a block of correlated innovations}

It is tempting to reveal $Z_1$ at time zero, but even a tiny
cross covariance could then disclose a future innovation exactly.
We remove the whole block with one suitably chosen noise level.
Write $S_j$ for the old cumulative covariance, and put
$T_j=I_s-S_{j,11}$ and $H_j=S_{j,21}$. Reveal
$N=(Z_1+\sqrt\xi\,N_0)/\sqrt{1+\xi}$ for an independent standard
normal $N_0$, keeping $N_0$ hidden. This reveal is independent
of $Z_2$. In the enlarged filtration the successive innovations
of the conditional mean of $Z_2$ sum to $Z_2$ and have cumulative
covariance, by Gaussian regression,
\[
       \widetilde L_j=S_{j,22}+H_j(T_j+\xi I_s)^{-1}H_j^\top .
\]
They are independent of the preceding enlarged past. Simulate
the remaining old variables after each innovation using fresh
uniforms supplied initially. This gives predictors at least as
accurate as in the enlarged filtration.

For a unit vector $x\in\R^p$ and $v\in\R^s$, before increment $j$
predict $x^\top D_2+v^\top D_1$ with the old predictor, then subtract
$v^\top f_N$ where $f_N=f(M,Q^{1/2}g_S+R^{1/2}N)$. The resulting
root mean square error in predicting $x^\top D_2$ is at most
\[
 \big[x^\top(I-S_{j,22})x-2x^\top H_jv+v^\top T_jv\big]^{1/2}
                   +\|v\|\|D_1-f_N\|_{L^2}.
\]
We require one $\xi$ for all dates, without a lower bound on the
smallest positive eigenvalue of $T_j$.

Fix $\epsilon>0$. Prepare more than $3sp/\epsilon^2$ bands
$a_i>\xi_i>b_i>0$ with $a_1\le\epsilon$, $b_i\le\epsilon^2\xi_i$
and $a_{i+1}\le b_i/4$. After each $a_i$ choose $\xi_i$ small
enough that replacing $Z_1$ by the noisy version changes $f$
in $L^2$ by at most $\epsilon\sqrt{a_i}$, by continuity in
$L^2$ of Gaussian smoothing. At each date fix an orthonormal
eigenbasis in decreasing eigenvalue order. In some band every
eigenpair $T_j w=t w$ of these bases with $t$ in the band
satisfies
\[
                        \|H_jw\|\le\epsilon\sqrt t .
\]
Otherwise choose one offending pair from each band and pass to
more than $3p/\epsilon^2$ pairs having the same eigenvalue index.
Since $T_j$ decreases in matrix order their dates are in strictly
increasing order. Project the sum of future first-block increments
on the chosen $w$, dividing by $\sqrt t$. These standardized
variables have vector correlations $-H_j w/\sqrt t$ with $Z_2$.
Between two dates $j<l$ the absolute correlation is
$|w_j^\top T_l w_l|/\sqrt{t_jt_l}\le\sqrt{t_l/t_j}$ even if
the eigenvectors rotate. Their Gram norm is at most three by
geometric summation. Bessel's inequality therefore bounds the
sum of squared vector correlations by $3p$, a contradiction.

Use $\xi_i$ of that band, taking $v=(T_j+\xi_i I)^{-1}H_j^\top x$
on eigenvalues at least $a_i$ and zero elsewhere. Positivity of
$I-S_j$ implies $H_j T_j^\dagger H_j^\top\pre I$ and
$H_j\ker T_j=0$, so $\|v\|\le1/\sqrt{a_i}$. Lost covariance gain
on smaller eigenvalues is at most $s\epsilon^2 I$ by the band
condition or the denominator $\xi_i$ below $b_i$. The squared
first error above is therefore bounded by
$x^\top(I-\widetilde L_j)x+s\epsilon^2$. The second error is at
most $2\epsilon$ eventually, by \eqref{eq:anchorf} on the finite
menu. This proves all required delay bounds up to $O_r(\epsilon)I$.

Remove the predictable component $\E[D_2 f_N^\top]f_N$, of vanishing
norm as $\epsilon\downarrow0$. This decreases the total second
moment. For additive slack $\delta'I$ divide the displacement
and increments by $\sqrt{1+\delta'}$ and append an independent
increment of covariance $\delta'I/(1+\delta')$ after the
displacement is fully known. This repairs all bounds at vanishing
$W_2$ cost. The original learned field is close in mean square
to $\zeta$ evaluated at $Q^{1/2}g_S+R^{1/2}N$. The pair $g,N$
can be sampled from this field's input and the mark by an initial
seed. This proves the upper assertion, letting the frame perturbation
vanish as well.

\subsection{Continuing from the same fitted block}

We give the triangular representation of \cite{proj} with the
additional orthogonality needed here. One can approximate $Z+uD$ by
\[
                \sum_{i=1}^b c_i(z_i+u h_i),\qquad
                \sum_i c_ic_i^\top=I_p,
\]
where $c_i\in\R^p$, $z_i$ are iid standard normal independent
of the initial variables, and the nonzero scalar functions $h_i$
are orthonormal, bounded and continuous in $(M,B)$, uniforms and
preceding $z$'s. Each is orthogonal to every coordinate of $f$.
The zero functions may come first. Indeed add a formal time-zero
component of Gram $I-\E DD^\top$ to the row of $L^2$ vectors $D^\top$.
In the Hilbert space perpendicular to the components of $f$, its
available projection just before increment $j$ has Gram dominating
$L_j$. Orthogonally extract successive unit vectors with prescribed
cross Gram the rows of $(L_j-L_{j-1})^{1/2}$. At each step the
remaining projected Gram dominates the required row Gram, so the
functional prescribing that row has norm at most one. Complete
to unit norm with unused functions of initial uniforms. At the end
the whole row has been extracted. Separate the formal component
and orthonormalize the function components in order, omitting
dependencies. The coefficient columns form an isometry. Using
these same coefficients on independent normals gives the original
increments in law, with all required arguments available in order.
The bounded continuous approximation can preserve orthogonality to
$f$ exactly by correction with a fixed bounded continuous vector
of initial functions having invertible cross moment with $f$,
followed by chronological orthonormalization. Existence follows
from $L^2$ density and $\E ff^\top=I_s$.

Here is the product calculation realizing this representation.
Return to the \emph{ideal} final seeded history of
Lemma~\ref{lem:prefix} at main aspect $\beta$. Use $U_0,\ldots,U_j$
as previous right columns and write $W$ for their concatenation
and any columns subsequently generated. In this calculation $W$
does not denote the frame used in the preceding upper bound.
Let $C_*=P_V^\perp W$, let $D_*$ be the population limit of
$V^\top W$ and let $L_*$ denote the matrix of left corrections
with rows $\ell^\top$. For the prefix these corrections are
$0,B_0,\ldots,B_{j-1}$. The target corrected row is
\[
                 W^\top x-\ell=D_*^\top g+z
\]
with normal $z$ independent of $(g,M)$ and row uniforms. Its
covariance $G_*$ equals the limiting Gram of $C_*$. Auxiliary
columns for zero functions can be independent Haar columns with
zero correction. They have independent standard normal fields
and zero limiting alignment. As in the finite history, one can
first project a fixed number of such columns off the frame and
the preceding history in the analysis, with vanishing norm error.
Their products are fresh Gaussian off the previous left span.

At each nonzero step use the terminal $Q_j^{-1/2}Y_j$ in column
convention for $B$ and preceding new corrected fields for the
preceding normals. Take $h=\beta^{-1/2}(h_i+\omega \eta_i)$
where $\eta_i$ are fresh independent centered bounded row variables
of unit variance, $\omega>0$ fixed until the end. Denote the
column of row evaluations by $\mathbf h$. Generate
\[
 w=X^\top\mathbf h/d-W\lambda,\qquad
 \lambda=\beta G_*^{-1}\E[zh],\qquad
                  \text{corrected field }Xw-\mathbf h .
\]
Only population constants enter $\lambda$. The extension of the
row calculation is
\begin{align}
 V^\top w&\longrightarrow D_{\rm new}=\beta\E[gh]-D_*\lambda ,
 \nonumber\\
 \E[z z_{\rm new}]&=\beta\E[\ell h],\qquad
 \E z_{\rm new}^2=\beta\E h^2 .                  \label{eq:joint-update}
\end{align}
Here $z_{\rm new}$ joins the centered joint Gaussian family,
still independent of the initial variables.

For detail, $G_*$ is the sum of the seed Gram repeated on
the prefix, identity on auxiliary columns and
$\beta\E[\ell\ell^\top]$ on all columns. This representation holds
initially by Lemma~\ref{lem:prefix}. It is nonsingular since the
first prefix column block carries only seed, subsequent left
functions have nonsingular Gram, and the fresh $\omega$ perturbations
give positive innovations. For $c=P_V^\perp w$,
$C_*^\top c\to\beta\E[\ell h]$ by cancellation of the normal
term. Write $c=C_* q+c_\perp$, $c_\perp\perp C_*$, using exact
regression coefficients. In the limit $q=G_*^{-1}\beta\E[\ell h]$.
Its prefix coefficients sum to zero, by the seed row of this
system; its auxiliary coefficients vanish. Thus $L_*q$ is
the projection of $\mathbf h$ on the old left functions to
vanishing normalized error. If the prefix is empty omit the seed
condition.

The unrevealed rectangle is Gaussian, and the perpendicular
transposes of the old left functions lie in the span of $C_*$.
Consequently $\|c_\perp\|^2$ tends to $\beta$ times the residual
second moment of $h$ off $\ell$. This and the old projection
give the asserted new Gram. The forward image $Xc_\perp$ is
orthogonal to $L_*$ and has inner product $d\|c_\perp\|^2$ with
$\mathbf h$ by the transpose formula. Its projection on the new
left span is therefore $\mathbf h-L_*q$ to vanishing normalized
error. Off that span its entries couple to fresh independent
normal variables of variance $\|c_\perp\|^2$, since we remove
only fixed rank. These assertions prove \eqref{eq:joint-update}
by induction, with empirical $W_2$ convergence from bounded
continuous functions, the Gaussian coupling and the law of large
numbers. They also justify the same small fixed perturbations of
the simulated seed as for the prefix.

We check carefully the limit of $D_*\lambda$ as the prefix grows.
The covariance rows of the terminal prefix noise $z^{(j)}$ against
all prefix noises are exactly the active rows of $D_*$ on the
prefix, namely $A_i$ at block $i$. Extend by zeros on the inactive
rows. Against auxiliaries both rows vanish. Suppose inductively
that previously generated columns have vanishing alignment and
vanishing covariance with $z^{(j)}$. In computing $D_*\lambda$
we may then use these covariance rows throughout, up to vanishing
error. Indeed, only the coefficients of previously generated
columns multiply errors. Their regression coefficients remain
bounded at fixed $\omega$ as the prefix grows. The conditional
covariance after regressing them off the prefix and auxiliaries
has bounded trace and successive innovation variances at least
$\omega^2$ by the independent perturbations. Its determinant
is thus bounded away from zero at fixed continuation length.
No inverse bound on the growing prefix Gram is required.

For fixed $\omega$ the limit in this induction uses independent
new normal fields of variance $1+\omega^2$. To maintain the
prescribed law of the functions, \emph{divide each new corrected
field by $\sqrt{1+\omega^2}$} when using it as an argument for
later functions. Auxiliary fields are unchanged. On the active
block the limiting alignment is now
\[
        \lim\beta\E[(g_S-z^{(j)})h]=0,
\]
because conditioning $g_S-z^{(j)}$ on $M,Y_j$ gives $b_{Q_j}$
and the limiting arguments beyond $(M,B)$ are independent of
them. Orthogonality to $f$ gives the zero. For the missing
coordinates use closure $\E[g_{S^\perp}\mid M,g_S]=0$.
The covariance with $z^{(j)}$ tends to zero by the second line
of \eqref{eq:joint-update}, since the last correction tends to
$b$ in mean square on the nested coupling. The new normal
variance tends to $1+\omega^2$ and cross covariances with preceding
new fields vanish by orthonormality. All independence statements
here use the joint Gaussian noise law. The induction starts with
the auxiliary block, and when $s=0$ uses only conditional centering.

Let $\omega$ decrease after these limits. With $w_i$ the new and
auxiliary columns, $D_0=\sum_i w_i c_i^\top$ has limiting Gram
$I_p$, vanishing cross Gram with $V,E$ and raw fields giving the
required residual term. In particular the Gram against $E$ follows
from the alignment and terminal noise covariances, since $F_j=U_jR_j$.
The raw shift in each nonzero column is
$\beta^{-1/2}(h_i+\omega\eta_i)$, giving $u h_i$ in the final
limit. Take the polar normalization of
\[
                    EC+D_0(I_p-C^\top C)^{1/2}.
\]
It changes the record by vanishing error by the design norm.
The omitted-energy argument above includes each of these columns.
All choices are made for fixed accuracy before taking dimension
large. In particular one must use the field rescaling above in
the actual finite continuation and choose the seed simulation
accuracies for that entire continuation. Each of its steps requires
just two additional matrix products.

\subsection{The orientation that can be checked}

For one member the desired record has now been constructed. On the
linear plateau no selection is needed. For a spectral list reserve
an independent validation block of diverging size $o(d)$ and
apply the continuation separately to each candidate. On any
exceptional numerical branch return arbitrary frames. For each
pair $E,H$ of candidate and continued fit, check three quantities:
the distance of the empirical training law to its target,
$\|E^\top H-C\|_{\fro}$, and the discrepancy of the validation
law of $(M,E^\top x)$ from the prescribed law of $(M,B)$.
Use $W_2$ in both law checks and select a minimum of the sum.
Measurements for these checks cost $O(d)$ per fixed candidate.
The good member makes the sum arbitrarily small. The validation
check uniformly approximates the population law on this finite
list, by independence given the frame and fitted pairs, uniform
Gaussian tails and compactness of cross Grams. The use of the full
training law in the first check does not require independence.

In any vanishing-error limit let $A$ be the limiting $V^\top E$
for the selected pair. The whole-span bound gives $AA^\top\pre Q$
in full latent coordinates. The validation law matches the target,
so $\Psi(AA^\top)=\Psi(Q)$ by Gaussian regression. Integration
of \eqref{eq:der} up to the endpoint, where $J(Q)$ is positive
definite on $S$, implies $AA^\top=Q$. Therefore the active rows of
$A$ equal $Q^{1/2}O$ for an orthogonal $O$.
The validation equality says precisely that $(M,O^\top B)$ has
the law of $(M,B)$. To see why this rotation commutes with $Q$,
take the log gradient in $B$ of the conditional mark probabilities.
Its second moment is
\[
          Q^{1/2}J(Q)Q^{1/2}=a Q^2(I_s-Q)^{-1}.
\]
The smooth strictly positive conditional probabilities for marks
of positive mass are preserved by the rotation, so this matrix
commutes with $O$. The scalar function $x^2/(1-x)$ is strictly
increasing on $(0,1)$. Thus $O$ commutes with $Q$. Conditional
Gaussian deconvolution now shows that $(M,O^\top g_S)$ has the
law of $(M,g_S)$, proving $O\in\mathcal G$. Finally, applying the
joint span bound to the selected pair forces $V^\top H=AC$ in
the limit. Compactness converts this argument into convergence
to the specified orbit. This proves Theorem~\ref{th:training}.

\section{Arbitrary marks and exact score disclosures}
\label{sec:singular}

The training formula has a useful extension to singular channels.
Knowing an axis exactly frees a Gaussian fitting constraint. This
requires proof even if that axis was obtained by passing to a
limit of imperfect estimates. We also separate the two sides of
any critical aspect.

Encode a standard Borel mark in $[0,1]$ by a fixed Borel embedding,
and use $W_2$ with this coordinate for the row law. Write
$\mathscr R(Q)$ for the closure in Theorem~\ref{th:training},
using the following convention on its support $S$. Write
$L=\ker(I-Q)$ and $U=S\ominus L$. In the expression for $B$ put
$B_L=g_L$ exactly. In $\zeta$ use $\zeta_L=g_L$ as well. On $U$
use the ordinary formulas with $(M,g_L)$ as the initial mark.
In \eqref{eq:residual-cost} impose orthogonality only for the
$U$ components of $f$. Equivalently, setting $R=I_S-Q|_S$, use
the possibly singular formula
\[
 f=\frac1u Q^{-1/2}
       \E[R^{1/2}g_S-Q^{1/2}z\mid M,B]\quad\text{on } S .
\]
Its $L$ component is zero. In particular when the entire active
space is saturated, all remaining Gaussian fitting freedom
is available with $(M,g_S)$ at time zero.

\begin{theorem}\label{th:singular}
For every fixed known mark kernel and any aspect $\alpha$, the
training record is confined to $\mathscr R(Q^+)$ and
$\mathscr R(Q^-)$ is attainable to each fixed tolerance, with
the same convention on orientations as in Theorem~\ref{th:training}.
Here
\[
\begin{array}{cccc}
 \toprule
 \text{budget class}&Q^-&Q^+&\text{attainment cost}\\
 \midrule
 o(d\log d)&N_\alpha&N_{\alpha+}&O(d)\\
 o(d^2)&P_{\alpha-}&P_\alpha&O(d\log d)\\
 \bottomrule
\end{array}
\]
In particular the whole empirical region is exact at continuity
even when marks reveal some of the scores without noise.
\end{theorem}

\paragraph{Approaching the locations.}
Use the mark partitions into successive dyadic intervals and their
midpoints, deleting null cells. Denote the encoded coarsenings
by $M_j$. Choose a sequence of aspects increasing to $\alpha$
from below or decreasing from above, avoiding discontinuities
of both curves for the full channel and for every coarsening.
For each such aspect $\beta$, the finite-channel locations
increase to their full counterparts. For $P$ use
Lemma~\ref{lem:partition} and continuity. For $N$ take finite
iterations first. Every finite unseeded step is strictly below
unity even with exact marks, since $J(Q)\pre(I-Q)^{-1}$. Thus the
finite-step limit follows by conditional moment convergence, and
then by taking the supremum of the iterates.

For clarity the one-sided limits here include $N_{\alpha-}=N_\alpha$
by the same finite-step argument, and $P_{\alpha+}=P_\alpha$.
For the latter, $Q_{\alpha,eI}$ is a supersolution on its unsaturated
block at slightly higher aspect and seed $e/2$, since the score
form is bounded there. Use Section~\ref{sec:order} and decrease
$e$ to zero. On the unsaturated block each endpoint satisfies the
unseeded fixed point equation. For decreasing limits the unit
spaces eventually coincide with the limiting one by nestedness
and finite dimension. Condition on its exact score and use ordinary
continuity on the remaining block. For increasing limits use
the monotone observation argument of Section~\ref{sec:order}.
In particular $\E ff^\top=P_U$ on $S$. Omitted coordinates are
centered given $M,g_S$: the fixed point equation gives zero
projected score on the omitted space, and Gaussian deconvolution
on $U$ conditional on $(M,g_L)$ gives the assertion.

We record explicitly the continuity of the fitted fields. Write
$m(D,A)=\E[g\mid A,D^{1/2}g+(I-D)^{1/2}z]$ on the entire latent
space. As $D_j\uparrow D$ and the marks refine to $M$, the
conditional means converge in $L^2$ on the coupling with common
$g,M,z$. Indeed their squared norms in expectation converge by
nesting the observations as in Section~\ref{sec:order}: the fields
of covariances $D_j$ can be realized as a Gaussian motion with
independent increments ending at $g$, observed jointly with the
marks. The last field is sufficient for its predecessors given
the last mark since the earlier conditional Gaussian bridges do
not depend on $g$. Zero-variance coordinates add no information.
The limiting conditioning includes the last field by mean-square
convergence. On the common-noise coupling, approximate the endpoint
posterior mean by bounded continuous functions of its inputs and
evaluate the same functions at the approaching inputs. The
projection identity and convergence of squared norms prove the
claim. For decreasing $D_j$ and fixed marks, after disclosing
the common saturated scores use total variation continuity of
the nonsingular observation kernel and truncation to get the same
convergence of norms and then the same coupling conclusion.

\paragraph{Attainment.}
Choose finite-channel continuity aspects $\beta_i\uparrow\alpha$
and increasing partition indices so that the corresponding finite
matrices $Q_i\uparrow Q^-$, by the preceding approximation. In
particular their supports equal $S=\ran Q^-$ eventually. Write
$Q=Q^-$, restricting to $S$. Take a finite schedule and any
displacement for this lower region. Jointly generate $M_i,B_i$
and $M,B$ on the common-noise coupling of the preceding paragraph.
At time zero in the finite experiment one can simulate $(M,B)$
conditionally on $(M_i,B_i)$ using initial uniforms and use the
old rule. This preserves all delay bounds, since the future
Gaussian increments are independent of the initial variables.
Moreover $\zeta_i\to\zeta$ in mean square by the posterior-mean
convergence and the positive lower bound on the active eigenvalues.

It remains to ensure all the orthogonality constraints, including
those whose directions disappear through saturation. Put
$u_i=\beta_i^{-1/2}$ and $R_i=I_s-Q_i$. Then
\[
 f_i=u_i^{-1}Q_i^{-1/2}
   \E[R_i^{1/2}g_S-Q_i^{1/2}z\mid M_i,B_i],\qquad
 \E f_i f_i^\top=I_s .
\]
For every bounded continuous $h$, moving $h(M_i,B_i)$ inside
the conditional expectation proves
\[
       \E[f_i h(M_i,B_i)]\to\E[f h(M,B)].
\]
The normalized residual in a saturated direction tends to
independent noise after multiplication by $-1$, which has
conditional mean zero. No strong convergence of $f_i$ is asserted.
Approximate the old conditional mean of $D$ given $M,B$ by
bounded continuous functions in $L^2$, then replace their arguments
by $M_i,B_i$ in the coupling. Cauchy--Schwarz with the identity
Gram proves $\E f_i D^\top\to0$. Subtracting this predictable
projection from $D$ costs vanishing mean square and improves
the moment bounds. Thus the finite-region records approach the
desired one. When $s=0$ use just the initial sampling.

Use Theorem~\ref{th:training} at this fixed $\beta_i$ on a prefix
of $\lfloor\beta_i d\rfloor$ rows. The ignored rows are independent
given $V$, with expected fitted energy per row $p$. They change
the record by vanishing distance as $\beta_i\uparrow\alpha$,
by coupling the discarded mass with a random retained row and
using bounded second moments. Replacing coded marks by true marks
costs at most their mesh. Every accumulation point of the allowed
orthogonal symmetries commutes with $Q$ and preserves $(M,g_S)$,
since both properties pass to the limit. This proves attainment
to each fixed tolerance, with no change in the order of cost.

\paragraph{Confinement.}
Let $Q=Q^+$ in full coordinates and let $D_S$ be an orthonormal
basis of its support. Keep the original fit and append independent
rows given $V$ to attain a slightly larger aspect $\beta_i$
decreasing to $\alpha$, at common continuities. Generate the
observable list of \eqref{eq:anchor} for this enlarged sample using
only a sufficiently fine finite coarsening. Write $Q_i$ for the
finite-channel location, chosen sufficiently close to the full
one at $\beta_i$. Thus $Q_i\to Q$. By the preceding posterior
convergence first at each fixed aspect, then in the decreasing
limit, the posterior means converge to $m(Q,M)$ in $L^2$ for
a suitable diagonal.

For the good member write $E_i$ in full coordinates with zero
columns on its kernel (equivalently multiply its support frame by
the transpose of that support's basis). Use as the learned frame
\[
            E_i Q_i^{1/2}D_S(D_S^\top Q_i D_S)^{-1/2}.
\]
This is orthonormal for all large $i$. Its limiting cross Gram is
$Q^{1/2}D_S$. The raw fields with the true marks have limiting
law $(M,\zeta)$ since the factor $Q_i^{1/2}$ first restores the
posterior mean with zeros on the missing coordinates. The finite
channel has zero missing posterior mean by closure. Thus shrinking
eigenvalues never need to be inverted. The mark mesh can be sent
to zero. For the original output the appended rows have vanishing
total normalized energy by conditional independence. Along a
sufficiently slow diagonal the enlarged experiment itself has
aspect tending to $\alpha$, and the joint span of the original
fit and the list still obeys the respective upper bound $Q$.
Use the same choice in analysis as for \eqref{eq:anchor}.

The columns corresponding to $L$ now agree with the true columns
of $V$ in norm up to vanishing error by their cross Gram.
Their fitted fields differ from $g_L$ by vanishing empirical
root mean square by the Gaussian norm bound. In the perpendicular
Gaussian fitting reduction project off the entire true frame
and only the learned columns on $U$. After replacing learned
saturated columns by their true counterparts the Gram on the
nontrivial joint directions has positive margin. Polar normalization
on $U$ changes by vanishing error. Repeat the preceding transport
argument conditionally on the enlarged mark $(M,g_L)$. It has
finite second moment, the conditional $B_U$ has a density by
the remaining Gaussian noise, and the posterior-mean map has
the same weighted derivative by Gaussian conditioning. The
predicted-displacement argument uses only $L^2$ approximation.
This gives precisely the formula with no charge on $L$ and
completes the proof.

\subsection{Sharpness at discontinuities}\label{sec:envelopes}

These endpoints cannot in general be replaced by a single region
on the basis of the limiting aspect. More precisely fix any
deterministic caps $m_d$ satisfying respectively
\[
 d\ll m_d\ll d\log d,\qquad\text{or}\qquad
 d\log d\ll m_d\ll d^2.
\]
For the first (respectively second) line of Theorem~\ref{th:singular}
there are sequences of sample sizes approaching the given aspect
for which the exact regions under that cap are $\mathscr R(Q^-)$
and $\mathscr R(Q^+)$, respectively, with the stated conventions
on orientations. The sequences may depend on the cap. This is
a pair of sharp envelopes. We make no claim on a specified
critical sequence, such as $n=\lfloor\alpha d\rfloor$ itself.

Here is a proof including both directions of passage of the
records. Let $Q_i$ be the true curve at continuity aspects
$\alpha_i$ increasing or decreasing to $\alpha$. Write $Q$ for
the corresponding endpoint. Use the indicated aspect in each
definition of the region.

For $Q_i\uparrow Q$, the supports stabilize to $S$. Couple the
observations by the increasing Gaussian fields of
Section~\ref{sec:order}, using the same marks. Then
$\zeta_i\to\zeta$ in $L^2$ by posterior martingale convergence
and the positive support margin. For an arbitrary displacement
for $Q_i$, simulate its initial information given the new
information at $Q$, and keep the independent increments.
The orthogonality constraints at $Q$ hold exactly. Indeed for
$v\perp L$ the conditional expectation of $v^\top b_Q$ given
the marks and preceding field is $v^\top b_{Q_i}$, by the
score martingale including its endpoint convention. This uses
the conditional independence of earlier Gaussian bridges given
the new field, including when a block is saturated. The earlier
constraint imposes orthogonality to this form since
$\ker(I-Q_i)\subseteq L$. Null directions of $Q_i$ have zero
score. Thus convergence of the laws to the new region is uniform
over records by the bounded second moments of $D$, using the same
$C$ and changing the scale $u$ continuously. At the lower end
this proves confinement on a slow diagonal. Attainment there
is already valid for every approach.

The less direct direction is approximation of targets at $Q$
by records for $Q_i\downarrow Q$. Here the supports of $Q_i$
may be strictly larger than $S$. Work on their eventual common
support $S'$. The unit spaces stabilize to $L$. Couple by the
same nested Gaussian experiment, so the field at $Q$ is obtained
from the field at $Q_i$ by a Gaussian kernel using no mark or
latent information. Given $(M,B_i)$, simulate the smaller
experiment with fresh initial uniforms, then the displacement
for the desired target. This maintains all delay constraints.
Crucially,
\[
                \E[b_{Q_i}\mid M,Y_Q]=b_Q
                 \quad\text{on }S'\ominus L .
\]
As above, this is the differentiated Gaussian convolution identity
after conditioning on $(M,g_L)$. The right side vanishes on
$S'\ominus S$ by closure. Thus the entire score orthogonality
condition at $Q_i$ holds exactly, even in the vanishing directions.
One never bounds a normalized score by an inverse small eigenvalue.

Write $D_S$ now for the inclusion of $S$ in $S'$, and use
\[
 C_i=Q_i^{1/2}D_S(D_S^\top Q_i D_S)^{-1/2}C .
\]
Then $C_i^\top C_i=C^\top C$, $Q_i^{1/2}C_i\to D_S Q^{1/2}C$
with the last square root restricted to $S$, and
\[
 C_i^\top\zeta_i
  = C^\top(D_S^\top Q_i D_S)^{-1/2}D_S^\top m(Q_i,M)
          \longrightarrow C^\top\zeta
                 \quad\text{in }L^2 .
\]
Use posterior-mean convergence in the nested coupling, equivalently
convergence of second moments and the projection identity. At $S=0$
take $C_i=0$. Every limit of allowed symmetries at $Q_i$ preserves
$S$, commutes with $Q$ and preserves the marginal law on $S$.
This proves approximation of every target in the upper region.
Confinement there already holds for every approach.

Finally take $n=\lfloor\alpha_i d\rfloor$ in successive sufficiently
long dimension blocks. At the lower end require confinement within
$1/i$ with failure probability at most $1/i$ to the region for
$\alpha_i$. This is uniform over all rules under the specified cap,
since otherwise one could choose a violating sequence at that
fixed aspect. At the upper end require the first $i$ of a countable
dense family of finite targets at $Q$ to be attained within $1/i$
of their approximations for $\alpha_i$, with failure probability
at most $1/i$. This is possible by fixed-accuracy attainability
and the strict cap slack. The displayed approximation and compactness
of the orthogonal group pass this to each fixed target. This yields
both sequences and proves sharpness. In particular whenever
$Q^-\ne Q^+$, even the maximal total squared overlap of a width
$r$ fit differs between them, by taking traces.

\section{A first contact with observable consequences}
\label{sec:tangent}

A discontinuity need not involve saturation. We give an example
with one Gaussian index and a noisy bit. It will also distinguish
two limiting training performances by a statistic of the observed
sample, without estimating a latent overlap.

Let $G$ be standard normal. Given $G=g$, let a sign $M$ have mean
\[
 b(g)=\kappa\{\delta(\cos g-e^{-1/2})+
             \cos(Lg)-e^{-L^2/2}+\iota\delta\sin g\},
 \qquad \kappa=1/8,\quad\delta=1/L,
\]
where $\iota\in\{0,1\}$ and $L$ is a sufficiently large fixed integer.
The sign is balanced and its conditional probabilities are bounded
away from zero. For $Y=\sqrt q\,G+\sqrt{1-q}\,Z$ with independent
standard normal $Z$, write $b_q(y)=\E[b(G)\mid Y=y]$. To obtain
$b_q$ replace each frequency $k$ by $k\sqrt q$ and multiply its
trigonometric term by $\exp(-k^2(1-q)/2)$. Differentiating the
two probabilities $(1\pm b_q)/2$ with respect to the conditional
location $\sqrt q\,y$ gives
\[
 I(q)=\E\frac{b_q'(Y)^2}{q(1-b_q(Y)^2)},\qquad 0<q<1 .
\]
Use $R_*$ of Section~\ref{sec:scalar}. For $\iota=0$ its value at
zero is $\kappa^2(\delta e^{-1/2}+L^2e^{-L^2/2})^2$.
For $\iota=1$, $I(0)>0$ and $R_*(0)=+\infty$.

Set $q_1=1-L^{-2}$ and $a_c=\min_{[0,q_1]}R_*$. The minimum is
positive since $b_q$ is nonconstant for $q>0$. With absolute
positive constants we have
\[
 I(q)\le C(\delta^2+L^2e^{-(1-q)L^2}),\qquad
 R_*(q)\ge c(1-q)L^2e^{-(1-q)L^2}\quad(q\ge 1/2).
\]
For the second bound drop the denominator $1-b_q^2$. The two
sines in the derivative have nonnegative inner product under a
standard Gaussian, the cosine is orthogonal to both, and the
squared norm of the high-frequency sine is bounded below.
At $q=1-10L^{-2}\log L$ the upper bound gives
$a_c\le C' L^{-4}\log L$. Thus neither endpoint minimizes.
Take $\alpha=1/a_c$. The first weak contact $l$ is interior
and $R_*'(l)=0$. Since $R_*(q_1)>a_c$ and $R_*(1-)=0$,
the first strict crossing satisfies $l<q_1<p^+<1$.
Consequently $P_{\alpha-}=l$ and $P_\alpha=p^+$.
When $\iota=1$ we also have $N_\alpha=l$ and $N_{\alpha+}=p^+$:
the union of the weak sublevel sets at levels below $a_c$ is
precisely the strict sublevel set at $a_c$. When $\iota=0$
the unseeded iteration stays at zero.

Consider any deterministic cap $d\log d\ll m_d\ll d^2$, or
$d\ll m_d\ll d\log d$ when $\iota=1$. By approaching through
continuity aspects as in Section~\ref{sec:envelopes}, there are
two sequences of sample sizes tending to this aspect. On the lower
sequence every fitted unit column has squared overlap at most
$l+o_{\Prob}(1)$, uniformly over algorithms with this cap. On the
upper sequence a column attains $p^+-o_{\Prob}(1)$. Indeed one
may first fix the nearby aspect and tolerance, then take $d$ large
enough to absorb the fixed cost constant in the cap. Uniformity
of the bound follows by choosing a violating algorithm at each
dimension of any violating subsequence.

For an observable distinction use
\[
 U(h)=\frac1n\sum_i M_i\cos(L x_i^\top h),\qquad
 c_-=\frac{\kappa}{10e},\qquad c_+=\frac{\kappa}{3e}.
\]
On the lower sequence $U(h)\le c_-$ with probability tending to
one for every such procedure. On the upper sequence some procedure
has $U(h)\ge c_+$ with probability tending to one. To see this,
condition on the true direction and let $t$ denote its inner product
with a unit column. The corresponding population value is
\[
 \kappa\{\delta C_{1,L}(t)+C_{L,L}(t)\},\qquad
 C_{j,k}(t)=e^{-(j^2+k^2)/2}(\cosh(jkt)-1).
\]
This follows from the Gaussian characteristic function and parity.
Symmetrization and contraction bound the expected uniform error
by $O(n^{-1/2}+L\sqrt{d/n})$, using the expected norm of a signed
sum of the rows. Bounded differences gives deviations $o_{\Prob}(1)$
around this bound. The limiting bound is $O(\sqrt{\log L}/L)$.
For $t^2\le l$, the high-frequency term is at most
$\exp(-L^2(1-l)/2)=o_L(1)$. Indeed if $l\ge1/2$, then
$x=L^2(1-l)\ge1$ satisfies $xe^{-x}\le a_c/c\to0$.
For $t^2\ge p^+$ we have $L^2(1-|t|)\le1$ and the same term
is at least $1/(2e)-e^{-L^2}$. The low-frequency contribution
is uniformly $O(\delta)$. Choosing $L$ once so that both
inequalities have strict slack, continuity absorbs the vanishing
overlap errors. This proves the observable distinction.

\section{How close can the two sides of a jump be?}
\label{sec:rounding}

We use sample amplification. In particular the finite chi-square
bound for the randomly shuffled pool and its intersection moment
are those of Axelrod, Garg, Han, Sharan and Valiant
\cite[Lemma~5.8 and Appendix~C.4]{pool}. We spell out this input
to make clear why the simulation costs no more measurements. We
also retain the limiting likelihood itself for the comparison of
success probabilities at prescribed levels.

A random permutation turns a small number of artificial training
rows into a quantitative comparison between neighboring experiments.
This gives a lower bound on the width of a transition in sample
size, even though it does not locate the transition.

Suppose the conditional law of the mark given a standard normal
score vector $g$ dominates a fixed probability $\mu$ up to a
positive constant. Put
\[
 R(g,M)=\frac{d\mu}{d\mathbb P(M\in\cdot\mid g)}(M),\qquad
             v=\E (R-1)^2 .
\]
Here $R$ is bounded. In particular any finite alphabet with
probabilities uniformly bounded below qualifies. Fix the dimension
and a hard count $m_d$ of adaptive scalar measurements, identical
at each sample size being compared. Let $p_d(n)$ be the supremal
expected reward with $n$ rows. Allow any reward in $[0,1]$ of the
truth, reported action and independent future cases, with unchanged
rule of evaluation across sizes. Allow also a term depending on
the fitted training rows, provided that, at a fixed action, deletion
of any $k$ out of $N$ rows changes the reward by at most $C k/N$
and the reward is invariant to training permutations. This includes
a bounded Lipschitz function applied to an empirical average of
bounded scores. A random success event may be evaluated by its
conditional probability. Denote the standard normal distribution
function by $\Phi_{\rm G}$.

\begin{theorem}\label{th:rounding}
For $N=n+k$,
\[
 -Ck/N\ \le\ p_d(N)-p_d(n)\ \le\
      Ck/N+\tfrac12\sqrt{\exp(v k^2/N)-1}.
\]
If $N\to\infty$, $k/\sqrt N\to t<\infty$ and these two success
values tend to $q$ and $p$, respectively in the order $N,n$, then
\[
       p\le q\le
       \Phi_{\rm G}(\Phi_{\rm G}^{-1}(p)+t\sqrt v),
\]
with the continuous endpoint conventions. In particular when
$n_d/d\to\alpha>0$ and $p_d(n_d)\to p\in(0,1)$, from every
subsequence one can extract a further one on which
\[
           s\ \longmapsto\
           \Phi_{\rm G}^{-1}(p_d(n_d+\lfloor s\sqrt d\rfloor))
\]
converges locally uniformly to a finite nondecreasing function
with Lipschitz constant at most $\sqrt{v/\alpha}$.
\end{theorem}

\begin{proof}
One may ignore $k$ rows for the first inequality. In the reverse
direction simulate the $N$-row rule by inserting $k$ independent
standard Gaussian rows with independent marks of law $\mu$ and
applying a uniform permutation. All parties to the simulated
rule see only the usual observations. To answer a requested
functional subtract the known contribution of the inserted rows
from the required measurement, or equivalently measure the
restriction of the coefficients on the real features once and
add that known contribution. The costs are identical even for
fully history-dependent queries. At evaluation removing the
invented rows costs at most $Ck/N$.

Under the genuine $N$-row law including the hidden frame, the
likelihood ratio of this simulated input is
\[
        D_k=\binom Nk^{-1}\sum_{|S|=k}\prod_{i\in S}R(g_i,M_i).
\]
Indeed dummy rows have the correct feature distribution. The
density multiplies only the conditional mark kernel. Given the
frame the factors are iid with mean one and variance $v$, and
their law does not depend on the frame. The same ratio applies
on adjoining the private coins and future cases. Thus
\[
       \E D_k^2=\E(1+v)^J
          \le (1+v k/N)^k\le e^{v k^2/N},
\]
where $J$ is the intersection size of two independent uniform
$k$-subsets. Expand in binomial moments using
$\E\binom Jj=\binom kj(k)_j/(N)_j\le\binom kj(k/N)^j$
with falling factorials. Cauchy--Schwarz bounds total variation
and gives the first display of the theorem.

For the second display let $\lambda=k/N$ and
$D'=\prod_i(1+\lambda(R_i-1))$. Then
\[
 \E (D')^2=(1+\lambda^2 v)^N,\qquad
 \E D_kD'=(1+\lambda v)^k .
\]
Both tend to $e^{t^2v}$, hence $\E(D_k-D')^2\to0$ by the preceding
upper bound. Taylor expansion of $\log D'$ and the ordinary central
limit theorem give convergence of $D_k$ in distribution to
$\exp(\sigma Z-\sigma^2/2)$ for $Z$ standard normal and
$\sigma=t\sqrt v$. In particular no central limit theorem for
the adaptive policy is being used.

Take an asymptotically optimal $N$-row reward $W$. Under the
simulation its expectation is $\E D_k W$. For every $c>0$,
\[
    \E D_k W\ \ge\ c\,\E W-\E(c-D_k)_+ .
\]
Taking the limit and optimizing over $c$ gives
$p\ge\Phi_{\rm G}(\Phi_{\rm G}^{-1}(q)-\sigma)$, since the
smallest integral of the lognormal variable over mass $q$ is
its integral on the lower normal tail of that mass. This argument
includes constant limits by continuity. The first inequality gives
the lower side. On every fixed compact interval of $s$ the bounds
keep all probabilities away from zero and one eventually, by
subsequence extraction and comparison to $s=0$. The finite bound
gives asymptotic equicontinuity there. Diagonal extraction on a
countable dense set and the second display give the last assertion.
\end{proof}

\begin{corollary}\label{cor:rounding}
In the analytic binary example at the tangency of
Section~\ref{sec:tangent}, choose either of the two budget
classes of Section~\ref{sec:envelopes} for which the two endpoints
differ. Use the same admissible deterministic cap $m_d$ for all
sample sizes. For a fixed squared overlap target strictly between
$l$ and $p^+$ the subsequential limits of optimal success at the
critical aspect fill the whole interval $[0,1]$. The same holds
for expected reward when a single fitted column is evaluated by
a clipped affine rescaling of the bounded empirical objective in
Section~\ref{sec:tangent}. In both statements each intermediate
value can be realized along a sequence defined at every sufficiently
large dimension.

If two sample sizes at this aspect have optimal successes tending
to $p<q$ in $(0,1)$, their difference divided by $\sqrt d$ has
lower limit at least
\[
             \sqrt{\alpha/v}\,
                (\Phi_{\rm G}^{-1}(q)-\Phi_{\rm G}^{-1}(p)).
\]
If either limiting value is an endpoint the difference must grow
faster than $\sqrt d$.
\end{corollary}

\begin{proof}
Use $\mu$ the fair bit, with $0<v<\infty$ here. The lower and
upper diagonals of Section~\ref{sec:envelopes} give limiting
success zero and one for the squared overlap. For the observable
version map the empirical objective affinely from an interval
strictly inside $(c_-,c_+)$ onto $[0,1]$, clipping outside.
Each summand is bounded, so deletion changes the reward by
$O(1/n)$ uniformly in the column. The same diagonals give zero
and one by Section~\ref{sec:tangent}.
Use the first integer sample size between these diagonals at
which the success value exceeds the prescribed intermediate
value. The one-row bound makes the excess vanish. The entire
interval has the same limiting aspect. The lower bound on
separation follows by applying Theorem~\ref{th:rounding} on
a subsequence attaining any finite lower limit, using the
deletion bound to order the two sizes. This still permits
transition intervals much wider than $\sqrt d$ and gives no
particular value at $n=\lfloor\alpha d\rfloor$.
\end{proof}

Even without the fitting comparison, the squared-overlap conclusion
follows from Theorem~\ref{th:prices} by approaching through continuity
aspects on the two sides and taking a slow diagonal. The random
padding comparison itself applies independently of any formula
for the locations.

\subsection{Prediction risk near a jump}\label{sec:jump-risk}

How much can a jump change a prediction error, and how many
additional rows does that change require? The first question
concerns the two limiting experiments. The second admits a bound
even in finite dimensions.

\paragraph{Height.}
Use a known channel, one fresh response, a finite action set and
a loss $\ell(M,a)$ in $[0,1]$. Let $B(Q)$ be the Bayes risk given
$Z_Q$ and $B_d(n)$ the infimum risk given training and the fresh
feature vector, with the same deterministic cap $m_d$ as in
Section~\ref{sec:envelopes}. Take the corresponding $Q^-,Q^+$
of Theorem~\ref{th:singular} and suppose $Q^+\prec I$.
Along every sequence with $n/d\to\alpha$,
\[
 B(Q^+)\le\liminf B_d(n)\le\limsup B_d(n)\le B(Q^-).
\]
For the first inequality, apply Theorem~\ref{th:pred} to nearly
optimal rules and append the channel to the true fresh score.
For the last, the reverse comparison constructs an observation from
training, the fresh features and private randomness. Its law is
compared jointly with the actual unobserved fresh mark. The rotation
is chosen using reserved training rows, without clean scores or the
fresh mark. Apply a Bayes rule to that observation. The cap absorbs
each fixed tolerance cost eventually. Both extremes occur, possibly
on different sequences: approach from the two sides through
continuity aspects and take slow diagonals. Indeed $B$ is continuous
below saturation by total variation continuity of the Gaussian
observation conditional on $g$ and bounded convergence.

For any two ordered observation matrices $0\pre A\pre D\prec I$,
in particular for $A=Q^-$ and $D=Q^+$, we have
\[
 0\le B(A)-B(D)
 \le \sqrt{\frac{\Psi(D)-\Psi(A)}{2}}
 \le \frac12\sqrt{\tr((D-A)J(D))}.
\]
In the nested fields of Section~\ref{sec:order}, the coarser
observation is a garbling of the finer one. For either matrix $Q$,
$Y_Q$ and $Z_Q$ are equivalent for predicting the mark: in the
null space of $Q$ the latter adds only independent noise. The
minimum expected loss changes by at most the total variation
distance between the two posterior mark laws. The expected
relative entropy of the finer posterior with respect to the coarser
one is $I(M;Y_D\mid Y_A)=\Psi(D)-\Psi(A)$. Apply Pinsker's
inequality and Jensen's inequality, then integrate \eqref{eq:der}
and use monotonicity of $J$.

\paragraph{Width.}
Under the domination assumption of Theorem~\ref{th:rounding},
put $h_a(g)=\E[\ell(M,a)\mid g]$ and
\[
 b_*=\E\min_a h_a(g),\qquad b^*=\E\max_a h_a(g),
 \qquad w=b^*-b_* .
\]
For $N=n+k$ and the same hard cap at both sizes,
\[
 0\le B_d(n)-B_d(N)
 \le w\min\left\{1,\tfrac12\sqrt{\exp(vk^2/N)-1}\right\}.
\]
Indeed, fix the frame and the trained decision rule and integrate
over the future case. Its conditional risk $b$ lies in
$[b_*,b^*]$ since the fresh score still has the standard normal
law. For $w>0$ use the reward $(b^*-b)/w$ in
Theorem~\ref{th:rounding} with no training term. Concretely, for
each nearly optimal $N$-row procedure integrate its loss conditional
on the frame, transcript and coins. The resulting reward is a bounded
measurable function of these quantities. Padding simulates that
procedure at size $n$ without changing how it is evaluated.
The optimal reward at size $n$ is $(b^*-B_d(n))/w$,
so the normal quantile bound there applies to
these normalized values as well. If $w=0$ the risk is constant.
In particular every risk between the two extremes above occurs
as a limit under domination: between the two diagonal sample
sizes use the first integer crossing of an intermediate risk.
The one-row estimate makes the overshoot vanish.

\paragraph{A visible prediction gap.}
For zero-one loss in the sign example of Section~\ref{sec:tangent},
$B(q)=(1-\E|b_q(Y)|)/2$ and $w=\E|b(G)|$, where $Y$ here
is the standardized observation $Z_q$. Use either cap there with
distinct endpoints. In the family indexed by $L$,
\[
 B(l)-B(p^+)=\kappa/\pi+o_L(1).
\]
To see this, put $x(q)=L^2(1-q)$. We saw that $x(l)\to\infty$.
By Section~\ref{sec:scalar}, $p^+$ is the infimum of the set
where $R_*(q)=(1-q)I(q)/q<a_c$ for $0<q<1$. It is interior,
so continuity gives equality there. Thus $x(p^+)<1$ and
$c\,x(p^+)e^{-x(p^+)}\le R_*(p^+)=a_c\to0$,
so $x(p^+)\to0$. In $b_q$ the terms other than
$\kappa e^{-x(q)/2}\cos(L\sqrt q\,Y)$ vanish uniformly.
At $p^+$ the expected absolute cosine tends to $2/\pi$:
each nonconstant integer Fourier mode has expectation tending
to zero by the Gaussian characteristic function, and trigonometric
polynomials uniformly approximate the continuous periodic function
$|\cos|$. This proves the display. The dimension limit is taken
first at each fixed $L$. Even this explicit gap and the width
bound do not locate the transition or determine the risk at
$n=\lfloor\alpha d\rfloor$.

\appendix
\section{Comparison on the residual Gaussian rectangle}\label{sec:local}

We give the conditional Gaussian comparison for any fixed hidden
rank. Fix $d\asymp n$, let $H$ be a rank $k$
orthogonal left projection, $W=(I-H)G$ for an iid standard Gaussian
matrix and $U$ independently Haar on $\St(d,r)$. Consider the
\emph{unnormalized} change of law by the factor
\[
 L_U(W)=\prod_{i=1}^n a_i((WU-b)_i),\qquad \|b\|_\fro\le \xi\sqrt n .
\]
Suppose $p_i=a_i\phi_I$ are centered probability densities in
$\R^r$ with covariance $I+\tau_i$, and
\begin{align}
 \int e^{c\|x\|^2}p_i(x)\,dx&\le C,\quad
 p_i(x)\le e^{B_*-c\|x\|^2}\ \text{everywhere},\quad B_*\ge1,\notag\\
 \left\|\sum_i\tau_i\otimes\tau_i\right\|_{\op}&\le d-\eta n,\qquad
                   (1+k+m/d)B_*=o(n).\label{eq:local}
\end{align}
\begin{lemma}[Local exclusion]\label{lem:local}
For any $b_0>0$ there are $c_0,\xi_0>0$ such that if
$\xi\le \xi_0$, the unnormalized mass of a set of frames selected
by $m$ adaptive scalar linear measurements of $W$, of Haar mass
at most $e^{-b_0n}$ at each transcript, is at most $e^{-c_0n}$
eventually. Constants depend only on the fixed moment, gap, aspect,
rank $r$ and rarity parameters.
\end{lemma}
Independent coins are included in the history throughout.

\subsection{Integrals on thin slices}

Consider one block per row, or two tilted by $a_i(x)a_i(y)$ from
a Gaussian with identity diagonal blocks and small cross covariance
$B$. In the latter case write $N_i(B)$ for the normalizer and
$p_i'$ for the normalized tilted density with mean $\mu_i$.
Uniformly,
\[
  \log N_i(B)=\tfrac12\tr(\tau_i B\tau_i B^\top)+O(\|B\|_\fro^3),
  \qquad \|\mu_i\|\le C\|B\|_\fro .
\]
Expand the Gaussian density ratio against the independent $p_i$.
The linear term vanishes, and the quadratic term pairs the second
Hermite tensors $xx^\top-I$ and $yy^\top-I$. Third derivatives
are bounded by a polynomial times
$C\exp(C\|B\|(\|x\|^2+\|y\|^2))$. This also gives uniform
sub-Gaussian moments and envelope $e^{C B_*-c'\|x\|^2}$ in the
paired coordinates. For one block set $N_i=1,\mu_i=0,p_i'=p_i$.

With $N$ the total coordinate count, put
$D_h=h B_*+h\log(eN/h)$ and $D_0=0$. On any affine slice of
codimension $h$ with induced volume,
\begin{equation}\label{eq:slice}
  \int_{\rm slice} e^{z^\top x}\prod_i p_i'(x_i)\,dx
          \le \exp\{z^\top\mu+C\|z\|^2+CD_h\}.
\end{equation}
Normalize the linear tilt by row, paying its mean and a constant
times the squared tilt. By Cauchy--Binet choose a coordinate minor
of the orthonormal constraint rows with absolute determinant at least
$\binom Nh^{-1/2}$. Solve for these $h$ coordinates and pay at most
the reciprocal Jacobian. Each touched row has tilted envelope
$e^{C(B_*+\|z_i\|^2)-c'\|x_i\|^2}$ by Jensen. Drop the negative
squares of the solved coordinates and integrate the rest. Untouched
rows integrate to one. This proves \eqref{eq:slice}.
Adding $x^\top R x/2$, $R\suc0$ of small operator norm, costs
at most $C(\tr R+\|R\|\|\mu\|^2)$ in the exponent and a change
of the constant on $\|z\|^2$: replace $z$ by $z+R^{1/2}N'$ for
independent standard Gaussian $N'$ and integrate.

Let the base be the single or paired Gaussian above. For a Gaussian
with mean $y$, independent between a base-invariant rank $h$
space and its complement, covariance at most $I/3$ there and base
plus $R$ as above on the complement, the integral of the likelihood
ratios is at most $\prod_i N_i$ times
\begin{equation}\label{eq:G}
 \exp\{C_\nu(D_h+\|y\|^2)+C\tr R+
                         (\nu+C\|R\|)\|\mu\|^2\}
\end{equation}
for any small fixed $\nu>0$. Condition on the $h$ coordinates.
The inverse base density on them is at most
$e^{Ch+(2/3)\|x_h\|^2}$ for small $B$ and is integrable under
their actual law at cost $e^{C(h+\|y\|^2)}$. The complementary
density ratio adds a linear tilt of norm $O(\|y\|)$ and a positive
quadratic of norm and trace controlled by those of $R$. Use
\eqref{eq:slice} and Young's inequality. This includes zero variances.
For a single block with arbitrary covariance $I-P_0+R$,
$0\pre P_0\pre I$, and $h$ eigenvalues below $1/3$, the bound is
\begin{equation}\label{eq:G1}
        \exp\{C(\tr P_0+D_h+\|y\|^2+\tr R)\}.
\end{equation}
Raise eigenvalues in $[1/3,1)$ to one by density domination at
log cost $O(\tr P_0)$. The excess above identity has trace and
norm bounded by those of $R$ by min--max.

\subsection{A balanced conditional covariance}

For a measurement projection $P$ of rank $m'$ including the initial
$H$ block, write $R_U Z=ZU$ and $P_{UV}=R_U P R_V^\top$.
Partial trace over the right coordinates is denoted $\tr_d$.
For any $0<\sigma<1$ there exist measurable positive contractions
$D$ on row space and $L$ on matrix space such that
\begin{align*}
  \rank(I-D)&\le m'/(\sigma d),\qquad
  \tr_d L\pre\sigma d I,\qquad \tr L\le m',\\
  S&=(D^{1/2}\otimes I)(I-L)(D^{1/2}\otimes I)\pre I-P .
\end{align*}
For orthonormal columns $A$ spanning $P$, minimize over $0\prec D\pre I$
\[
      \log\det(A^\top(D\otimes I)A+\mu I)-\sigma d\log\det D
\]
at positive $\mu$, and set $L$ to the conjugation of the inverse
inside the first determinant by $(D^{1/2}\otimes I)A$. A minimum
exists away from zero. The derivative in direction $D^{1/2}ED^{1/2}$
is $\tr E(\tr_d L-\sigma d I)$. Negative variations give the
partial trace bound, with equality compressed to eigenvalues
$D<1$ by two-sided variations. Trace gives the rank bound.
Before passing to a cluster point, $A^\top S A\pre\mu I$ by
$x-x^2/(x+\mu)\le\mu$. Thus the limiting $S$ annihilates $P$.
One can select the minimizers measurably by compact minimization
and a cluster point along $\mu=1/j$ by nested finite covers,
keeping the first cell with infinitely many surviving terms.

For a uniform column $w$, $\E L_{ww}=\tr_d L/d$ and
\[
  \E\|L_{ww}-\E L_{ww}\|_\fro^2\le
    \frac{2\tr L^2}{d(d+2)}=o(1)
\]
by the fourth moment applied to each block, since $m'\le kd+m$.
The norm is 2-Lipschitz in $w$. Spherical concentration, positivity
and a union bound on the $r$ columns show that, for sufficiently
small $\sigma$ given fixed $\rho>0$, $\|L_{UU}\|\le\rho$ except
on a Haar set of mass $e^{-c_\rho d}$. Call this the local safety
test. On safety the original conditional covariance of $WU$
dominates $(1-\rho)D$ repeated on its $r$ columns.

\section{A restricted second moment and its use}\label{sec:exposure}

At one fixed date let $Y$ be the reference conditional mean of
$W$, and let $P$ include all measured directions and the initial
zero block. The conditional covariance is $I-P$ by successive
Gaussian regression. Apply the preceding balance with
$l_0=\lceil(k+m/d)/\sigma\rceil$. In this proof only, disclose
an independent part $\Delta$ of the residual with covariance
$I-P-S$, leaving an independent Gaussian completion of covariance
$S$. This can be done anew at each date. Define
\[
 e(U)=(\tr P_{UU}+\|YU\|_\fro^2)/n,\quad
 \mathcal A=\{e(U)\le a_0,\ \|L_{UU}\|\le\rho,\
                             \|\Delta U\|_\fro^2\le B n/4\}.
\]
Here $0<a_0\ll B$ and $\xi^2,\rho\ll B$ will be fixed.
For a specified column $u$ of $U$, integrate $u^{\otimes 2p}$
times the conditional expectation of $L_U(W)$ given both disclosures,
over frames restricted to $\mathcal A$ under Haar measure. Denote
the tensor by $T_p$. For integer $p\ge0$,
\begin{equation}\label{eq:tensor}
 \E_0\|T_p\|^2\le
     e^{C\xi^2 n+o(n)}(Cp/n)^p+e^{-c_1 n},\qquad 0^0=1 ,
\end{equation}
where the reference expectation includes both disclosures.

\paragraph{Why large overlaps may be discarded.}
Cap each full likelihood product at a finite height. Couple two
remaining completions by passing standard Gaussian arrays of
correlation $t$ through the same square root of $S$. Use both
frame restrictions and the weight $(u^\top v)^{2p}$ for the same
specified column of frames $U,V$. Integrate over both frames,
conditionally on the two disclosures. At zero the result is the
squared norm of the capped tensor. The Taylor coefficients at zero
of the \emph{whole} function are nonnegative: they are squared
norms by Gaussian Hermite degree of the bounded tensor-valued
function of one completion. No positivity of a separately truncated
overlap integral is used.

Put $C_{12}=U^\top V$, $x=\|C_{12}\|_\fro$. Split the integral
into $F(t)$ on $x\le a$ and $J(t)$ on $x>a$. Before multiplication
by the common $D^{1/2}$ on the left, the completion covariance is
\[
 C(t)=\begin{pmatrix}I&t(C_{12}\otimes I_n)\\
        t(C_{12}^\top\otimes I_n)&I\end{pmatrix}
    -\begin{pmatrix}L_{UU}&tL_{UV}\\tL_{VU}&L_{VV}\end{pmatrix}
\]
in column order. The loss blocks have norm at most $\rho$ by
positivity. Work with this density before the possibly singular
multiplication. For small fixed $a,h>0$ the real part is uniformly
positive in the complex $h$-neighborhood of $[0,1]$ for $x\le a$,
and in the $h$-disc about zero for all $x$. In modulus the kernel
is bounded by the Gaussian with base cross block
$B'=(\Re t)C_{12}$ and added covariance $\delta I$,
$\delta=C(\rho+h^2x^2)$, times $e^{Cn(\rho+h^2x^2)}$.
Indeed the inverse of the real part of the precision is
$\Re C+\Im C(\Re C)^{-1}\Im C$. Diagonalize the imaginary part
conjugated by the real inverse square root, of norm
$O(h(x+\rho))$, for the determinant bound. Analyticity after
integration follows by domination on slightly larger neighborhoods
in each fixed dimension.

After multiplication by $D^{1/2}$ the comparison covariance
is at most $I/3$ on the common space $D<1/5$. Elsewhere enlarge
it back to the base plus $\delta I$ at density cost $e^{O_r(l_0)}$
by commutation and the rank bound. The two mean shifts $(Y+\Delta)U-b$
and $(Y+\Delta)V-b$ have total squared norm $O(Bn)$.
By \eqref{eq:G} and the row expansion, the log bound before the
frame integration, omitting the tensor weight, is
\begin{align*}
 &\tfrac12(d-\eta n)(\Re t)^2x^2+O(n|\Re t|^3x^3)
       +C_\nu B n+o(n)\\
 &\hspace{18mm}{}+C n(\rho+h^2 x^2)+C n(\nu+\rho+h^2)|\Re t|^2 x^2 .
\end{align*}
All slice costs for $O_r(1+l_0)$ coordinates are $o(n)$ by
\eqref{eq:local}. The density of $C_{12}$ on the matrix ball
is proportional to $\det(I-C_{12}^\top C_{12})^{(d-2r-1)/2}$,
by slicing off the first $r$ rows and using the Wishart density
for the Gram of the remainder with Gaussian weight removed. Its
normalization factor is at most $C_r d^{r^2/2}$ by integration
near zero, and the determinant factor is at most
$e^{-(d-2r-1)x^2/2}$. Choose $a,\nu,h$ small using the fixed
variance margin. On the larger-overlap disc use $|\Re t|\le h$
and $x\le\sqrt r$. Since the tensor weight is at most one, this
bounds $F$ on its tube by $D_*=C e^{C_\nu Bn+o(n)}$ and $J$
on its disc by $e^{-\beta_*n}$ for some $\beta_*>0$ when $\rho\le B$
and $B$ is sufficiently small. The cap can be dropped in the
positive dominating integrals.

For explicit propagation take $M=\lceil16/h\rceil$ and
$z=1/(Mh)$. Expand in powers of displacement divided by $h$
at centers $i/M$. Initially the coefficients of $F$ are bounded
below by $-e^{-\beta_*n}$ by positivity of the sum and Cauchy's
estimate on $J$. With $s_i=\lfloor\lfloor\omega n\rfloor/2^i\rfloor$,
a lower bound $-b_i$ through degree $s_i$ propagates through
degree $s_{i+1}$ with
\[
 b_{i+1}=e^{(s_{i+1}+1)/8}b_i+2D_*2^{-s_i}.
\]
Indeed sum $\binom j\ell z^{j-\ell}$ over the controlled degrees
using $(1-z)^{-\ell-1}$, and on the tail use $j-\ell\ge j/2$,
$z\le1/16$. The constant term decreases by at most
$b_i/(1-z)+2D_*2^{-s_i}$ per step. Take $0<\omega<\beta_*$
and then $C_\nu B\ll\omega 2^{-M}$. Each tail error is subsequently
amplified by at most $e^{(s_i+M)/8}$, so the total loss is
exponentially small. This proves $F(0)+J(0)\le F(1)+e^{-c_1 n}$.

At one, drop the restrictions except small overlap and restore
the uncapped likelihoods. Average over both disclosures. Only
one original reference array remains. Apply \eqref{eq:G} with
the initial $H$ space, no positive perturbation, and shifts $-b$.
Use $(u^\top v)^{2p}\le x^{2p}$ and integrate against
$C_r d^{r^2/2}e^{-c'n x^2}\,dC_{12}$. The resulting factor is
at most $C_r(C_r p/n)^p$. Monotone convergence in the nonnegative
pair integral as the cap increases proves \eqref{eq:tensor}.

\subsection{Removing the restrictions}
On low exposure and local safety the extra disclosure tail has
exponentially small unnormalized mass. Given the original history,
$T=\Cov(\Delta U)$ has norm at most one and trace at most
$r(l_0+\rho n)$. Insert $e^{t_0\|\Delta U\|_\fro^2/2}$ for small
fixed $t_0$. This costs $e^{O(t_0\tr T)}$ and increases the conditional
score covariance by $t_0 T^2(I-t_0T)^{-1}\pre2t_0T$. There are
at most $rl_0$ eigenvalues below $1/3$ and the shift is $YU-b$.
Hence \eqref{eq:G1} gives log bound
\[
              -t_0Bn/8+C(t_0\rho+a_0+\xi^2)n+o(n).
\]
Choose $t_0$ for the perturbation estimate, then $B$ as above,
$\rho\ll B$, then $\sigma$ and $a_0,\xi^2\ll t_0B$.

At a first failure of local safety the previous covariance was
safe and the new loss has rank at most one. Thus at most $rl_0+1$
eigenvalues are below $1/3$ (the initial date also satisfies this
count). On $e(U)\le a_0$ apply \eqref{eq:G1} before any extra
disclosure, keeping just this count, and use the Haar bound at
the current history. This gives log mass
$-c_\rho d+C(a_0+\xi^2)n+o(n)$. Reduce $a_0,\xi^2$ to handle
both this exponent and $b_0$.

A jump from safe exposure below $a_1\ll a_0$ to above $a_0$
requires the next orthogonalized scalar reply to have magnitude
at least $\sqrt{a_0 n}/3$. Indeed the trace increases by at most
one and the mean changes in norm by at most the magnitude of that
reply. Tilt the reference innovation by $e^{t_0 y^2/2}$ at the
preceding date. This costs a bounded factor and adds covariance
of rank one and norm at most $2t_0$. The same estimate gives
$-t_0a_0 n/18+C(a_1+\xi^2)n+o(n)$ as a log bound. Fix $a_1,\xi^2$
small enough.

Finally consider a visit to $[a_1,a_0]$ on $\mathcal A$. Except
with exponentially small reference probability,
$\|Y\|_{\op}\le C'\sqrt n$ and $\|Y\|_\fro^2\le C'(m+n)$.
Each unit bilinear form of $Y$ is a sum of normal innovations
with predictable coefficients of total squared size at most one.
Use its exponential martingale with two sphere nets, then the
sum of squared innovations for the second bound. The exceptional
part is controlled by Cauchy--Schwarz and \eqref{eq:tensor} at
$p=0$. Otherwise $e(U)$ is the sum over columns of a common
positive quadratic form with bounded norm and trace
$O(1+k+m/n)=o(n)$. Some column has value at least $a_1/r$.
The space of eigenvalues at least $a_1/(2r)$ has dimension $o(n)$
and that column has constant projection on it. A measurable
quarter-net of size $e^{o(n)}$ gives a transcript-selected unit
vector $u_*$ with $|u_*^\top u|\ge c_*>0$. For each net element
the restricted mass is at most
$c_*^{-2p}(\E_0\|T_p\|^2)^{1/2}$ by tensor contraction.
Take $p=\lfloor\delta n\rfloor$ with small fixed $\delta>0$,
then $\xi$ sufficiently small. Both terms in \eqref{eq:tensor}
give exponential savings.

The initial exposure is $rk/n=o(1)$. Summing these first-failure,
jump and visit estimates over $O(n^2)$ dates leaves only safe low
exposure at the end. There \eqref{eq:G1} bounds the conditional
likelihood by $e^{C(a_0+\xi^2)n+o(n)}$. Integrate on the selected
Haar set of mass at most $e^{-b_0 n}$ to finish the proof of
Lemma~\ref{lem:local}.

\section{Retaining row volume under adaptive measurements}
\label{sec:volume}

The following estimate is useful because its cost depends on the
\emph{number} of measurements even at arbitrarily high precision.
We give its proof for a history that may stop at a random date.

\begin{lemma}\label{lem:volume}
Let $X$ be an $n$ by $d$ standard normal array, $n\asymp d$.
Let $\cF$ be the history of at most $m=o(d^2)$ predictable scalar
linear probes on this array augmented with finitely many independent
standard normal coordinates, including any independent seed.
Write $M_o=\E[XX^\top/d\mid\cF]$, $\theta=(m+d)/d^2$. Uniformly
over such rules, except on a set of probability $O(\theta^{1/4})$,
\[
  \mathcal D(M_o):=\tr M_o-n-\log\det M_o\le C d\theta^{1/4}.
\]
Take the divergence to be infinite on singular matrices. Its
analogue on every compression, with $n$ replaced by the compressed
dimension, satisfies the same bound on this event.
\end{lemma}
\begin{proof}
First add independent Gaussian observation noise with any fixed
positive variance. Within a probe let its precision increase
continuously, so the precision matrix $H$ on all coordinates
has derivative $aa^\top$ for that probe direction $a$.
For each current $H$ minimize over positive definite $D$ of size $n$
\[
 \log\det(I+H^{1/2}\bar D H^{1/2})+
 \tau d(\tr D-\log\det D).
\]
Here $\tau>0$ is a small constant and the bar denotes tensoring
with $I_d$ and extending by identity to auxiliary coordinates.
The minimum exists by coercivity. Along $T\exp(uE)T^\top$ with
$E$ symmetric and nonzero the first term is convex, by diagonalizing
$E$ and expanding the determinant into a sum of exponentials with
nonnegative principal-minor coefficients. The trace term is strictly
convex, proving uniqueness.

Write $D=TT^\top$ and use $\cL$ for partial trace of the array
block over the $d$ columns divided by $d$, and $\#$ in place of
a bar to extend by zero. Define
\[
 C=(I+\bar T^\top H\bar T)^{-1},\quad P=I-C,\quad
 K=\bar T C\bar T^\top,\quad S=\cL(P)=\tau(I-T^\top T).
\]
The last equality is stationarity along the preceding curves.
Thus $D\pre I$, $\tr(I-D)\le m/(\tau d)$, and
$\tr(I-K)\le(1+1/\tau)m$ since $\rank P\le m$.
Use a moving frame $\dot T=-TZ/2$ with $Z$ symmetric, or
$\dot T=\dot D T^{-\top}/2$. Differentiation gives
\begin{align}
 \tau Z&=\cL(P Z^\# P)+\cL(C\bar T^\top\dot H\bar T C),
       \label{eq:motion}\\
 -\dot K&=\bar T C(Z^\#+\bar T^\top\dot H\bar T)C\bar T^\top .
       \label{eq:loss}
\end{align}
Indeed $\dot P=C\bar T^\top\dot H\bar T C
-(Z^\#P+PZ^\#)/2+PZ^\#P$ and
$\dot S=\tau Z-(ZS+SZ)/2$. The positive first map on the
right of \eqref{eq:motion} sends $I$ to a matrix bounded above
by $S\prec\tau I$. Its norm for the operator norm on symmetric
matrices is strictly below $\tau$. This proves invertibility
of the stationarity derivative, justifying differentiation by
the implicit function theorem in local symmetric coordinates.
It gives $Z\suc0$ by the positive Neumann series.

For the analysis refine the observation. Observe the ordinary
probe in white noise over each segment, supplemented by independent
white noise observations with design equal to the positive square
root of $(\bar D^{-1})^{\cdot}\suc0$. Both designs are determined
at segment start from past ordinary observations. The policy uses
only the endpoint of the ordinary observation divided by duration.
Gaussian conditioning gives covariance $K=(H+\bar D^{-1})^{-1}$.
On each segment the posterior mean is a continuous Gaussian
martingale conditional on the past with covariance rate $-\dot K$,
by regression and total variance. All segments have finite duration.

Let $Y$ be the array part of this mean. Write
\[
 M=YY^\top/d+T(I-S)T^\top,\quad N=M^{-1/2}Y/\sqrt d,
 \quad J=M^{-1/2}T,\quad h=\tr NN^\top,\quad U=\tr JJ^\top .
\]
Thus $M$ is the refined conditional Gram, a continuous martingale,
$\|N\|_{\op}\le1$ and $\|J\|_{\op}^2\le(1-\tau)^{-1}$. Moreover
\begin{equation}\label{eq:smallh}
 n-U=h-\tr(JSJ^\top)\le h\le
 \frac{2m}{\tau d}+\frac{2\|Y\|_{\fro}^2}{(1-\tau)d}.
\end{equation}
Indeed $M\suc(1-\tau)D$ has at most $2m/(\tau d)$ eigenvalues
below $(1-\tau)/2$. Use the operator bound on $N$ on these
directions and the Frobenius bound on the rest.

Normalize the martingale differential at its left endpoint by
$dV=M^{-1/2}(dM)M^{-1/2}=dB\,N^\top+N\,dB^\top$ with
$dB=M^{-1/2}dY/\sqrt d$. Put $\omega=\tr(JZJ^\top)$.
In quadratic variation,
\[
 \tr((dV)^2)\le 8(h/d+\tau)\omega\,du .
\]
Indeed it suffices to bound four times the squared Frobenius
differential of $dB\,N^\top$. In \eqref{eq:loss} use
$C Z^\# C\pre 2Z^\#+2PZ^\#P$. After applying $J/\sqrt d$,
the term $2Z^\#$ has independent columns, contributing
$2h\omega/d$ per unit time. For the remaining terms drop the
contraction by $N^\top$ and use \eqref{eq:motion} to bound
their partial trace contribution by $2\tau\omega$.

Stop if $\|Y\|_{\fro}^2$ reaches $\rho d^2$. This has probability
$O_\tau(\theta/\rho)$ by Doob's inequality and
$\E\|Y_{\rm end}\|_{\fro}^2\le(1+1/\tau)m$ by total variance.
Choose $\tau$, then $\rho$, sufficiently small. By
\eqref{eq:smallh}, up to this stop
$8(h/d+\tau)/(1-\tau)\le1/2$ for large $d$. It\^o's rule gives
\begin{align*}
 dU&=-\omega\,du-\tr(JJ^\top dV)+\tr(JJ^\top(dV)^2),\\
 d\mathcal D(M)&=\tr(dM)-\tr(dV)+\tfrac12\tr((dV)^2).
\end{align*}
The first drift is at most $-\omega/2$, the second at most
a constant times $\omega$. Hence $\mathcal D(M)+C_1 U$ is a
nonnegative local supermartingale for a sufficiently large constant.
By localization, Fatou and \eqref{eq:smallh} at the stopped end,
\[
 \E\mathcal D(M_{\rm stop})\le C_1\E(n-U_{\rm stop})
 \le C_1\E h_{\rm stop}=O_\tau(m/d).
\]

The good event that the refined terminal divergence is at most
$d\theta^{1/2}$ has failure probability $O(\theta^{1/2})$.
Its conditional probability given the ordinary history is at least
$1-\theta^{1/4}$ except with probability $O(\theta^{1/4})$.
By Jensen, the average of $M$ over that good part conditionally
has divergence at most $d\theta^{1/2}$, and hence trace within
$O(d\theta^{1/4})$ of $n$ by scalar convexity at the average
eigenvalue. The ordinary Gram dominates this average multiplied
by $1-\theta^{1/4}$, giving the required lower bound on its log
determinant. Its trace has variance at most $2n/d$ and mean $n$,
so satisfies the corresponding trace bound by Chebyshev.

Finally orthogonalize the noiseless policy predictably, simulating
redundant requests and padding with fresh auxiliary coordinates.
In this protocol feed replies at noise variance $\delta$ to the
policy after division by $\sqrt{1+\delta}$. The normalized replies
$y_i$ are independent standard normals, by orthogonality to the
previous probes. Couple all protocols with the same $y_i$ and
thus exactly the same directions $a_i$. The ordinary posterior
mean and covariance
\[
 \sum_i a_i y_i/\sqrt{1+\delta},\qquad
 I-\sum_i a_i a_i^\top/(1+\delta)
\]
converge pointwise to those of the noiseless protocol. Lower
semicontinuity gives the claim, with arbitrarily small slack
in the bound. Compression decreases divergence by the Schur
determinant inequality and nonnegative divergence on the complement.
\end{proof}

\section{Comparison across smoothing levels}

Use $G\in\R^{n\times r}$ for the underlying standard normal scores
with arbitrary conditionally generated marks, independent of the
Haar frame $V$. Given the scores the experiment with smoothing
$s$ sets $XV=\sqrt{1-s}\,G+\sqrt{s}\,Z$ and uses fresh independent
standard normal noise for $Z$ and the perpendicular columns.
At any date let $P$ be the projector in array space onto the
measured directions, including any analysis prefix. Define
\[
 F_V h=(I-P)(hV^\top),\quad N=nr,\quad
 k=\lceil C_0(1+m/d)\rceil,\quad
 \theta=(m+d)/d^2,\quad\lambda=\theta^{1/4}
\]
for hard cap $m=o(d^2)$ and fixed $C_0>0$. Call the design safe
at $V$ if $s_{N-k}(F_V)\ge c_0>0$, in decreasing singular order.

\begin{lemma}\label{lem:cap}
There is a reversible Haar kernel drawing $U$ within $C_r\lambda$
of $V$ such that the following holds for $0<s\le\lambda/4$.
On safety and the volume and norm tests specified below, with
any additional restriction, the joint sublaw of $U,G$ and the
ordinary history $H$ at a fixed date is dominated by
\[
 e^{C d\lambda}\pi(dU)\mu(dG)Q_{U,G}^{\lambda}(dH).
\]
Here $\pi$ is Haar measure, $\mu$ is the score law given the
marks and $Q$ uses the same policy with smoothing $\lambda$.
The domination is conditional on marks and independent randomization.
For the probability of failure we average over both, in particular
over the marks when applying Gaussian norm tails. In this joint
experiment the norm and volume tests fail with probability
$O(\lambda)$, also if tested at a single date chosen by stopping
using $V,U,G$ and the ordinary history. Domination at a stopping
date is understood separately for each date, with its selection
on the left and the fixed date on the right.
\end{lemma}
\begin{proof}
Draw $U$ uniformly under the requirements that $U^\top V$ have
positive definite symmetric part and
\[
 \|\operatorname{skew}(U^\top V)\|_{\fro}^2+
 \|(I-UU^\top)V\|_{\fro}^2\le\lambda^2.
\]
These requirements are symmetric and of constant mass in the
center. Given $U$, write $V=U(B+K)+U_\perp Y$, $B$ positive
symmetric and $K$ skew. In orthonormal coordinates $y=(Y,K)$
of dimension $q=dr-r(r+1)/2$ this is a ball of radius $\lambda$.
Indeed $(B+K)^\top(B+K)+Y^\top Y=I$ forces $B$ close to $I$
and determines it uniquely and smoothly there. Its derivative
in $B$ at the center is twice the identity on symmetric matrices.
The derivative of the graph is bounded uniformly as the equation
depends only on $K,Y^\top Y$ of fixed size. Haar measure is
normalized induced volume, so its density here is bounded by a
constant times inverse ball volume since the extra graph dimension
is fixed. Projection back to $y$ is a contraction. In particular
$D_yV(D_yV)^\top$ dominates the orthogonal projection onto all
horizontal variations $(I-VV^\top)W$.

Fix a history and $U$. Use a measurable isometry $L$ onto the
leading $N-k$ left singular space of $F_U$. Write
$A_V=F_V^\top L$, $E_V=\ker A_V^\top$. On safety,
$s_{N-k}(F_U)\ge c_0-C_r\lambda$ by Lipschitz continuity,
and consequently $A_V$ has full column rank. Require
$\|X\|_{\op},\|G\|_{\fro}\le C\sqrt d$ and
\begin{equation}\label{eq:dettest}
 \sqrt{\det\big[(X(I-VV^\top)X^\top/d\otimes I_r)|_{E_V}\big]}
 \ge e^{-Cd\lambda}
\end{equation}
in row coordinates. Conditional on frames, scores, marks and
coins, the $d-r$ perpendicular columns are standard Gaussian.
All measurements are linear probes of them and the auxiliary
noise after known translations. At the selected date append
measurements of the perpendicular columns on the left span of
all the columns of $k$ orthonormal basis elements of $E_V$,
using a dummy choice if needed. This costs at most $rk(d-r)$
probes. Lemma~\ref{lem:volume} at this augmented stopped
history applies at total cost $O(m+d)$. On that left span
the conditional Gram now equals the measured Gram. Copy the
compression $r$ times, compress to $E_V$, and use nonnegative
trace and the $O_r(k+1)$ dimension and divisor costs to obtain
\eqref{eq:dettest}. The norm tests follow by Gaussian tails.
This argument works also with any fixed measurable choice of
$L$ from the history and conditioned variables that gives the
required lower singular bound.

Condition on the ordinary adaptive history under a fresh null
Gaussian design with marks and coins held fixed. Split $X=X_0+Lh$
with $h$ independent standard Gaussian in dimension $N-k$.
This is valid by successive Gaussian regression since $L$ lies
in the unmeasured space. Fix $X_0$ and let $\phi_D$ denote a
centered Gaussian density of covariance $D$ in the indicated
dimension. At $V,G$ the likelihood of the entire array is
$\phi_{sI}(z)/\phi_I(G)$ with $z=G-aXV$, $a=\sqrt{1-s}$.
This identity holds pointwise even when the conditional score
law has atoms. Write $b=\sqrt{1-\lambda}$ and
\[
 z_0=G-bX_0 U,\qquad
 \Gamma=(\lambda-s)I+b^2 A_U A_U^\top .
\]
Since $z_0-z=bA_U h+(aXV-bXU)$ with the last difference at
most $C\lambda\sqrt d$ in Frobenius norm, minimizing the joint
quadratic cost over decompositions gives
\begin{align*}
 \phi_I(h)&\le (2\pi)^{k/2}\sqrt{\det\Gamma}
            \ e^{Cd\lambda}\phi_\Gamma(z_0-z),\\
 \sqrt{\det\Gamma}&\le \lambda^{k/2} e^{Cd\lambda}
           \prod_{i\le N-k}s_i(F_U).
\end{align*}
The latter inequality uses the fixed lower bound on retained
singular values.

Change variables to $z$ using $h$ and $k$ of the chart
coordinates. Indeed the derivative is $-a[A_V,X D_y V]$.
The singular product of $A_V$ is bounded below by that of
$A_U$ times $e^{-Cd\lambda}$. By horizontal domination and
\eqref{eq:dettest}, Cauchy--Binet applied on $E_V$ gives a
minor of absolute determinant at least
\[
 e^{-Cd\lambda}d^{k/2}\binom qk^{-1/2}
           \prod_{i\le N-k}s_i(F_U).
\]
Sum over choices of minor, fixing unused coordinates in each.
Multiplicity at nonsingular points is bounded by
\[
   2^{r(r+1)/2}(D+1)^N/D^{N-k},\qquad D=\lceil N/k\rceil .
\]
To see this, adjoin the entries of $B$ with the quadratic frame
equations. Each solution is nonsingular by elimination. For any
finite set of solutions use generic shifts $h_i=c_i+\xi_i^D$.
Each original solution has $D^{N-k}$ distinct nonsingular complex
lifts. The $N$ remaining equations are bilinear in the original
$h$ and augmented frame variables, hence now of degree at most
$D+1$. The isolated-root B\'ezout bound proves the assertion
even in the presence of positive dimensional components.

The area formula and removal of the retained restrictions now
leave the integral
\[
 \int\phi_{sI}(z)\phi_\Gamma(z_0-z)\,dz
       =\phi_{\lambda I+b^2 A_U A_U^\top}(z_0).
\]
Dividing by $\phi_I(G)$ gives exactly the new likelihood after
integration in $h$. The ratio of projected to full ball volume
is at most $(C\sqrt d/\lambda)^k$ by gamma ratios. This cancels
$d^{-k/2}$ from the Jacobian. The remaining log costs including
the minor count and multiplicity are
$O(d\lambda+k\log(ed/k)+k\log(1/\lambda))=O(d\lambda)$.
Integrating the unused coordinates and then the histories proves
the result. No derivative of the measurement policy enters.
\end{proof}

\begin{lemma}\label{lem:safety}
Fix any prospective measured projector $P$ of rank at most $m$,
a fixed-dimensional prefix space on the right and a projection
$T$ of the frame there with $\|T\|_{\op}\le a<1$. Write
$U=T+W(I-T^\top T)^{1/2}$ for a residual Haar frame $W$.
For $C_0$ sufficiently large and $c_0$ sufficiently small depending
only on $a,r$, failure of safety even after a displacement
$O_r(\lambda)$ occurs on a set of residual Haar probability
$e^{-\Omega(d)}$ or smaller. With no prefix and $m=o(d)$
the entire measured map $h\mapsto P(hU^\top)$ has norm
less than $1/2$ off such a set.
\end{lemma}
\begin{proof}
For one column $w$ in the right complement of dimension $D=d-O(1)$
write $S_w$ for the Gram of $h\mapsto P(hw^\top)$ and
$\bar S=\E S_w$. The fourth spherical moment applied to each
block of the compressed projector gives
\[
 \tr\bar S\le m/D,\qquad
 \E\|S_w-\bar S\|_{\fro}^2\le 2m/[D(D+2)] .
\]
The operator discrepancy is $2$-Lipschitz with mean $o(1)$.
Spherical concentration and a union bound over the $r$ columns
give arbitrarily small fixed discrepancy except on exponentially
small residual Haar mass. Off the first $\lfloor k/r\rfloor$
left eigenvectors of $\bar S$ its norm is as small as desired
by increasing $C_0$. When $m=o(d)$ no truncation is needed.
With each column of $h$ in this common complement, summing the
column bounds and using the contraction $(I-T^\top T)^{1/2}$
bounds $\|P(hU^\top)\|_{\fro}$ by $(a+\epsilon)\|h\|_{\fro}$.
This costs at most $k$ dimensions. The minimax formula and
Lipschitz continuity of $F_U$ give safety with fixed slack.
The statement is pointwise at a fixed prospective design, even
a function of the ordinary transcript.
\end{proof}

\section{Gaussian projection with an independent list of marks}
\label{sec:marked}

We state the measurement version of the Gaussian confinement
argument of \cite{proj} in the form needed for the training rows.
The point of the extension is that a learner can concentrate its
fit on a small set of rows picked using their marks. The law
of those marks must still be the one prescribed by the model.

Let $A$ be a random vector of finite second moment. Write
$\mathcal D_a(A)$ for the quadratic Wasserstein closure of
$\mathcal L(A,Z+\sqrt a\,D)$, with $A$ and independent uniforms
as the initial information, and with the covariance schedule
and constraints of \eqref{eq:residual-cost} except for
$\E fD^\top=0$. All dimensions in this definition are fixed,
although the number of steps can vary across laws in the closure.

\begin{lemma}[Marked projection]\label{lem:marked}
Let $W$ be a standard Gaussian $n$ by $d'$ matrix,
$d'/n\to a\in(0,\infty)$. A supplied list $A_i$, jointly independent
of $W$ with any additional parameters, has empirical law converging
in probability to the law of $A$ in quadratic Wasserstein distance.
If a rule reports $Q\in\St(d',p)$ after $o(nd')$ adaptive linear
measurements of $W$, then the distance of the empirical law of
$(A_i,(WQ)_i)$ to $\mathcal D_a(A)$ tends to zero in probability
in the same metric.
\end{lemma}

\begin{proof}
We first reduce to products, then represent the fitted coordinates
using successively revealed Gaussian innovations. The last step
enforces the covariance bounds without changing the given distribution
of marks.

\paragraph{Reduction to products.}
We use Zhang and Sun \cite[Theorem~10]{ZS}. Take their dimension
parameter $N=d'$ and a fixed bound on $(n+d')/d'$. At any sufficiently
small fixed $b>0$, eventually $k=o(nd')$ is at most $b^{5/2}(d')^2$.
For fixed external data their simulator uses at most
$2k/(b^{3/2}d')$ forward or transpose products of a standard
Gaussian matrix. It preserves the entire original transcript in
law, including the reported frame. In the coupling, the two matrices
differ in operator norm by at most $C b^{1/8}\sqrt{d'}$ except
with probability at most $\exp(-c\sqrt b\,d')$. Since we can match
identical row indices, the two score records differ by at most
$\sqrt{p/n}$ times this norm. One can fix a deterministic sequence
of typical lists and parameters on a hypothetical positive-probability
failure, so no uniformity of the coupling in the parameters is
needed. It suffices to prove the result for $o(d')$ products, then
take $b$ arbitrarily small.

\paragraph{A predictable shift.}
We give the product decomposition from \cite{proj} to specify
its filtration. Orthonormalize the queries. Maintain right and
left lists with all their respective forward and transpose
products known. Always keep the transpose images of the left list
in the span of the right list. The conditional Gaussian remainder
is a fresh matrix projected off both lists. To add a forward
query, use its new unit part $u_j$ off the right list. Its product
equals $(I-P_j)G_j$, where $P_j$ is the left span projector and
$G_j$ is a fresh standard normal $n$-vector. Its component in
the old left span vanishes by the maintained condition.

For a transpose query take its new unit part $v_j$ off the left
list. The unknown part of $W^\top v_j$ is a fresh standard
Gaussian vector off the right list. Add its normalized direction
$u_j$ to that list and $v_j$ to the left list. Also reveal
the forward product on $u_j$, at no more than one extra product.
It equals
\[
               \gamma_j v_j+(I-P_j)G_j
\]
where $\gamma_j$ is the length of that Gaussian vector, $P_j$
now includes $v_j$, and $G_j$ is fresh after these choices.
These descriptions follow by orthogonal projection of the
Gaussian remainder, conditional on the preceding observations.
Ancillary Gaussian components filling $P_jG_j$ are independent.
Omit dependent queries, append the missing directions of the
reported frame and pad by new forward columns to a deterministic
$m=o(n)$. Put $v_j=0$ on forward steps. Every nonzero $v_j$ is
a member of one orthonormal list. Write $Q=\sum_j u_j c_j^\top$,
so $\sum_j c_jc_j^\top=I_p$. The random coefficients $c_j$ may
depend on the whole history. We obtain
\begin{equation}\label{eq:decomp-marked}
 WQ=\sum_{j=1}^m (G_j+\sqrt{d'}v_j)c_j^\top+E,\qquad
                  \|E\|_\fro=o_{\Prob}(\sqrt n).
\end{equation}
Indeed the maximum length error $|\gamma_j-\sqrt{d'}|$ on the
transpose steps is $o_{\Prob}(\sqrt n)$ by chi concentration,
and orthogonality bounds its contribution by $\sqrt p$ times
this maximum. The columns $P_jG_j$ written in the final ordered
left basis also have operator norm $o_{\Prob}(\sqrt n)$. For each
fixed pair of unit coefficient vectors the bilinear form is a
sum of Gaussian increments of total predictable variance at most
one. At each date its row vector uses only left directions already
added. A fixed-mesh net of size $\exp(O(m))$ proves the assertion.

\paragraph{A fixed number of groups.}
Fix a small $\epsilon>0$. Group consecutive indices with
$\sum_{j\text{ in group}}\|c_j\|^2\le\epsilon$, using maximal
runs greedily and making every individual larger term a singleton.
The total is $p$, so there are $O(1+p/\epsilon)$ groups.
For group $i$ let $B_i=\sum c_jc_j^\top$ and use
\[
  z_i=\sum G_j c_j^\top,\qquad
  h_i=\sqrt n\sum v_j c_j^\top
\]
for the two $n$ by $p$ blocks. Their rows below are viewed as
column vectors. Then $h_i^\top h_i/n\pre B_i$ and different
$h_i$ are orthogonal as matrices of columns.

Suppose the conclusion fails by a fixed distance with nonvanishing
probability. On that event choose realizations on which the
preceding high-probability bounds and the uniform laws below
hold. Pass to a subsequence with fixed group types and converging
matrices $B_i$. We use $B_i$ also for their limits. The joint
empirical laws of the mark and all grouped rows are tight by
the second moment bounds. In any weak limit the Gaussian row of
group $i$ has law $\mathcal N(0,B_i)$ independent of the mark
and all preceding rows. For a singleton it is also independent
jointly of its own shift and this past.

Here is the uniform justification for choosing these cuts and
coefficients after seeing all responses. For fixed cuts and
coefficients, condition on the past of the group, including the
new $v_j$ before $G_j$ for a singleton. For a bounded Lipschitz
test of the rows, their marks and this available history, subtract
its conditional average over the fresh Gaussian row. The centered
sum has exponential tails at any fixed normalized error by
independence over rows. The assertion for a longer group only
tests the past and its Gaussian row, since its own shifts can
depend on that row. Take a fixed fine net of all coefficients in
the radius-$\sqrt p$ Frobenius ball and all cuts. Its size is
$\exp(o(n))$. The normalized Gaussian operator bound and
orthogonality of the shifts extend to the whole ball, with errors
bounded by a constant times the mesh. On the conditional-average
side use the same normals to couple the two coefficient choices.
The Gaussian components retain their limiting second moments
because $[G_1,\ldots,G_m]^\top[G_1,\ldots,G_m]/n$ approaches
identity in operator norm. Let the mesh decrease along a diagonal
and use a countable determining family of tests. This proves the
claimed independence, including the supplied marks.

\paragraph{Delay and escaping second moments.}
Use the same symbols for the limiting row vectors. With the marks
and independent uniforms initially supplied, draw the shifts by
conditional sampling, before the Gaussian increment for a
singleton and immediately after it otherwise. The independence
just proved gives this representation of the joint law. Use
cumulative covariances $\sum_{i\le j} B_i$ and $D=\sum_i h_i$.
As predictor before increment $j$ take the sum of shifts through
the preceding group, including the current one for a singleton.
The residual second moment is bounded above by
$I_p-\sum_{i\le j} B_i+\epsilon I_p$ by lower semicontinuity
of the corresponding empirical squared forms. Indeed the only
extra covariance for a nonsingleton is $B_j\pre\epsilon I_p$.
This proves all the required delay inequalities with that slack.

Pass also to a limit of the empirical second moment matrix of the
output. Let $\Lambda$ be its excess over the second moment of the
weak limit. Then
\[
            \E DD^\top+\Lambda/a\pre I_p.
\]
To see this, the score sum in \eqref{eq:decomp-marked} has
uniformly integrable Gaussian squares along these empirical laws.
All mixed terms therefore converge by truncation and
Cauchy--Schwarz. The error $E$ has negligible normalized square
norm. Thus the entire defect is $a$ times the defect of the
sum of shifts, whose empirical second moment is bounded by $I_p$.

For clarity we restore this defect to approximate the actual
records in quadratic Wasserstein distance. Cut at continuity
radii increasing sufficiently slowly that the normalized bulk
converges with its second moments and the tail, of mass
$\pi_n\to0$, has unnormalized score second moment tending to
$\Lambda$. Such radii follow by a diagonal choice on bounded
balls. The tail mark energy tends to zero by the assumed mark
convergence. With probability $\pi_n$, decided initially, replace
the displacement by $y/\sqrt a$ where $y$ is the score of a
uniform tail row drawn with initial randomness independent of
the mark. Keep the scheduled normal increments. Otherwise use
the preceding limiting construction. The extra cost of replacing
the tail marks and adding a Gaussian to the tail scores tends
to zero in squared transport distance. The total displacement
bound now holds up to $o(1)I_p$, and the delay bounds still hold
with slack $\epsilon I_p$ because the tail branch is predictable.

Finally divide increments and displacement by $\sqrt{1+\epsilon'}$
with $\epsilon'=\epsilon+o(1)$ covering both slacks, and append
an independent final Gaussian increment of covariance
$\epsilon'I_p/(1+\epsilon')$. The displacement is already known at
that time. This gives exactly the constraints at cost
$O(\sqrt{\epsilon'})$ in quadratic Wasserstein distance.
Choosing $\epsilon$ small enough contradicts the original fixed
violation distance and proves the lemma.
\end{proof}

\section*{Verification and contributions}
The proofs are mathematical arguments in the text. In particular,
the measurement lower bounds, Gaussian simulation and asymptotic
claims do not rest on a numerical extrapolation. The strict margins
in \eqref{eq:targets} need only the elementary bound $e>5/2$ once
the error estimates have been established.

The \href{https://github.com/joshnunley/gaussian-multi-index-learning/tree/v1.0.0}{verification companion (version 1.0.0)}
isolates the order argument
for the positive-seed scalar crossing, two elementary bounds used
in the binary example, and the finite Gram estimate behind noise
removal. A separate exact arithmetic check gives sufficient margins
at a fixed frequency and tests the intersection moments used for
row insertion on small pools. These checks take the statistical
estimates as inputs.
They do not formalize the comparison of experiments, the spectral
step or the asymptotic cost theorems.

Joshua Nunley directed the research. OpenAI's Codex was used
extensively in developing the mathematical arguments, drafting
the manuscript and checking proofs and references.
\clearpage
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}

\end{document}